\documentclass[11pt,reqno]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.02in]{geometry}
\usepackage{amssymb,mathtools,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,67,103}
\definecolor{rust}{RGB}{158,65,21}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={The profinite and congruence closures of the four-strand Burau image},pdfauthor={Roy van Rijn}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\title[Closures of the four-strand Burau image]{The profinite and congruence closures\\
of the four-strand Burau image}
\author{Roy van Rijn}

\begin{document}
\begin{abstract}
We compare the profinite and Laurent congruence closures of the
Burau image in Salter's four-strand targets, also modulo the centre.
One explicit finite ring determines the congruence closure, which
is open. The profinite closure has infinite index. The congruence
kernel and its intersection with the profinite braid closure each
map onto the free profinite group of countably infinite rank.
To distinguish these two kernels we compute their joint images
under a modular fold and a triangle group comparison. Their coset
space maps onto the profinite completion of \(\Delta(5,5,5)\),
and a rank-two abelian quotient of the larger kernel kills the
smaller one. An explicit free subgroup of rank four meets the
profinite braid closure trivially, yet a single injective braid
approximation works for all its words at any prescribed finite
list of Laurent reductions and integral Taylor orders at \(1\).
We reduce braid separability to a simultaneous kernel and give
a sufficient condition involving one conjugacy orbit. We describe
this orbit in the building at infinity. A single finite group
quotient distinguishes \(15\,625\) conjugacy orbits under the
image of the kernel of the fold from four to three strands.
Their representatives lie in one such orbit in every finite
Laurent reduction. Full braid separability remains open.
\end{abstract}
\maketitle

\section{Recognizing a braid in finite quotients}

Can one tell from finite data that a matrix is missing from the
Burau image? Consider the commutator \(D_*=[W_0,AB^4CB^{-4}]\)
of \eqref{eq:construction}, where \(A,B,C\) are the consecutive
braid generators and \(W_0\) is an integral isometry. In every
finite quotient ring of \(\Lambda=\Z[t,t^{-1}]\) this matrix
equals a braid matrix. Yet two homomorphisms to
\(\PGL_2(\F_{16})\) agree on every braid and give different
answers on \(D_*\). The order of operations matters. We fold to
three strands before reducing the two resulting matrices modulo two.

The unreduced Burau matrix fixes a specified vector, preserves a
Hermitian form and becomes a permutation matrix at \(t=1\).
Let \(\Gamma\) be the group defined by these conditions over
\(\Lambda\) and \(\Gamma'\) its restriction to the orthogonal
complement of the fixed vector. Salter \cite[Question~1.1]{S}
asked whether the maps from the braid group to these groups
modulo their centres are surjective. We show that both images
have infinite index and compare two ways to detect the missing cosets.

Write \(\mathcal G\) for either four-strand target or its quotient
by its centre, and \(\mathcal B\) for the corresponding braid image.
Write \(\widehat{\mathcal G}\) for the profinite completion and
\(\mathcal G_{\rm cong}\) for the inverse limit of the images in
all finite quotient rings of \(\Lambda\). In the central quotient
we divide each finite image by the image of the centre.
Let \(c_{\mathcal G}:\widehat{\mathcal G}\to\mathcal G_{\rm cong}\)
be the natural surjection. Bars on subgroups denote closure in
the profinite completion. Put
\[
  P=\overline{\mathcal B},\qquad Q=c_{\mathcal G}(P),\qquad
  \mathcal C=\ker c_{\mathcal G},\qquad \mathcal C_B=\mathcal C\cap P.
\]
By compactness \(Q\) is the congruence closure of the braid image.
All homomorphisms between profinite groups below are continuous.

\begin{theorem}\label{thm:kernel}
Both \(\mathcal C\) and \(\mathcal C_B\) surject onto the free
profinite group of countably infinite rank, with a countable free
basis converging to the identity. In particular each surjects onto
\[
                      \prod_{m\ge5} A_m^{\mathbb N}.
\]
\end{theorem}

The size of the congruence kernel alone therefore says little
about which braid cosets escape detection by Laurent reductions.
The relevant object is the compact space
\begin{equation}\label{eq:cosets}
   c_{\mathcal G}^{-1}(Q)/P=\mathcal C P/P
                \ \cong\ \mathcal C/\mathcal C_B.
\end{equation}
Indeed \(c\mathcal C_B\mapsto cP\) is a continuous bijection
between compact Hausdorff spaces. We use cosets \(gH\) throughout
and make no assumption of normality.

\begin{theorem}\label{thm:open}
In the reduced target \(Q\) is the inverse image of the braid
image under reduction modulo the single ideal
\begin{equation}\label{eq:oneideal}
        \mathfrak a=(2304,(t^2-1)^2(t^2-t+1)(t^2+1)).
\end{equation}
The same holds after restriction from the unreduced target and
after dividing by the image of the centre. In particular \(Q\)
is open. The matrix \(W_0\) itself belongs to
\(c_{\mathcal G}^{-1}(Q)\).
\end{theorem}

\begin{theorem}\label{thm:comparison}
The space \eqref{eq:cosets} maps continuously onto the profinite
completion of the orientation-preserving triangle group
\(\Delta(5,5,5)\). Already the discrete elements passing all
finite Laurent braid tests realize every element of this triangle
group. Also there is a group epimorphism
\(\mathcal C\to\widehat\Z^{\,2}\) killing \(\mathcal C_B\).
In particular \(P\) has infinite index.
\end{theorem}

We compute the joint image of these invariants in
Section~\ref{sec:joint}. The group epimorphism measures a defect
in abelianization after folding at \(-1\). The triangle coordinate
compares that fold with a second route through a root of unity.

\subsection*{A free subgroup in the difference}
Here is a family of discrete witnesses which can be tested
simultaneously.

\begin{theorem}\label{thm:closures}
The four conjugates \(D_0,\ldots,D_3\) of \(D_*\) in
\eqref{eq:construction} freely generate a subgroup \(\mathcal F\)
in each \(\mathcal G\). For any homomorphism \(\psi:\mathcal F\to E\)
to a finite group, there is a finite quotient of \(\mathcal G\)
separating every \(f\) with \(\psi(f)\ne1\) from all of \(\mathcal B\).
Moreover
\[
  \overline{\mathcal F}\cong\widehat{\mathcal F},\qquad
  \overline{\mathcal F}\cap\overline{\mathcal B}=1,\qquad
  c_{\mathcal G}(\overline{\mathcal F})
      \subseteq c_{\mathcal G}(\overline{\mathcal B}).
\]
The congruence kernel \(\ker c_{\mathcal G}\) contains a closed
subgroup isomorphic to \(\widehat{\mathcal F}\).
\end{theorem}

Thus each nonidentity word can be detected, since free groups are
residually finite. The finite quotient may depend on the word.
The copy in the kernel uses different generators from the original
four matrices. We construct it by correcting each generator by a
limit of braids.

For the approximation, write \(M\) for reduced Burau. We identify
\(\Gamma\) with \(\Gamma'\) by restriction in Section~\ref{sec:target}
and work with matrices before passing to central quotients.
The \emph{fold} \(B_4\to B_3\) identifies \(C\) with \(A\)
and retains \(A,B\). Let \(K\) be its kernel and \(N=[K,[K,K]]\).

\begin{theorem}\label{thm:approx}
For every finite list of finite-index ideals \(I_1,\ldots,I_m\) of
\(\Lambda\) and every \(r\ge1\) there is an injective homomorphism
\(\varphi:\mathcal F\to M(N)\) such that, for every \(g\in\mathcal F\),
\[
 \varphi(g)\equiv g\pmod{I_\nu}\quad(1\le\nu\le m),
 \qquad
 \varphi(g)\equiv g\pmod{(t-1)^r}.
\]
The same congruences hold for the unreduced lifts using the same braids.
\end{theorem}

Thus \(\mathcal F\) lies in the closure of \(M(N)\) for the topology
generated jointly by finite Laurent reductions and integral Taylor
tests. A single choice of four braids works for every word once
the tests are fixed. The choice can depend on the tests.
Even the single test modulo
\((t-1)^r\) retains \(r\) \emph{integer} coefficients per entry.

\subsection*{Two ways to fold}
At \(t=-1\) a two-dimensional quotient remembers the fold
projectively. We can evaluate that fold at \(t_{10}=-e^{2\pi i/10}\).
Alternatively, specialize the four-strand matrix at \(t_{10}\)
first, choose a braid with that matrix, then fold and evaluate
projectively. The first map \(\alpha_{10}\) uses the integral
action on a plane. The second map \(\beta_{10}\) requires both
existence and independence of the chosen braid. An integral
descent proves existence, and Dlugie's kernel theorem gives
independence.

The maps agree on braids. On \(W_0\) they give \(1\) and
\(b^{-48}=b^2\), where \(b\) is the second projective three-braid
generator of order ten. This one discrepancy generates the entire
pure image under conjugation by the diagonal. It also gives the
rotation used to prove freeness in Section~\ref{sec:disk}.

\begin{theorem}\label{thm:product}
Let \(\mathcal T=\Delta(2,3,10)\) be the orientation-preserving
triangle group, and \(\epsilon:\mathcal T\to S_3\) the permutation
quotient of its three-braid presentation. Then
\[
 (\alpha_{10},\beta_{10})(\mathcal G)
   =\{(u,v)\in\mathcal T^2:\epsilon(u)=\epsilon(v)\}.
\]
A subgroup of index \(150\) in \(\mathcal G\) retracts onto
\(\mathcal F\). There is also a subgroup \(\mathcal J\) of index
\(3750\) containing \(\mathcal F\) and a surjection
\(\Theta:\mathcal J\to\mathcal F\times\mathcal F\) with
\[
 \Theta(f)=(1,f)\quad(f\in\mathcal F),\qquad
 \Theta(\mathcal B\cap\mathcal J)=\diag\mathcal F .
\]
\end{theorem}

The subgroup generated by the braids and \(W_0\) already realizes
this fibre product. Thus Theorem~\ref{thm:open} will give the
discrete assertion of Theorem~\ref{thm:comparison} by taking
the pointwise difference \(\beta_{10}\alpha_{10}^{-1}\).

\subsection*{Why congruences miss the obstruction}
In finite rings one must match local conditions simultaneously.
We first remove an explicit braid word which fits the commutator at
several roots to first order \emph{over the integers}. This retains
common divisibility conditions when roots coalesce modulo a prime.
At 2, for instance, \(1,-1\) and the fourth roots of unity all
reduce to the same point. Two commutator operations there propagate
a calculation in two successive Taylor degrees to arbitrary depth.
For large orders we show that the finite images are perfect and
recover the parameter orbit from conjugation by one braid generator.
This rules out unwanted identifications between simple quotients.

These steps give one braid approximating \(D_*\). We recover integral
Taylor coefficients by induction through additive lattices. Then we
alter the approximant by words invisible to all the prescribed tests.
At an auxiliary real parameter these words have rank-one limits,
allowing a second ping-pong argument, this time \emph{inside} the braid image.

\subsection*{The remaining separation problem}
Is every discrete element of \(P\) a braid matrix? Equivalently,
is \(\mathcal B\) closed in the topology on \(\mathcal G\) defined
by all its finite group quotients? The following simultaneous
condition reduces the problem. A first jet records both value
and first derivative. Set \(t_d=-\exp(2\pi i/d)\).

\begin{theorem}\label{thm:match}
In the reduced target before the central quotient, let a discrete
element have image in \(P\). One braid matches its determinant,
first jets at \(1,-1\), value modulo \(t^2-t+1\), action modulo
the radical at \(i\), and full matrices at \(t_8,t_{10},t_{18}\).
\end{theorem}

The three full specializations here have infinite image. The
difficulty is to realize them together with the integral conditions.
Section~\ref{sec:separability} gives the precise remaining closure
problem in \eqref{eq:reduction}.

\subsection*{Recognizing a single conjugate}
Put \(L=M(K)\), \(x=CA^{-1}\), \(y=BxB^{-1}\). Inside the reduced
target let \(J_0\) consist of matrices of determinant one with
trivial projective action on the quotient plane at \(-1\).
We have \(L=\langle x,y\rangle\le J_0\). The centralizer of
\(x\) in \(J_0\) is exactly \(\langle x\rangle\), so the conjugate
\(gxg^{-1}\) determines whether \(g\in J_0\) belongs to \(L\).
Closedness of the \(L\)-orbit of \(x\) relative to its \(J_0\)-orbit
would therefore suffice for braid separability
(Theorem~\ref{thm:frame}).

Theorem~\ref{thm:apartment} characterizes membership in \(L\) in
the building at infinity. Among the translates of the standard vertex by \(J_0\),
its four nearest neighbours are given by \(x^{\pm1}\) and
\((x^{-1}y)^{\pm1}\). Joining all such neighbours gives the
\(L\)-orbit of the vertex as its connected component. For \(g\in J_0\), the
apartment of the eigenlines of \(gxg^{-1}\) meets this component
exactly when \(g\in L\).

Consider \(g=D_*\) from the opening example. Both folds now
give the same answer on \(gxg^{-1}\) and \(x\). Nevertheless,
a finite quotient distinguishes their orbits under the image
of \(L\). Theorem~\ref{thm:finite-orbit} counts \(5^7\) orbits
in this quotient, of which \(5^6\) have representatives that
every finite Laurent reduction puts in the orbit of \(x\).
The quotient sees the conjugator through its commutator with
\(x^2\) in a nilpotent image of the pure braid group. It is
trivial on the simultaneous kernel in \eqref{eq:reduction}.

\subsection*{Plan of the proof}
We reserve \(P,Q\) for the two closures in the introduction
and from Section~\ref{sec:modular} onwards. In the intervening
matrix calculations these letters have local meanings.
Sections~\ref{sec:target}--\ref{sec:disk} prove infinite index
directly. Sections~\ref{sec:ten}--\ref{sec:retract} identify the
joint image and construct the retraction. Section~\ref{sec:closures}
proves Theorem~\ref{thm:closures} assuming Theorem~\ref{thm:approx},
proved in Sections~\ref{sec:local}--\ref{sec:free}.

There are two routes to alternating quotients.
Sections~\ref{sec:twelve} and~\ref{sec:modular} use twelve free
factors and a Sylow obstruction for linear groups of degree at most
four. This gives a direct argument in degrees at least \(49\).
For Theorem~\ref{thm:kernel} we return to approximation.
The local proof shows that a short list of tests suffices for
membership in the congruence closure of \(M(K)\). It allows us
to lift a normal subgroup of a free profinite group through
\(\mathcal C_B\). We then solve the tests explicitly to prove
Theorem~\ref{thm:open} in Section~\ref{sec:finite-test}.
To compute the two kernel images exactly we need one further
integral matrix, obtained from a three-strand example of Lee.

\subsection*{Relation to earlier results}
Lee \cite[Theorems~1.1 and~1.2]{L} gives four-strand counterexamples
assuming faithfulness of Burau, including one commuting with a
standard generator. The Main Theorem of the preprint of Bharathram,
Birman and Brendle \cite{BBB} states this faithfulness. Combining the
two results would already give nonsurjectivity. Our proof uses neither
result and gives free subgroups and double-coset separation.
Salter \cite[Theorem~A and Corollary~B]{S} proves density for the
\((t-1)\)-adic topology for at least five strands.
Theorem~\ref{thm:approx} concerns a specified subgroup at four
strands, keeps the fold trivial and includes arbitrary finite ring
tests. The finite criterion of Theorem~\ref{thm:open} concerns
the Laurent congruence topology. It does not settle density in
the integral \((t-1)\)-adic topology.

\section{The integral target and its centre}\label{sec:target}

A bar sends \(t\) to \(t^{-1}\), and a star is conjugate transpose.
In Salter's convention \cite[Definitions~2.1, 2.3 and 2.5]{S}
the generator block is
\(\left(\begin{smallmatrix}1-t&1\\t&0\end{smallmatrix}\right)\).
Write \(v_0=(1,t,t^2,t^3)^T\), \(v=tv_0\), \(\mathbf1=(1,1,1,1)^T\),
and let \(J\) have diagonal 1, lower entries \(-t\) and upper
entries \(-t^{-1}\). The target is
\[
 \Gamma=\{X\in\mathrm{GL}_4(\Lambda):
       Xv=v,\ X^*JX=J,\ X(1)\text{ is a permutation matrix}\}.
\]
The reduced target \(\Gamma'\) is its restriction image on
\(v^\perp\). Since \(Jv_0=-t(1+t)\mathbf1\), this lattice is
\(\ker\mathbf1^T\), and \(\mathbf1^T X=\mathbf1^T\) follows as well.

In Lee's convention \cite[Definition~2.1 and Question~2.2]{L}
the block is transposed. Set \(H_0=\operatorname{diag}(1,t,t^2,t^3)\).
Then \(L=H_0^{-1}XH_0\) gives that block on the \emph{same braid word}.
The conditions are
\[
 L\mathbf1=\mathbf1,\quad v^TL=v^T,\quad
 \bar L J L^T=J,\quad L(1)\text{ a permutation matrix}.
\]
Indeed \(H_0^*=H_0^{-1}\) and direct multiplication gives
\(J^T H_0^{-1}JH_0=(1+t)(1+t^{-1})I_4\). Inverting and transposing
\(L^*(H_0^{-1}JH_0)L=H_0^{-1}JH_0\) over \(\mathbb Q(t)\) gives exactly
the displayed form identity, reversibly. The conjugation itself
is integral. Transposing every matrix instead would reverse products.

Let \(R\) have columns \(e_j-e_{j+1}\) for \(1\le j\le3\).
These form a basis of \(v^\perp\). In Lee's convention use
\(tH_0^{-1}R\), a basis of \(\ker v^T\). In either basis the three restrictions are
\[
       I-e_jG_{j,\bullet},\qquad
       G=\begin{pmatrix}1+t&-1&0\\-t&1+t&-1\\0&-t&1+t\end{pmatrix},
       \qquad R^*JR=(1+t^{-1})G .
\]
Write \(G_j\) for row \(j\) of \(G\). A \emph{Laurent isometry}
is a matrix \(D\in\GL_3(\Lambda)\) satisfying \(D^*GD=G\).

\subsection{Which isometries lift?}
Restriction is injective since \([R,v_0]\) has determinant
\(h=1+t+t^2+t^3\ne0\). This only splits the space over the
fraction field. To see the integral condition, write
\[
      \eta=(1,1+t,1+t+t^2)^T,\qquad
      R\eta=v_0-he_4,\qquad G\eta=h e_3 .
\]
For \(D\in\mathrm{GL}_3(\Lambda)\) preserving \(G\), the unique
rational lift fixing \(v_0\) is
\[
       \widehat D=[R,v_0]\operatorname{diag}(D,1)[R,v_0]^{-1}.
\]
It preserves \(J\) by orthogonality. In the unimodular basis
\([R,e_4]\) the last column is determined by
\[
         \widehat D e_4=e_4+R(\eta-D\eta)/h.
\]
Thus integrality is equivalent to \(D\eta\equiv\eta\bmod h\).
The determinant is already a unit. The permutation condition
at 1 still has to be checked.

\subsection{The centres}

A central element of \(\Gamma'\) commutes with \(A,B,C\), hence
preserves the three \((-t)\)-eigenlines \(\Lambda e_j\). The
adjacent nonzero entries force the three diagonal entries to
coincide. A scalar \(\lambda I_3\) has \(\lambda=\pm t^n\) and
its lift is integral only if \(h\mid 1-\lambda\) by the first
entry of \(\eta\). At \(i\) this forces \(n\) even, at \(-1\)
the sign must then be positive, and at \(i\) again \(4\mid n\).
Conversely \((ABC)^4=t^4 I_3\). Therefore
\[
       Z(\Gamma')=\langle t^4 I_3\rangle,\qquad
       Z(\Gamma)=\langle\widehat{t^4 I_3}\rangle .
\]
Both are contained in the respective braid images. In particular
passing to either central quotient changes none of the coset or
double-coset comparisons. A scalar isometry such as \(tI_3\) need not
belong to the restriction image specified by \cite[Definition~2.5]{S}.

\subsection{A reflection in the target}
The construction uses a vector whose norm for \(G\) is \(1+t\),
the same as that of each standard basis vector. This gives another
isometry of the same rank-one form as a braid generator.

Use \([g,h]=ghg^{-1}h^{-1}\). Put
\begin{equation}\label{eq:construction}
 \begin{gathered}
 c=t+t^{-1},\quad f=(1,1,1)^T,\quad g=(t,t-1,-1)^T,\\
 p=(1-c)f+(t^{-1}-1)g,\qquad U=I-p p^*G,\\
 x=CA^{-1},\quad T=x^{-1}Bx,\quad W_0=B^{-14}T^{-35}U,\qquad
 L_0=AB^4 CB^{-4},\\
 M_*=W_0L_0W_0^{-1},\qquad D_*=[W_0,L_0]=M_*L_0^{-1},
 \\
 D_j=B^{-48j}D_* B^{48j}\quad (0\le j\le3),\qquad
 \mathcal F=\langle D_0,D_1,D_2,D_3\rangle .
 \end{gathered}
\end{equation}
In fact \(S=[e_2,f,g]\) satisfies
\(S^*GS=(1+t)\operatorname{diag}(1,1,c)\), and
\((1-c)^2+c(t-1)(t^{-1}-1)=1\). Hence \(p^*Gp=1+t\),
\(U^*GU=G\) and \(\det U=-t\). The form calculation follows
also from \(G^*=t^{-1}G\). Since \(G\eta=h e_3\), we have
\(U\eta-\eta=-h p\bar p_3\). Moreover \(x f=e_2\), so
\(T=I-ff^*G\) and \(p(1)=-f\) gives \(U(1)=T(1)\).
The lifts thus agree at \(1\) since \(h(1)=4\ne0\). This proves
\(U\in\Gamma'\) and puts \(W_0,M_*,D_j\) in the target without
using approximation.

To identify the matrices and compute their specializations, set
\[
 Y=\diag(-t,1),\quad E=\operatorname{diag}(1,-1),\quad
 Z=\begin{pmatrix}1-c&-c(t-1)\\1-t^{-1}&c-1\end{pmatrix},
 \qquad \Delta=(ACB)^2.
\]
Multiplication gives
\[
 \begin{aligned}
 BS&=S\operatorname{diag}(-t,I_2),&
 TS&=S\operatorname{diag}(1,Y),\\
 \Delta S&=t^2 S\operatorname{diag}(-1,Z),&
 US&=S\operatorname{diag}(1,EZYZE).
 \end{aligned}
\]
In particular \(W_0\) commutes with \(B\), and we will also use
\(W=(-t)^{14}W_0\) in a calculation modulo a polynomial.
The scalar cancels in conjugations, but it matters for
membership in the target. At \(t=i\) it equals \(-1\), so
\(W\) fails the integral lift condition.

At \(1\) we have \(W_0(1)=I\) since \(B(1),T(1)\) are involutions.
At \(-1\) set \(a_0=(1,0,-1)\). Then \(B,T,U\) specialize to
\(I-e_2a_0,\ I-fa_0,\ I-7(5,7,5)^T a_0\), respectively.
All cross products of the subtracted terms vanish. Since
\(14e_2+35f=7(5,7,5)^T\), also \(W_0(-1)=I\). This avoids
inverting the singular \(S(-1)\).

\section{Two projective folds}\label{sec:fold}
Throughout Sections~\ref{sec:fold} and~\ref{sec:disk}, \(d\) denotes the order of \(-t\).
The projective comparison is made on the subgroup generated by
the braid image and one extra matrix.

Fix \(d=10\) or \(18\), \(q=\exp(2\pi i/d)\), \(t_d=-q\).
The folded two-dimensional generators at a variable \(t\) are
\[
 a=\begin{pmatrix}-t&1\\0&1\end{pmatrix},\qquad
 b=\begin{pmatrix}1&0\\t&-t\end{pmatrix}.
\]
On \(\mathcal E=\langle M(B_4), W_0\rangle\) we construct
homomorphisms \(\alpha_d,\beta_d\) to \(\mathrm{PGL}_2(\mathbb C)\)
agreeing on every braid matrix.

\subsection{Recovering the projective fold at minus one}
At \(-1\), the map \(\pi(z)=(z_1-z_3,z_2)\) intertwines \(A,B,C\)
with \(a,b,a\). The matrix \(G(-1)\) is the pullback under \(\pi\)
of \(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
Every member of \(\Gamma'\) therefore preserves the radical and
acts on the integral quotient by an element of \(\SL_2(\Z)\).
By the Euclidean algorithm \(a(-1),b(-1)\) generate this group.
Thus we can define the first map on all of \(\Gamma'\).

For a given isometry choose a three-braid inducing the same
projective action at \(-1\) and evaluate its projective Burau matrix at \(t_d\).
This defines \(\alpha_d\). Indeed, modulo the central element
  \((ab)^3\), write \(s=aba,\ z=ab\) with \(s^2=z^3=1\).
  After cyclic reduction, any word left is a single letter or a
  product of \(z^{-1}s=a,\ zs=b^{-1}\), up to cyclic permutation.
  The letters are nonscalar at \(-1\), and a nonempty such product
  of nonnegative elementary unipotents has a positive off-diagonal
  entry. Thus only central powers give the identity projectively,
  and \((ab)^3=t^3I\) for all parameters.

\subsection{Folding after specialization at a root of unity}
At \(t_d\), \(\det S=1+t_d\ne0\) and \(Y^{d/2}=-E\). Since
  \(Z^2=I\), the formula for \(US\) gives an \emph{exact} lift
  \[
                 U(t_d)=(T^{d/2}\Delta T\Delta^{-1}T^{-d/2})(t_d).
  \]
  Thus every member of \(\mathcal E\) specializes to a braid
  matrix. Fold any realizing braid, then evaluate projectively
  at \(t_d\) to define \(\beta_d\).

For well-definedness in the second step use
Dlugie \cite[Theorem~1.3, Lemma~3.2 and \S5.1]{D}.
His reduced generators agree with ours. For \(n=4\) the rows
\((d,j,\ell)=(10,5,5),(18,3,9)\) put the \emph{linear} kernel
in the normal closure of
\[
             A^d,\qquad ((AB)^3)^j,\qquad ((ABC)^4)^\ell ,
\]
where the latter two elements are powers of the three-strand and
four-strand full twists. The first folds to the identity since
\(a,b\) have distinct eigenvalues \(1,q\). The twists fold to
scalars by \((ab)^3=t^3 I\) and \((aba)^4=t^6 I\).
For order ten, Dlugie \cite[Remark~5.3]{D}
distinguishes the fifth point among five equal curvatures.
The mixed collision has full angle \(2\pi/5\). For order
eighteen the curvatures are \(2\pi(4,4,4,4,2)/9\) and the
mixed angle is \(2\pi/3\). Thus the kernel comparison applies
in both cases. This proves well-definedness
on the entire specialized braid image. We show in
Section~\ref{sec:ten} that for \(d=10\) the latter contains
the specialization of every member of \(\Gamma'\).

\subsection{The discrepancy}
Both maps kill the centre computed above. With projective
notation at \(t_d\), put \(P=b^{-48}\) and \(L=ab^4ab^{-4}\).
The lift of \(U\) folds projectively to \(b\), since \(T\)
folds to \(b\) and \(\Delta\) to \((a^2b)^2=t^3I\).
Consequently
\[
\begin{array}{c|ccc}
 &W_0&M_*&D_*\\ \hline
 \alpha_d &1& L&1\\
 \beta_d  &P& PLP^{-1}&P Q^{-1}
\end{array}
\qquad Q=LPL^{-1}.
\]
As \(P\ne1\), \(W_0\) already gives a counterexample commuting
with a standard generator. Conjugation by a braid can change
that generator to \(C\).

\section{Separating the braid cosets}\label{sec:disk}

\begin{theorem}\label{thm:index}
In each of Salter's four-strand targets there is an explicit free
subgroup \(\mathcal F\) of rank four which embeds in the central
quotient and there intersects the braid image trivially. In
particular, the image has infinite index in both central quotients.

For each of the two matrices \(D_*,M_*\) of \eqref{eq:construction},
the integer powers represent distinct left cosets and distinct right
cosets of the braid image. Even the nonnegative powers represent
distinct double cosets. These statements hold before and after the
central quotient.
\end{theorem}

Funar and Kohno \cite[Definition~3.1 and Proposition~3.4]{FK}
describe the projective group of the squared three-braid
generators for \(q=\exp(2\pi i/d)\), even \(d\ge8\), by rotations
in a triangle of angles \(2\pi/d\). Here the relevant rotations
are \(P\) and its \emph{conjugate} \(Q\). We check their separation
directly. We do not use a presentation of the full linear image
(see \cite[\S5.2]{D}
for the correction at multiples of three).

Set \(X=q+q^{-1}\), so
\(3/2<(1+\sqrt5)/2\le X<2\). The upper \(2\times2\) block of
\(G/(1+t)\) is a Hermitian form preserved by \(a,b\).
The \(b\)-eigenvectors \(e_2\) and \((1,t/(1+t))^T\) are
orthogonal with norms squared \(1\) and \(-(X-1)/(2-X)\).
Normalize the latter to norm squared \(-1\). In this basis
positive lines \([1:z]\) give the unit disk, \(b\) acts by
\(z\mapsto q^{-1}z\), and \(P\) has order
\[
             k=d/\gcd(d,48)=5\ \text{or}\ 3
\]
respectively. The centre of \(Q\) is \(L(0)\). In the original
basis \(L_{12}=(t-1)/t^2\), so the squared modulus of the
negative coordinate of \(Le_2\) in the normalized basis is
\[
        m^2=|L_{12}|^2\frac{X-1}{2-X}
            =\frac{(2+X)(X-1)}{2-X}>\frac72 .
\]
The positive coordinate has squared modulus \(1+m^2\).
Rotating the disk we may take \(L(0)=\rho>0\), where
\[
     \rho^2=\frac{m^2}{1+m^2}>\frac79>\frac34,\qquad
     \rho>\cos(\pi/k).
\]

\subsection{Ping-pong in the disk} The disk involution
\(I_\rho(z)=(\rho-z)/(1-\rho z)\) exchanges \(0,\rho\).
The closed half of the open disk with \(|z|\ge|I_\rho(z)|\)
satisfies
\[
       2\operatorname{Re}z\ge\rho(1+|z|^2).
\]
For a point in this half,
\(\cos(\arg z)\ge\rho(1+|z|^2)/(2|z|)>\cos(\pi/k)\).
Thus it lies in \(|\arg z|<\pi/k\), as illustrated in
Figure~\ref{fig:disk}. Every nontrivial power of
\(P\) sends this half into the strict opposite half. Conjugating
by \(I_\rho\) shows the reverse property for \(Q\), since a disk
automorphism fixing zero is a rotation. Start on the bisector
\(|z|=|I_\rho(z)|\), which meets the real interval \((0,\rho)\).
Every nonempty alternating product of nontrivial powers takes
this point off the bisector. Hence \(\langle P,Q\rangle=C_k*C_k\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.72]
 \pgfmathsetmacro{\xx}{2*cos(36)}
 \pgfmathsetmacro{\mm}{(2+\xx)*(\xx-1)/(2-\xx)}
 \pgfmathsetmacro{\rr}{sqrt(\mm/(1+\mm))}
 \pgfmathsetmacro{\rad}{sqrt(1/\mm)}
 \begin{scope}
  \clip (0,0) circle (1);
  \filldraw[fill=ink!19,draw=ink,thick] (1/\rr,0) circle (\rad);
  \foreach \a in {72,144,216,288}{
   \begin{scope}[rotate=\a]
    \filldraw[fill=rust!10,draw=rust,thick] (1/\rr,0) circle (\rad);
   \end{scope}
  }
 \end{scope}
 \draw[thin] (0,0) circle (1);
 \draw[ink,dashed] (36:1)--(0,0)--(-36:1);
 \fill (0,0) circle (.026) node[left] {\small \(0\)};
 \fill[ink] (\rr,0) circle (.026) node[right=5pt] {\small \(\rho\)};
 \draw[->,rust,thick] (0.50,0) arc(0:-72:0.50);
 \node at (-0.21,-.47) [rust] {\small \(P\)};
 \node at (1.45,.57) [ink,right] {\small \(\lvert z\rvert\ge\lvert I_\rho(z)\rvert\)};
 \draw[ink] (.85,.21)--(1.31,.57)--(1.46,.57);
 \node at (1.45,-.57) [rust,right] {\small image under \(P\)};
 \draw[rust] (.39,-.78)--(1.30,-.57)--(1.46,-.57);
\end{tikzpicture}
\caption{At \(d=10\) the half containing \(\rho\) lies strictly
inside a sector of angle \(2\pi/5\). Its images under the four nontrivial powers of \(P\) are disjoint from it. The dashed rays bound the sector.}
\label{fig:disk}
\end{figure}

\subsection{The four generators}
For \(0\le j\le k-2\), the images
\[
       \beta_d(D_j)=P^{j+1}Q^{-1}P^{-j}
\]
freely generate the kernel of \(P,Q\mapsto1\) in \(\Z/k\)
on \(\langle P,Q\rangle=C_k*C_k\), where \(C_k\) denotes a cyclic
group of order \(k\). Indeed, put \(h_i=P^iQP^{-i-1}\) for
\(i\bmod k\). The kernel has presentation
\[
  \langle h_0,\ldots,h_{k-1}\mid h_0h_1\cdots h_{k-1}=1\rangle .
\]
To see this, adjoin an element \(P\) of order \(k\) acting by
cyclic shift. The shift preserves the relation, and substituting
\(Q=h_0P\) recovers precisely \(P^k=Q^k=1\). This exhibits the
free product as a semidirect product with the indicated kernel.
Eliminating \(h_{k-1}\) leaves the first \(k-1\) inverses
\(h_i^{-1}=\beta_d(D_i)\) as a free basis.

Order ten detects all four generators freely, and order eighteen
independently detects the first two. Since \(\alpha_d(D_j)=1\),
no nonempty reduced word can be a braid matrix even up to the
centre. Distinct elements of \(\mathcal F\) represent different
left and right cosets since \(g^{-1}h\) and \(gh^{-1}\) are nonidentity elements of \(\mathcal F\) whenever \(g\ne h\) in \(\mathcal F\).

\subsection{Powers and double cosets}

For \(g\in\mathcal E\) the conjugacy class of
\(\beta_d(g)\alpha_d(g)^{-1}\) is constant on braid double cosets,
since right multiplication cancels and left multiplication
conjugates. The centre has already been absorbed into the braid
image. For \(D_*^n\) the comparison is \([P,L]^n\).
For \(M_*^n\) it is \([P,L^n]\). We show that both distinguish
all \(|n|\), at either order.

Use determinant-one lifts for \(L\) by setting \(L'=q^{-1}L\)
in matrix notation. Multiplication in the original basis gives
\[
     \operatorname{tr}L'=-X(X^3+X^2-2X-1)<-2 .
\]
Indeed the bracket increases from \(13/8\) at \(X=3/2\).
Write the two eigenvalues as \(-e^{\pm\tau}\), \(\tau>0\).
In the normalized basis \(L'\in\mathrm{SU}(1,1)\), so its two
off-diagonal entries have modulus \(m\). Diagonalization, or
Cayley--Hamilton, gives the common modulus for \((L')^n\) as
\(m|\sinh(n\tau)|/\sinh\tau\). For \(P=\operatorname{diag}(q^{-48},1)\)
direct multiplication now gives
\[
  \operatorname{tr}[P,(L')^n]
    =2+|1-q^{-48}|^2 m^2\,\frac{\sinh^2(n\tau)}{\sinh^2\tau}.
\]
In particular \([P,L']\) has determinant one and trace greater
than two, so the trace of its \(n\)-th power also increases
strictly with \(|n|\). Squared trace of a determinant-one lift
is invariant under projective conjugacy. Thus the nonnegative
powers give distinct double cosets. No nonzero power of either
matrix belongs to the braid image, giving distinct one-sided
cosets for all integer powers. This finishes the proof of Theorem~\ref{thm:index}.

\section{The integral image at order ten}\label{sec:ten}

Write \(H_d=M(B_4)(t_d)\) and let \(\mathcal U_d\) consist of all
invertible matrices over \(\Z[t_d]\) preserving the Hermitian form
\(\mathfrak h_d=G(t_d)/(1+t_d)\). Prefixing a group by
\(\mathrm P\) denotes its projective image. We first determine
exactly which isometries occur at ten.

\begin{proposition}\label{prop:ten}
In the reduced lattice,
\[
 \Gamma'(t_{10})=H_{10},\qquad [\mathcal U_{10}:H_{10}]=10,
 \qquad [\mathrm P\mathcal U_{10}:\mathrm P H_{10}]=5 .
\]
\end{proposition}

The arithmetic model for five equal weights is classical.
Koike \cite[\S3, Theorem~3.1(1)]{Koi}, citing Yamazaki and
Yoshida, describes the ordered monodromy and obtains the
permutation quotient \(S_5\) after adjoining \(\pm I\) to the
congruence subgroup. We give a direct calculation in the Burau
lattice to keep track of the scalar and the marked fifth point.
Only the projective specialization descends through the Laurent
centre, since \(t_{10}^4 I\ne I\).

For the proof put \(t=t_{10}\), \(\mathcal O=\mathbb Z[t]\),
\(\phi=-t-t^{-1}=(1+\sqrt5)/2\) and \(F=G/(1+t)\).
To the three simple roots \(e_1,e_2,e_3\) adjoin a fourth vector
\[
  d_4=-\eta/h,\qquad h=1+t+t^2+t^3=-t^4,\qquad
  D=I-d_4d_4^*G .
\]
Both \(h\) and \(1+t\) are units, with
\((1+t)^{-1}=-t-t^3\). We have \(Fd_4=-e_3/(1+t)\) and
\(d_4^*Fd_4=1\). Thus the four roots have the same tridiagonal
Gram pattern as the original three, and \(D\) is an integral
unitary reflection with eigenvalue \(-t\). It commutes with
\(A,B\) and satisfies \(CDC=DCD\). Indeed on adjacent roots
the two reflections have the displayed two-dimensional Burau
matrices and fix the common orthogonal complement. Moreover
\[
                         D^2=t^2(AB)^3\in H_{10}.
\]
On the span of \(e_1,e_2\) the twist acts by \(t^3\), and on
its orthogonal line \(\mathbb C d_4\) by one. The scalar \(t^2\)
is a power of the full-twist scalar \(t^4\).

\subsection{Descent on the negative coordinate}

We claim that \(\mathcal U_{10}=\langle A,B,C,D,-I\rangle\).
Set \(w=d_4+e_3/(1+t)\). In the basis \([e_1,e_3,w]\) of
determinant \((1+t)/h\) the form is
\(\operatorname{diag}(1,1,-\phi)\), since
\(|1+t|^{-2}=\phi^2\). The first two coordinates can be rotated
independently by tenth roots using \(A,C\). The braid \((ACB)^2\)
interchanges their lines by conjugating \(A,C\) to each other.

Here is a useful integral bound. If \(u=\sum_{i=0}^4 n_i t^i\)
with \(n_i\in\Z\) has modulus at most one at both places, then it is zero or
\(\pm t^i\). With a prime denoting the other embedding,
\[
  2|u|^2+2|u'|^2=\sum_{i<j}(n_i-n_j)^2\le4
\]
by summing over the four nontrivial fifth roots. A nonconstant
integer tuple has at least four unequal pairs, with equality in
this bound only for one entry differing by one from four equal
entries. This proves the claim about \(u\). In particular the
stabilizer of the negative line consists of monomial matrices
on the first two coordinates and a phase on the last, all
nonzero entries tenth roots. Indeed each positive column has
norm one at both places, so only one entry can be nonzero.
The rotations, interchange and scalar tenth roots above
therefore generate this stabilizer.

For \(g\in\mathcal U_{10}\) write \(gw=(x,y,z)\) in this basis.
Then
\[
  R=|z|^2\ge1,\qquad |x|^2+|y|^2=\phi(R-1),\qquad 0<R'\le1 .
\]
The last bound uses definiteness and \(z\ne0\).
Write \(R=a+b\phi\) with \(a,b\in\mathbb Z\), possible by
expanding \(z\bar z\) in the sums \(t^i+t^{-i}\).
If \(R>1\), then \(R-R'=b\sqrt5>0\) and
\(a-b/\phi>0\), so \(R\ge1+\phi=\phi^2\).
Use the interchange to ensure \(|y|\ge |x|\). Thus
\[
                    1/\sqrt2\ \le r=|y/z|\le\sqrt\phi .
\]
The last coordinate after \(D\) is
\(t y+(1+\phi(1+t))z\), with coefficient moduli \(1,\phi\).
First rotate \(y\) so the two summands are within \(\pi/10\)
of opposite directions. The new squared modulus divided by
\(R\) is at most
\[
           \phi^2+r^2-2\phi r\cos(\pi/10)<1 .
\]
Indeed \(c_0^2=\cos^2(\pi/10)=(2+\phi)/4>1/\phi\), so the
quadratic decreases throughout this interval. At the left
endpoint the strict inequality follows from
\(2\phi^2c_0^2-(\phi+1/2)^2=1/4\).
The decreasing values of \(R\) belong to a finite set since
\(R,R'\) are bounded. At \(R=1\) the matrix stabilizes the
negative line. This proves generation.

\subsection{Counting the cosets}

Let \(s_1,s_2,s_3,s_4=A,B,C,D\) in that order and
\(\mathcal L=\langle s_1,s_2,s_3,s_4\rangle\). There are at most
five right cosets of \(H_{10}\) in \(\mathcal L\), represented by
\(r_i=s_4\cdots s_i\) for \(1\le i\le4\) and \(r_5=1\).
Indeed \(r_i s_k\) equals \(s_k r_i\) for \(k<i-1\),
equals \(r_{i-1}\) for \(k=i-1\), and is \(s_{k-1}r_i\) for
\(k>i\) by the braid relation. For \(k=i\) use
\(r_i s_i=r_{i+1}s_i^2\). The element
\(c_i=r_{i+1}s_i^2 r_{i+1}^{-1}\) belongs to \(H_{10}\), since
\(c_4=D^2\) and \(c_i=s_i^{-1}c_{i+1}s_i\) for \(i<4\).
This suffices since the letters have finite order.

Modulo \(\mathfrak p=(1-t)\) the residue field is \(\mathbb F_5\).
The four roots become the successive differences of the five
coordinate vectors in
\[
 \{v\in\mathbb F_5^5:\textstyle\sum v_i=0\}/
                    \langle(1,1,1,1,1)\rangle .
\]
Indeed the relation has coefficients \(1,2,3,4\) and the form
is half the dot product. The reflections are the adjacent
transpositions. The permutation action is projectively faithful.
If a permutation acts as a scalar, each difference goes to a
multiple of itself up to a constant vector. A coordinate outside
both supports forces that constant to vanish, so every pair
is fixed setwise. Hence the reductions of \(\mathcal L,H_{10}\)
are \(S_5,S_4\), respectively, with \(-I\) outside \(S_5\).
The five cosets are distinct and adjoining \(-I\) doubles the
index. The scalar subgroup consists exactly of the tenth roots
and \(H_{10}\) contains precisely the fifth roots among them.
This gives the two asserted indices and
\[
      H_{10}=\{g\in\mathcal U_{10}:g\bmod\mathfrak p\in S_4\}.
\]
Every Salter restriction reduces to its \(t=1\) permutation
on the difference lattice modulo five. Conversely all braids
belong to Salter's target. This proves
Proposition~\ref{prop:ten}. In particular \(\beta_{10}\) is
defined on all of \(\Gamma'\), and both comparisons factor
through the central quotient.

\section{The joint image of the folds}\label{sec:triangle}

We include \(d=8\) here for use in Section~\ref{sec:twelve},
with the same convention \(t_d=-\exp(2\pi i/d)\).
For \(d=8,10,18\) let \(\mathcal T_d=\langle a,b\rangle\)
be the projective image at \(t_d\), and set \(X=a^2,\ Y=b^2,\ m=d/2\)
in this section and the next.
Here \(m\) is the order of the squares. At eighteen it is nine,
whereas \(P=b^{-48}\) has order three. We use exactly the
presentation on the \emph{projective squares} of Funar and Kohno
\cite[Definition~3.1 and Proposition~3.4]{FK}.
Their parameters \(m_{\rm FK}=1\), \(k_{\rm FK}=m=4,5,9\) give rotations through \(2\pi/m\)
at vertices of the triangle with angles \(\pi/m\), and
\[
  \mathcal K_d=\langle X,Y\rangle
     =\langle X,Y\mid X^m=Y^m=(XY)^m=1\rangle .
\]
This is the image of the pure three-braid group. Indeed
\[
        aYa^{-1}=Y^{-1}X^{-1},\qquad
        bXb^{-1}=X^{-1}Y^{-1}
\]
by the braid relation and \((ab)^3=1\). Hence the squares
generate a normal subgroup, and killing them gives at most
\(S_3\). To see the full presentation without any inference
from a linear kernel, take the abstract group
\[
  \langle a,b\mid aba=bab,\ (ab)^3=a^d=1\rangle
       =\langle s,z\mid s^2=z^3=(z^{-1}s)^d=1\rangle
       =\Delta(2,3,d),
\]
where \(s=aba,\ z=ab\), so \(a=z^{-1}s,\ b=sz^{-1}\).
In this abstract group let \(J=\langle a^2,b^2\rangle\).
The conjugation identities above imply normality and
\((a^2b^2)^m=1\), since \(a^2b^2\) is conjugate to \(b^{-2}\).
Thus the abstract triangle presentation for the two squares
maps onto \(J\), which maps onto \(\mathcal K_d\). The composite
is an isomorphism by Funar and Kohno, so \(J\to\mathcal K_d\)
is injective. The quotient by \(J\) is \(S_3\) by the usual
presentation with two transpositions.

If \(g\) maps to the identity matrix projectively, then
\([g,J]\) is contained in \(J\) and maps trivially, so \(g\)
centralizes \(J\). It therefore acts trivially on the
abelianization \((\mathbb Z/m)^2\) of \(J\). But \(a,b\)
act there as the two transpositions of the three distinct
vectors \([X],[Y],-[X]-[Y]\) fixing the first and second,
respectively. This action detects \(S_3\), so the kernel lies
in \(J\) and is trivial. Thus
\(\mathcal T_d=\Delta(2,3,d)\) and the permutation quotient
\(\epsilon_d:\mathcal T_d\to S_3\) has kernel \(\mathcal K_d\),
normally generated by \(b^2\). Pure braids map into the kernel
and their images include both squares.

\subsection{Matching permutations}
Now take \(d=10\) and omit the subscript from \(\epsilon\).
On the first coordinate \(\epsilon\alpha_{10}\) is the reduction
of the integral quotient action modulo two. Indeed the two
elementary matrices act as distinct transpositions on the
three nonzero vectors, giving the same identification with
\(S_3\). For any element of \(\Gamma'\) choose a braid realizing
its order-ten specialization. By reduction modulo \(\mathfrak p\)
and faithfulness of the \(S_4\) action, their permutations at
one coincide. Hence their reduced matrices at \(-1\) agree
modulo two and so do the induced actions via \(\pi\).
Since the comparisons agree on that braid, this proves
\(\epsilon\alpha_{10}=\epsilon\beta_{10}\) everywhere.

Conversely braids supply the entire diagonal and
\[
             (\alpha_{10},\beta_{10})(W_0)=(1,b^{-48})=(1,Y).
\]
Conjugating by the diagonal gives \(1\times\mathcal K_{10}\).
Together these generate the whole fibre product, already on
\(\mathcal E\). This proves the image assertion of Theorem~\ref{thm:product}.

\section{Retracting onto the four generators}\label{sec:retract}

Still at ten, rewrite the word \(L\) in \(\mathcal K_{10}\). We get
\[
  L=(aYa^{-1})^2XY^{-2}=Y^{-1}X^{-1}Y^{-3}.
\]
In \(\mathcal K_{10}\) take the index-five kernel of
\(X\mapsto1,\ Y\mapsto0\) in \(\mathbb Z/5\). It has presentation
\[
  \mathcal R=\langle Y_i\ (i\bmod 5)\mid Y_i^5=1,\
              Y_0Y_1Y_2Y_3Y_4=1\rangle,\qquad Y_i=X^iYX^{-i}.
\]
Indeed adjoining \(X\) of order five acting by cyclic shift
gives back exactly the triangle presentation, since
\((XY)^5=Y_1Y_2Y_3Y_4Y_0\). The shift preserves the relation
by cyclic permutation, so this is a semidirect product.

Here \(P=Y_0\) and \(Q=LPL^{-1}=Y_0^{-1}Y_4Y_0\). The free product
\(\mathcal V=\langle P,Q\rangle=\langle Y_0,Y_4\rangle\)
is a retract of \(\mathcal R\). Fix the two end generators
and send \(Y_1,Y_2,Y_3\) respectively to \(Y_0^{-1},1,Y_4^{-1}\).
This respects the product relation and the fifth powers.
The same formulas into the abstract free product on the end
generators prove there are no other relations there.

By Section~\ref{sec:disk}, the index-five kernel of \(P,Q\mapsto1\)
modulo five in \(\mathcal V\) is precisely
\(\beta_{10}(\mathcal F)\), with free basis \(\beta_{10}(D_i)\),
\(0\le i\le3\).

Let \(\mathcal H\) be its preimage under the retraction
\(\mathcal R\to\mathcal V\). We have
\([\mathcal K_{10}:\mathcal H]=25\) and
\([\mathcal T_{10}:\mathcal H]=150\).
Composing the restricted retraction with the inverse of
\(\beta_{10}|_{\mathcal F}\) gives \(r:\mathcal H\to\mathcal F\).
In particular \(\beta_{10}^{-1}(\mathcal H)\) already retracts
onto \(\mathcal F\) at index \(150\). To retain the braids on
the diagonal take
\[
 \mathcal J=(\alpha_{10},\beta_{10})^{-1}(\mathcal H\times\mathcal H),
 \qquad \Theta=(r\alpha_{10},r\beta_{10}):\mathcal J
                   \longrightarrow\mathcal F\times\mathcal F .
\]
The joint image contains \(\mathcal K_{10}^2\) at index six,
so \(\mathcal H^2\) has index \(6\cdot25^2=3750\) in that image.
It follows that \([\mathcal G:\mathcal J]=3750\) and \(\Theta\)
is onto. The full braid diagonal gives
\(\Theta(\mathcal B\cap\mathcal J)=\diag\mathcal F\),
whereas \(\Theta(f)=(1,f)\) on \(\mathcal F\). Killing two
basis elements in each factor gives a surjection
onto \(F_2\times F_2\), where \(F_s\) denotes a free group of
rank \(s\). This completes the proof of Theorem~\ref{thm:product}.

\section{Separating words and comparing closures}\label{sec:closures}

\subsection{A finite quotient for a single word}
Use \(\mathcal O=\Z[t_{10}]\) and the two order-ten comparisons.
Both have integral representatives since they take values in
the projective image of \(\langle a,b\rangle\) at \(t_{10}\).
If \(1\ne f\in\mathcal F\), its second matrix is nonscalar by
Section~\ref{sec:disk}. Reduce both comparisons modulo a rational prime
preserving a nonzero off-diagonal entry or diagonal difference
of a representative in \(\mathrm{GL}_2(\mathcal O)\).
Such primes exist by the integral power basis. Projective
reduction is well defined since two integral invertible lifts
differ by a scalar unit. In the finite product of matrix groups
modulo scalar units, \(f\) lands off the diagonal and every
braid lands on it.

For example, reduction modulo two suffices simultaneously for
\(D_0,\ldots,D_3\). The field is \(\mathbb F_{16}\) since
\(2\) has order four modulo five. The eigenvalues of \(P\)
remain distinct with ratio of order five, so a projective
centralizer must fix both eigenlines individually. But
\(L_{12}=(t-1)/t^2\ne0\) there, so \(L\) moves the \(e_2\)
line. This detects \([P,L]\) and its three conjugates.
The finite reduction is applied \emph{after folding}. Reducing
the original Laurent entries alone would miss every one of
these exceptions by Theorem~\ref{thm:approx}.

\subsection{A finite quotient for a family of words}
For the uniform assertion in Theorem~\ref{thm:closures} put
\[
  U_\psi=\ker((\psi\times\psi)\Theta),\qquad
  V_\psi=\bigcap_{g\in\mathcal G} gU_\psi g^{-1}.
\]
The latter is the kernel of the permutation action on the
finitely many cosets of \(U_\psi\). If \(f\in\mathcal F\) and
a braid \(b_0\) agree modulo \(V_\psi\), then \(b_0\) belongs
to \(\mathcal J\). Comparing \((1,\psi(f))\) with the diagonal
forces \(\psi(f)=1\). This handles all braids, including those
outside the subgroup on which \(\Theta\) was defined. The
quotient may depend on \(\psi\). No single finite quotient is
injective on the infinite group \(\mathcal F\).

The preceding construction gives
\(\mathcal F\cap V_\psi\subseteq\ker\psi\) for every finite
quotient of \(\mathcal F\). Thus the induced profinite topology
is full and the map \(\widehat{\mathcal F}\to\widehat{\mathcal G}\)
is injective with image the closure of \(\mathcal F\).
Any nonidentity point of \(\widehat{\mathcal F}\) survives
some \(\psi\). In the finite quotient by \(V_\psi\) its image
is represented by an element of \(\mathcal F\) with the same
nontrivial \(\psi\)-value, so it misses the braid closure.

\subsection{A closed subgroup in the congruence kernel}
We now use the approximation theorem proved independently in
Sections~\ref{sec:local}--\ref{sec:free}.
By Theorem~\ref{thm:approx} every basic neighbourhood of the
congruence image of \(f\in\mathcal F\) meets the image of
\(M(N)\), using the corresponding lifts in the unreduced case.
Passing to closures gives
\[
 c_{\mathcal G}(\overline{\mathcal F})
 \subseteq c_{\mathcal G}(\overline{M(N)})
 \subseteq c_{\mathcal G}(\overline{\mathcal B}).
\]
In particular for each \(D_j\) we may choose \(n_j\) in the
\emph{profinite} closure of \(M(N)\) with the same congruence image.
This is possible by compactness, since the image of that
closure is closed and contains \(M(N)\) in the inverse limit.

Both comparisons kill \(M(N)\) because its braid fold is
trivial. Thus \(M(N)\) lies in \(\ker\Theta\).
We have \(\overline{\mathcal J}=\widehat{\mathcal J}\)
inside \(\widehat{\mathcal G}\), since any finite-index subgroup
of \(\mathcal J\) has finite-index core in \(\mathcal G\).
The second coordinate of \(\Theta\) extends continuously to
\(\widehat\Theta_2:\overline{\mathcal J}\to\widehat{\mathcal F}\).
Consequently
\[
 D_j n_j^{-1}\in\ker c_{\mathcal G}\cap\overline{\mathcal J},
 \qquad \widehat\Theta_2(D_j n_j^{-1})=D_j.
\]
Sending the four free generators to \(D_j n_j^{-1}\) extends
to a continuous map from \(\widehat{\mathcal F}\), by taking
the compatible maps into all finite quotients. The map \(\widehat\Theta_2\) is a left inverse, so this gives the claimed closed
copy in the congruence kernel. Its generators are corrected
profinite elements. The original \(D_j\) remain nonidentity
in some Laurent reductions. Indeed a nonzero entry of \(D_j-I\)
survives modulo a suitable prime and \(t^m-1\) for \(m\) larger
than its exponent span. For a central quotient
take a diagonal difference or an off-diagonal entry of the
restriction to the difference lattice. There \(D_j\) is nonscalar
and every central element acts by a scalar. This proves
Theorem~\ref{thm:closures}.

\section{Reducing finite approximation to local calculations}\label{sec:local}

We turn to Theorem~\ref{thm:approx}. First we seek a single
element of \(N\) matching \(D_*\) on any prescribed finite list of
finite ring tests. Section~\ref{sec:small} treats the small orders
of the residue of \(-t\) and Section~\ref{sec:large} handles all
the remaining orders. We assemble the results in
Section~\ref{sec:combine}.

\subsection{The folding kernel}
With \(x=CA^{-1}\) as before, put \(y=BxB^{-1}\) and \(u=[x,y]\).
Then \(K=\langle x,y\rangle\). Indeed the quotient by the normal
closure of \(x\) has the presentation of \(B_3\). Conjugation
acts on the pair by
\[
 A:(x,y)\mapsto (x,x^{-1}y),\qquad
 B:(x,y)\mapsto (y,yx^{-1}y).
\]
To see this, substitute \(C=xA\) in \(AC=CA\) and \(CBC=BCB\),
then apply \(ABA=BAB\) by conjugation to \(x\).
Each output pair generates the same subgroup, so this subgroup is
normal, as \(C=xA\). In particular \([K,K]\) is generated by
\(K\)-conjugates of \(u\). All words in \(K\) have determinant one
under \(M\).

\subsection{The initial congruence}
Set
\[
 s=t-1,\qquad \rho=t^2-t+1,\qquad V=(t^2-1)\rho .
\]
At \(t=i\) a \emph{translation} is a matrix that fixes the radical
of \(G(i)\) pointwise and acts trivially on the quotient. In the
basis \(S(i)\) these are exactly
\[
 Q(r)=\begin{pmatrix} I_2&0\\r&1\end{pmatrix}
 \quad\text{for two-entry rows }r .
\]
These definitions of \(\rho\) and \(Q\) are local to the
approximation argument.

We will use
\[
 x=\begin{pmatrix}-1/t&1/t&0\\0&1&0\\0&t&-t\end{pmatrix},
 \qquad
 y=\begin{pmatrix}0&-1/t^2&1/t^2\\0&-1/t&-t+1/t\\t&-1&1-t\end{pmatrix}.
\]
In particular \(x(-1),y(-1)\) are translations for the radical
spanned by \(z=(1,0,1)^T\), with differences from the identity
\(-z(0,1,0),-z(1,1,-1)\), respectively. Multiplication gives
\(u\equiv t^2I\bmod V\), so \(N\) has trivial image modulo \(V\).
At \(i\), all braid generators fix the radical pointwise by their
rank-one formulas. On the quotient, \(x^2=y^2=-I_2\) and \(xy=-yx\).
Thus the commutator subgroup acts by scalars on this quotient
and \(N\) acts by translations. The quotient blocks of \(B,T,U\)
are respectively \(\diag(-i,1),\diag(1,-i),\diag(1,-i)\), and
that of \(L_0\) is \(-i I_2\). The formula for \(U\) fixes the
radical pointwise as well, so \(D_*(i)\) is a translation.

We now give the required integral word \(w\). Take
\[
 w=\prod_{i,j}[x^i y^j,u]^{r_{ij}}\in N
\]
in the order of the following columns, with all omitted exponents zero.
\[
 \begin{array}{c|rrrrrrrrrrr}
 i&0&0&0&0&2&4&4&4&3&3&6\\
 j&2&4&3&6&0&0&2&4&0&3&0\\ \hline
 r_{ij}&2&-4&2&-10&1&-3&4&-2&3&-2&18
 \end{array}
\]
The two identities to check are
\begin{equation}\label{eq:witness}
 W=(-t)^{14}W_0\equiv I\bmod V,\qquad
 [W,L_0]\equiv M(w)\bmod V^2 .
\end{equation}
For an explicit calculation, work in the power basis through degree
seven modulo \(V^2\). Replace \(t^{-1}\) by
\((1-V^2)/t\), and reduce each product by monic division.
For inverses of isometries one may use the adjugate divided by
the determinant, a signed power of \(t\). Compute \(W,L_0\)
from \eqref{eq:construction}. Reduction of \(W-I\) modulo \(V\)
gives zero. For the second identity subtract from \([W,L_0]-I\)
the sum of \(r_{ij}([x^i y^j,u]-I)\). All eight coefficients
of each of the nine entries vanish. This additive check suffices
since each summand is divisible by \(V\). It is also reproduced in
the supplement. As the scalar cancels in the commutator, the residual
\begin{equation}\label{eq:residual}
 H=D_*M(w)^{-1}
 \quad\text{satisfies}\quad
 H\equiv I\bmod V^2,\qquad H(i)\text{ is a translation}.
\end{equation}
It is a determinant-one Laurent isometry.

\subsection{Local tests and leading coefficients}
Every finite quotient of \(\Lambda\) is a product of finite local
quotients. Indeed its Jacobson radical is nilpotent by stabilization
of powers and Nakayama's lemma. Apply the Chinese remainder theorem
to sufficiently high powers of the maximal ideals. In a local test
write \(p\) for the residue characteristic and \(a\) for the residue
of \(t\). The order of \(-a\) is \(1,2,3\) or \(4\) only at the
roots of \(t+1,t-1,\rho,t^2+1\), respectively.
For these orders the residue image of \(N\) is trivial or a
translation group by the preceding identities. At order four
\(p\ne2\) and \(\det S=1+t\) is a unit. The kernels between
successive powers of a maximal ideal have additive matrix layers.
Consequently the image of \(N\) on any finite collection of these
small-order tests in a fixed residue characteristic \(p\) is a
\(p\)-group.

At \(p\) and a monic polynomial \(f\) with unit constant term, we
work in the compact inverse limit modulo \((p^b,f^n)\).
A local test where \(f(a)=0\) factors through one of these quotients
by nilpotence. Division by \(f\) gives unique successive coefficients
of degree below \(\deg f\) over \(\Z_p\), so multiplication by \(f\)
is injective. The same applies to a Laurent unit times \(f\).

Take the closure of the word image in the indicated products of
completions and finite tests. At a positive depth the image of
the leading coefficient map is additive and compact, hence closed
under \(\Z_p\)-multiples by taking limits of integer multiples.
The basic calculation for \(j,k\ge1\) is
\begin{equation}\label{eq:bracket}
 [I+f^j X,I+f^k Y]\equiv I+f^{j+k}(XY-YX)
                         \pmod{f^{j+k+1}} .
\end{equation}
Successive corrections converging to a target in the closure supply
actual words on every finite projection, since the finite image is
already closed. We suppress \(M\) on words when working with matrices.

\section{Simultaneous approximation at orders one through four}\label{sec:small}

\begin{proposition}\label{prop:small}
Let \(H\) be a determinant-one Laurent isometry of \(G\) such that
\(H\equiv I\bmod V^2\) and \(H(i)\) is a translation. On any finite
list of local tests with \(\ord(-a)\le 4\), one element of \(N\)
agrees with \(H\) on the entire list.
\end{proposition}

The image of \(N\) on the tests for a single residue characteristic
\(p\) is a \(p\)-group. Hence the simultaneous image over distinct
primes is the product, by coprimality. For a fixed prime there are
two difficulties. Several roots can coincide in the residue field,
and even at distinct roots a correction made at one can spoil the
others. We group the roots that can coincide into a single integral
calculation. To separate the groups of roots, we keep track of the
orders of vanishing of the same words at several points.

\subsection{A common lattice for orders one and three}
Use the invariant parameter
\[
 P=(c+2)(c-1)=f/t^2,\qquad f=(t+1)^2\rho=t^4+t^3+t+1 .
\]
This choice accommodates the collision at \(p=3\). Write
\(\mathcal E_p\) for the lattice of matrices over \(\Z_p[t]/f\)
satisfying
\begin{equation}\label{eq:smalllinear}
 \tr X=0,\qquad X^*G+GX=0 .
\end{equation}
These equations follow by expanding the determinant and form for
\(I+P^nX\) to first order in \(P^n\), then reducing the coefficient
modulo \(P\), for any \(n\ge1\). Let \(\mathcal E_p^\rho\) denote
the corresponding lattice over \(\Z_p[t]/\rho\).

\begin{lemma}\label{lem:smallP}
For odd \(p\) and every \(n\ge1\), the closure of \(N\) contains
corrections \(I+P^n X\) with arbitrary leading coefficient in
\(\mathcal E_p\), simultaneously congruent to \(I\) modulo
\(s^{3n}\) at \(1\). For \(p=2\), in the completion at \(\rho\)
alone, the \(P^n\) coefficients fill \(\mathcal E_p^\rho\).
\end{lemma}

\begin{proof}
First bound the ranks over a field of characteristic zero, extending
scalars to split \(\rho\). Inversion exchanges its two roots and
\(G\) is nonsingular there. A traceless matrix at one determines the
other, giving eight dimensions. At \(-1\) the form is alternating
of rank two. In a basis with the radical last, the upper right
column vanishes, the upper \(2\times2\) block is traceless, the
lower left row is free and the last diagonal entry vanishes. This
gives five dimensions. In the kernel of evaluation at \(-1\), the
coefficient of \(t+1\) satisfies the form equation with opposite
sign since inversion negates \(t+1\) to first order. Its upper right
column still vanishes, its upper block is self-adjoint on an
alternating plane and hence scalar, and the trace determines the
last entry. Including the lower row gives three more dimensions.
Thus the rank bounds are \(16\) and \(8\), respectively.

For a matching lower bound use the 28 words
\[
 b_j=l[g^2,[h^2,u]]l^{-1},\qquad
 g,h\in\{x,y\},\quad l\in\{1,A,B,A^2,AB,BA,B^2\}.
\]
They lie in \(N\) by normality. They are \(I\bmod s^3\) since
\(x^2,y^2,u\) are \(I\) at \(1\). The following integral calculation
gives \(b_j\equiv I\bmod P\) and the Smith entries of the columns
\(X_j=(b_j-I)/P\bmod f\) and their brackets. Only nonzero entries
are listed, with multiplicities in parentheses.
\[
\begin{array}{lcc}
\toprule
\text{Columns}&\bmod f&\bmod\rho\\
\midrule
 X_j & 1^{(8)},\,4^{(2)},\,16^{(5)},\,32 & 1^{(8)}\\
 X_jX_k-X_kX_j\ (j<k)&1^{(8)},\,128^{(5)},\,512^{(2)},\,1024&1^{(8)}\\
\bottomrule
\end{array}
\]
To reproduce the calculation, multiply the words modulo \(f^2\)
in the power basis through degree seven. For each entry of
\(t^2(b_j-I)\) take its representative of degree below eight and
divide by the monic \(f\). The remainders are zero and the quotients
are the entries of \(X_j\). Form the brackets modulo \(f\), and stack
the four coefficients of each of the nine entries to make a column
of length 36. For the last column of the table replace each tuple
\((a_0,a_1,a_2,a_3)\) by \((a_0-a_2-a_3,a_1+a_2)\) before Smith
reduction.

For odd \(p\) both families have rank 16 and span saturated
submodules of the ambient module over \(\Z_p\). By
\eqref{eq:smalllinear} and the rank bound each spans
\(\mathcal E_p\). In particular brackets of elements of this lattice
span it again. By \eqref{eq:bracket}, iterated commutators of length
\(n\) in the \(b_j\) give the asserted span at \(P^n\) and still
vanish to order \(3n\) at \(1\). The closed additive images allow
\(\Z_p\)-linear combinations. The projected calculation proves the
second assertion in exactly the same way, since the rank there is
eight and \(P/\rho\) is a unit at \((2,\rho)\).
\end{proof}

\subsection{Completing the odd-prime argument}
Put \(v_x=[x,u]\) and \(v_y=[y,u]\). We need their derivatives also
for the argument at two. Direct differentiation gives
\begin{equation}\label{eq:smallminus}
 v_x'(-1)=6z(0,1,0),\qquad v_y'(-1)=6z(1,1,-1),\qquad
 z=(1,0,1)^{\mathsf T}.
\end{equation}
Both derivatives map into the radical and vanish on it. They commute
with the translations \(x(-1),y(-1)\). As \(v_h(-1)=I\), it follows
that \([g,v_h]\equiv I\bmod (t+1)^2\) for \(g,h\in\{x,y\}\).
Since \(u\) is scalar modulo \(\rho\), these words are \(I\bmod P\).

At \(1\) change basis by
\[
 O_1=\begin{pmatrix}-1&1&1\\0&0&2\\1&1&1\end{pmatrix},
 \qquad O_1^{\mathsf T}G(1)O_1=4I .
\]
For \(p\) odd this basis is integral and invertible over \(\Z_p\).
As \(\bar s=-s/t\), a leading coefficient at \(s^j\) is traceless
symmetric for odd \(j\) and skew-symmetric for even \(j\).
In the order \((g,h)=(x,x),(y,x),(x,y),(y,y)\), the derivatives of
\([g,v_h]\) at \(1\) in this basis have zero diagonal and upper
entries \(12,13,23\) given by the columns of
\[
 8\begin{pmatrix}0&0&0&1\\-1&0&0&0\\1&1&1&1\end{pmatrix}.
\]
They span the symmetric off-diagonal matrices. Writing
\(S_{ab}=E_{ab}+E_{ba}\) and \(K_{ab}=E_{ab}-E_{ba}\), one has for
distinct \(a,b,d\)
\[
 [S_{ab},S_{bd}]=K_{ad},\quad
 [K_{ab},S_{bd}]=S_{ad},\quad
 [K_{ab},S_{ab}]=2(E_{aa}-E_{bb})
\]
with matrix Lie brackets. Thus for every \(j\ge2\) length \(j\)
commutators supply the entire allowed \(s^j\) layer, while remaining
\(I\bmod P^j\).

We can now match the first three orders simultaneously. At stage
\(n\ge1\) suppose the residual is \(I\) modulo \(P^n\) and
modulo \(s^{2n}\), as holds initially by \(V^2\)-divisibility.
Correct the \(P^n\) layer by Lemma~\ref{lem:smallP}, preserving
\(s^{2n}\) since \(3n\ge2n\). Then correct the \(s^{2n}\) and
\(s^{2n+1}\) layers, preserving \(P^{n+1}\) since \(2n\ge n+1\).
Iteration gives agreement on any prescribed finite tests at these
orders.

\begin{lemma}\label{lem:smallfour}
For odd \(p\), while keeping any fixed finite tests of residue
characteristic \(p\) at the first three orders trivial, the closure
of \(N\) at \(t^2+1\) contains
every determinant-one isometry whose value at \(i\) is a translation.
\end{lemma}

\begin{proof}
Write \(\mathcal A=\Z_p[X]/(X^2+1)\) with \(i\) the class of \(X\),
allowing the split case.
The completion is \(\mathcal A[[c]]\). Indeed the root \(i\) of
\(t^2-ct+1\) at \(c=0\) lifts uniquely by the unit derivative
\(2i\), and the residue basis \(1,i\) gives the isomorphism by
successive expansion in \(c\). Inversion fixes \(c\) and conjugates
\(i\). In the varying basis \(S\) the form \(G/(1+t)\) is
\(\diag(1,1,c)\).

At \(c=0\), direct multiplication in this basis gives
\[
 [u,xux^{-1}]=Q((-4,4i)) .
\]
The word lies in \(N\). Conjugating by \(B,T\) acts on rows by
\(\diag(i,1),\diag(1,i)\), respectively. Taking differences isolates
each entry. Each isolated entry is a unit since \(4\) and \(1-i\)
are units, and a further conjugation multiplies that entry by \(i\).
Thus these rows span \(\mathcal A^{1\times2}\) over \(\Z_p\). On the fixed tests an
exponent \(6p^a\) kills \(x\) for sufficiently large \(a\). Indeed
the residue orders divide \(p,2,3\) respectively, with \(p\)-group
reduction kernels. At \(i\), \(x^2\) acts by \(-I_2\) on the
quotient by the radical, so \(x^{6p^a}\) does too. Commuting on the
left with this power multiplies each row by \(-2\) and kills the
fixed tests. Thus all translations are available in the closure
with those tests trivial.

At level \(c^n\), \(n\ge1\), the form and determinant force a
leading matrix of the shape
\[
 \begin{pmatrix}D&0\\r&-\tr D\end{pmatrix},\qquad D^*=-D .
\]
Suppose every pure row at level \(n-1\) is available, interpreting
level zero as translations. Take such a lift \(U\) of \(r\) and a
lift \(W\) of \(Q(v)\). In \(U\) the lower row starts with
\(c^{n-1}r\) in the first two positions, and both diagonal blocks
are identity modulo \(c^n\). Orthogonality to the last column gives
upper right columns
\(-c^n r^*+O(c^{n+1})\) and \(-c v^*+O(c^2)\) in \(U,W\).
Thus \(UW-WU\) vanishes modulo \(c^n\). Its upper blocks at
degree \(n\) are \(v^*r-r^*v\) and zero, unchanged on right
multiplication by \((WU)^{-1}\). This yields the upper block of
the commutator. Taking \(v=e_j^{\mathsf T}\), \(r=i e_j^{\mathsf T}\)
gives \(2i E_{jj}\), and taking different positions with arbitrary
coefficients yields all off-diagonal pairs. Hence every \(D\) occurs.
Conjugating a correction by a lift of \(Q(v)\) and subtracting the
original coefficient changes only the lower row, by
\(v(D+\tr(D)I_2)\). With \(D=\diag(i,-i)\) we get every pure row,
completing the induction. All operations preserve triviality on
the fixed tests.
\end{proof}

After matching the first three orders by a word of \(N\), the
residual at \(i\) is still a translation. Lemma~\ref{lem:smallfour}
therefore finishes the odd primes.

\subsection{The collision at two}
The points \(1,-1,i,-i\) reduce to \(1\) in characteristic two.
We retain vanishing factors at all four points over \(\Z_2[[s]]\)
and use the invariant parameter \(\lambda=s^2/t\) to treat two
successive Taylor coefficients together. Put
\[
 v_0=1+t,\quad g_0=1+t+t^2,\quad d=\frac{v_0(1+t^2)}{g_0},
 \qquad O=\begin{pmatrix}1&0&1/g_0\\0&1&v_0/g_0\\0&0&1\end{pmatrix}.
\]
Then \(O^*GO=\diag(J,d)\) where \(J\) is the upper left
\(2\times2\) block of \(G\), with unit determinant \(g_0\).
Use this basis throughout the calculation at \((2,s)\).

Consider the module of matrices
\begin{equation}\label{eq:smallmodule}
 \mathcal L=
 \left\{v_0\begin{pmatrix}d U J&d q\\R J&d z_0\end{pmatrix}\right\},
\end{equation}
where \(U,q,R,z_0\) are arbitrary series of the indicated sizes.
It is a two-sided ideal in the algebra of integral block matrices
with upper right column divisible by \(d\), by block multiplication.
This algebra contains all braid matrices and their inverses. Indeed
\(I-M(\sigma_j)=e_j G_{j,\bullet}\) in the original basis and
\(GO=(O^*)^{-1}\diag(J,d)\). The inverse generator differs from
\(I\) by a Laurent unit times the same rank-one operator. Moreover
\((M(\sigma_j)^2-I)/s=e_jG_{j,\bullet}\) before the basis change,
so the algebra contains these divided differences as well.

We have \(H\in I+\lambda\mathcal L\). Its difference from \(I\)
vanishes to order two at \(1\) and \(-1\). At the fourth roots
only the lower left row can be nonzero since the last basis vector
spans the radical and \(H\) is a translation. Thus the other three
blocks are divisible by \(s^2v_0^2(1+t^2)\), and the row by
\(s^2v_0\). To see the integrality, clear powers of \(g_0\) and
Laurent units, which are nonzero at these points. Vanishing at
the distinct roots in characteristic zero gives divisibility by
the monic product over \(\Z\) by polynomial division. This uses
no separation of the roots over \(\Z_2\).

\begin{lemma}\label{lem:smalltwo}
At \((2,s)\) the closure of \(N\) contains every determinant-one
isometry in \(I+\lambda\mathcal L\).
\end{lemma}

\begin{proof}
We first describe the layer at \(n\ge1\). Write an isometry at
this level as \(I+\lambda^n X\), with \(X\) as in
\eqref{eq:smallmodule}. Its coefficient \(X\bmod\lambda\mathcal L\)
is additive under multiplication. Modulo \(s^2\) its entries
satisfy
\begin{equation}\label{eq:smallcoords}
 U+t^{-3}U^*=0,\qquad q=-t^{-2}R^*,\qquad z_0=-\tr(UJ).
\end{equation}
For the first two equations divide the upper blocks of the form
identity by \(\lambda^n v_0d\) using
\(J^*=J/t,\ \bar d=d/t,\ \bar v_0=v_0/t\). The quadratic terms
after division are still divisible by \(\lambda^n\), since the
contribution of the lower row to the form carries \(d\).
The determinant gives the last equation after the same division,
as each minor of \(X\) of size at least two contains \(v_0d\).
All cancellations precede reduction modulo two. In particular
\(2U_{jj}(1)=0\) gives \(U_{jj}(1)=0\) in \(\Z_2\).
Write \([k]\) after an entry for its coefficient of \(s^k\).
The layer is determined by the eight coordinates
\begin{equation}\label{eq:smalleight}
 U_{11}[1],\ U_{22}[1],\ U_{12}[0],\ U_{12}[1],\
 R_1[0],\ R_2[0],\ R_1[1],\ R_2[1].
\end{equation}
Indeed \(U_{21}\) is determined by \(U_{12}\) via
\eqref{eq:smallcoords}. The reconstruction is integral and linear,
so these coordinates modulo two determine \(X\) modulo
\(2\mathcal L+\lambda\mathcal L\) as well. The coordinate map
is continuous on this level. In fact the parametrization by the
series in \eqref{eq:smallmodule}, including multiplication by
\(\lambda^n\), is a continuous injection from a compact space
into a Hausdorff space, hence a homeomorphism onto its image.

For \(L\in\{A^2,B^2,C^2\}\) define
\(\Delta_L X=LXL^{-1}-X\). The divided differences above imply
\(\Delta_L(\mathcal L)\subseteq s\mathcal L\). The exact identity
\[
 [L,I+Y]-I=(\Delta_L Y)(I+Y)^{-1}
\]
shows that taking commutators first with \(L\), then with another
such \(L'\), sends level \(n\) to level \(n+1\) by the linear map
\begin{equation}\label{eq:smallstep}
 X\longmapsto \lambda^{-1}\Delta_{L'}\Delta_L X
                           \pmod{\lambda\mathcal L}.
\end{equation}
In fact the first commutator with \(Y=\lambda^nX\) incurs an error
in \(s\lambda^{2n}\mathcal L\) beyond its linear term. After the
second, the error is in
\(s^2\lambda^{2n}\mathcal L\subseteq\lambda^{n+2}\mathcal L\).
Here the inverse series converge at positive depth.
The maps in \eqref{eq:smallstep} are independent of \(n\).

We give two sets of eight words to initialize the induction. In the
table, \(\mathtt v,\mathtt w\) stand for \(v_x,v_y\).
Read prefixes from right to left, with \(\mathtt A,\mathtt B,\mathtt C\)
taking a commutator on the left with \(A^2,B^2,C^2\), respectively,
and \(\mathtt x,\mathtt y\) with \(x,y\) themselves. For example
\(\mathtt{Ayw}\) means \([A^2,[y,v_y]]\). The strings of digits are
the coordinates \eqref{eq:smalleight} modulo two, in order.
\[
\begin{array}{cccc}
\toprule
\text{Level 1}&\text{Coordinates}&\text{Level 2}&\text{Coordinates}\\
\midrule
 \mathtt{Av}  &\mathtt{10010010}&\mathtt{AABv}&\mathtt{00000010}\\
 \mathtt{Aw}  &\mathtt{00111000}&\mathtt{ABAw}&\mathtt{00001000}\\
 \mathtt{Bv}  &\mathtt{00110101}&\mathtt{ACBv}&\mathtt{10010000}\\
 \mathtt{Cw}  &\mathtt{10011011}&\mathtt{BAAw}&\mathtt{00000001}\\
 \mathtt{Ayw} &\mathtt{00000010}&\mathtt{BABv}&\mathtt{00000101}\\
 \mathtt{Bxv} &\mathtt{00000001}&\mathtt{BCBv}&\mathtt{01010101}\\
 \mathtt{Bxw} &\mathtt{01010000}&\mathtt{CBAv}&\mathtt{00010010}\\
 \mathtt{Cxw} &\mathtt{10000010}&\mathtt{CBAw}&\mathtt{00101001}\\
\bottomrule
\end{array}
\]

First verify these depths integrally. Both \(v_x,v_y\) are identity
at \(1,-1\). Their derivatives at \(-1\) in \eqref{eq:smallminus}
have just a lower left row in the \(O\) basis. At the fourth roots
both words are translations. Monic division as above therefore gives
\(v_x,v_y\in I+s\mathcal L\). Commutators with \(x,y\) preserve
this condition by the ideal property, and each capital prefix
gains a power of \(s\). All words stay in \(N\) by normality.

The table can now be computed in \(\F_2[s]/s^{10}\), where
\(v_0=s\) and \(v_0d=s^4/g_0\). For a level \(n\) word \(b\)
in the original basis form
\[
 t^n O^{-1}(b-I)O\diag(J^{-1},1).
\]
In its first two columns, multiply the top block by \(g_0\) and
read the two coefficients starting at degree \(2n+4\) for \(U\).
Read the lower row starting at degree \(2n+1\) for \(R\).
The highest degree needed is nine.

\paragraph{One transition in the table.}
For \(\mathtt{Av}=[A^2,[x,u]]\), the two upper coefficients
after multiplication by \(g_0\) are zero in degree six and
\(\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)\)
in degree seven. The lower coefficients in degrees three and four
are \((0,0)\) and \((1,0)\). Hence
\[
 U=sU_1,\quad R=sR_1\pmod{(2,s^2)},\qquad
 U_1=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad R_1=(1,0).
\]
This gives \(\mathtt{10010010}\). To see the transition to
\(\mathtt{CBAv}\), write \(J_0=J(1)\bmod 2\), the matrix interchanging
the two coordinates. For a capital prefix corresponding to
\(\sigma_j^2\), write \(O^{-1}e_j=\binom{a}{b}\) in blocks, with \(a\)
a column and \(b\) a scalar. The divided difference of this generator square is
\(E=(L-I)/s=\binom{a}{b}(a^*J,b^*d)\) in this basis. Since
\(\Delta_L X/s=(EX-XE)L^{-1}\), the effect of this divided
operation on \(U_1,R_1\) is
\[
 (U_1,R_1)\longmapsto
 (aa^T J_0U_1+U_1J_0aa^T+b(aR_1+R_1^Ta^T),\ R_1J_0aa^T),
\]
with \(a,b\) now evaluated at \(s=0\) modulo two. Indeed one cancels
the factors of \eqref{eq:smallmodule} before evaluation, then uses
\(d(1)=0\bmod 2\), \(q[1]=R_1^T\bmod 2\) and vanishing constant
coefficients. In \eqref{eq:smallstep} the two divisions by \(s\)
leave an extra factor \(t\), immaterial here. First
\((a,b)=(e_2,0)\) for \(\mathtt B\) gives \((J_0,(0,1))\).
Then \((a,b)=(e_1,1)\) for \(\mathtt C\) gives \((J_0,(1,0))\),
hence the level-two row \(\mathtt{00010010}\).

Both binary matrices have determinant one in \(\F_2\). Moreover
each level-two word is obtained from a level-one word by two capital
prefixes. Hence the images of the maps \eqref{eq:smallstep} together
span all eight coordinates modulo two. Whenever the coordinates
are full modulo two at one level, those same maps give full rank
at the next. At each level eight lifts with odd determinant span
\(\Z_2^8\) in the closed additive image. By \eqref{eq:smallcoords}
matching these coordinates improves the residual by one full level.
Iterating proves the lemma.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:small}]
At two, match all tests at \((2,s)\) by Lemma~\ref{lem:smalltwo}.
The remaining point is \((2,\rho)\), where the residual is
\(I\bmod P\) since \(H\) and every element of \(N\) are \(I\bmod\rho\).
By Lemma~\ref{lem:smallP} each \(P^n\) layer fills
\(\mathcal E_2^\rho\). We must do this while keeping the tests at
\((2,s)\) fixed.

Choose \(a\) so large that \(x^{2^a},y^{2^a}\) are trivial on the
fixed tests, possible since their residues are involutions.
Commuting on the left with these powers kills the fixed tests
and acts on leading coefficients by the corresponding conjugation
differences. Modulo two at \(\rho\), the two adjoint actions commute
and have order dividing three since \(xy=t^2yx\) and
\(x^3=y^3=I\) there. Their joint fixed space on traceless matrices
over \(\F_4\) is zero. Indeed \(x\) has three distinct eigenvalues
\(1,t,t^{-1}\) and \(y\) cycles its eigenlines. Every matrix commuting with
both is therefore scalar, and a traceless scalar is zero. Taking the
indicated powers preserves the fixed space.

The reduction \(\mathcal E_2^\rho/2\mathcal E_2^\rho\) embeds in
these traceless matrices, since the lattice is a kernel of integral
linear equations with torsion-free codomain. It is stable under both
actions. Averaging over the odd-order group they generate projects
onto the zero fixed space. Hence the two conjugation differences
span the layer modulo two, since the group acts trivially on the
quotient by the sum of their images. Full rank lifts over \(\Z_2\)
as before. Successive corrections at \(\rho\) thus preserve the
fixed tests. Together with the odd-prime argument and coprimality
across primes this proves the proposition.
\end{proof}

\section{Residue orders at least five}\label{sec:large}

\begin{proposition}\label{prop:large}
Let \(R_1,\ldots,R_b\) be finite local quotients of \(\Lambda\).
Suppose the residue \(a\) of \(t\) in each of them satisfies
\(\ord(-a)\ge5\). In \(\prod_i\GL_3(R_i)\) the images of \(K\)
and \(N\) coincide. This common image is perfect and contains the
simultaneous reduction of every \(D\in\SL_3(\Lambda)\) satisfying
\(D^*GD=G\).
\end{proposition}

Chen, Lubotzky and Tiep \cite[Theorem~4.3 and Proposition~4.4]{CLT}
construct field specializations of the same kernel with full special
linear and unitary images. Their two generators are the inverses of
\(x,y\). For example, they obtain both types for each base field of
size at least nine by choosing suitable parameters. Here the parameters
are prescribed, and the conclusion includes arbitrary local depths and
simultaneous tests.

There are two independence issues. At a single residue point we
must vary both the parameter and the prime. Powers of \(x\) give
the first variation. For the second we show that a group of
transvections cannot lift projectively through the first two
powers of the prime. Across different residue points the same
simple group can occur several times. To distinguish these maps
onto a simple group, we keep track of the action of \(A\) by
conjugation.

\subsection{The residue groups}
Fix a residue point in characteristic \(p\), and set
\[
  \lambda=-a,\qquad m=\ord(\lambda),\qquad
  k=\F_p(a),\qquad \F_q=\F_p(a+a^{-1}).
\]
The quadratic equation for \(a\) leaves two possibilities. In the
split case \(k=\F_q\) and \(m\mid q-1\). In the unitary case
\(k=\F_{q^2}\), \(\bar a=a^q=a^{-1}\), and \(m\mid q+1\).
In particular \(q\ge4\). Since \(\det G=(1+t)(1+t^2)\),
the matrix \(H_a=G(a)/(1+a)\) is invertible. It is Hermitian
in the unitary case. Write
\[
  S_a=
  \begin{cases}
     \SL_3(k) &\text{in the split case},\\
     \SU(H_a) &\text{in the unitary case},
  \end{cases}
  \qquad
  P_a=S_a/(\text{scalar matrices in }S_a).
\]

\begin{lemma}\label{lem:ordinary-groups}
The group \(S_a\) is perfect, and \(P_a\) is nonabelian simple.
With \(\delta=1\) in the split case and \(\delta=-1\) in the unitary
case, its order is
\[
       |P_a|=\frac{q^3(q^2-1)(q^3-\delta)}{\gcd(3,q-\delta)}.
\]
\end{lemma}

\begin{proof}
In the split case count ordered bases and divide by \(q-1\) for
the determinant. The elementary matrices generate by elimination,
and each is a commutator using the third index. The action on
lines has scalar kernel and is doubly transitive, since the
determinant of a change of basis can be adjusted on a third
vector. Thus a normal subgroup containing a nonscalar acts
transitively, its orbits forming an invariant partition.
The line stabilizer consequently maps onto the quotient by this
subgroup. Its normal abelian subgroup of shears acting trivially
on the line and on the quotient space has conjugates generating
\(S_a\), since they include all elementary matrices. In the
group quotient the images of all these conjugates coincide.
The quotient is therefore abelian and hence trivial.

For the unitary case take a Witt basis with Gram matrix \(J_0\)
equal to the reverse identity. Indeed one can first diagonalize
and scale the entries to one by surjectivity of the norm
\(\nu(h)=h\bar h\). A vector of nonzero norm exists for any
nonzero Hermitian form, since varying a scalar in a cross term
detects a nonzero entry by the field trace pairing. The norm
also gives an isotropic vector, and adding a multiple of it to
a dual vector makes the latter isotropic by surjectivity of the
trace. Normalize the remaining orthogonal vector to norm one.

The stabilizer of \(k e_1\) preserves the flag through its
orthogonal plane. Imposing the form and determinant on upper
triangular matrices gives the product of the diagonal group
\(d(h)=\diag(h,\bar h/h,1/\bar h)\), \(h\in k^\times\), and
\[
 U_a=\left\{n(r,v)=
 \begin{pmatrix}1&r&v\\0&1&-\bar r\\0&0&1\end{pmatrix}
 \ \middle|\ r,v\in k,\ v+\bar v=-\nu(r)\right\}.
\]
The last columns show that \(U_a\) acts regularly on the other
isotropic lines. Since \(w_0=-J_0\in S_a\) exchanges the first
and last lines, we have double transitivity and
\(|S_a|=(q^3+1)(q^2-1)q^3\). Fixing those two lines preserves
their common orthogonal line, so a matrix in the action kernel is
diagonal. An isotropic line with all coordinates nonzero then
forces it to be scalar. In both cases the number of scalars in
\(S_a\) is \(\gcd(3,q-\delta)\).

The conjugates of \(U_a\) generate \(S_a\). For any \(v\ne0\)
choose \(r\) with \(\nu(r)=-v-\bar v\). The product
\[
    n(-r/\bar v,1/\bar v)\,w_0 n(r,v) w_0
\]
lies in the group they generate and sends \(e_1\) to \(v e_3\).
Thus it lies in \(w_0 d(-v) U_a\) by the stabilizer formula.
Taking \(v=-1\) supplies \(w_0\), and varying \(v\) supplies the
diagonal group. This proves generation by transitivity.
Commutators in \(U_a\) give exactly the \(n(0,v)\) with
\(v+\bar v=0\), since \(r'\bar r-r\bar r'\) ranges over all
such \(v\). On the abelianization with coordinate \(r\in k\),
\(d(h)\) acts by \(h^2/\bar h\). Taking
\(h\in\F_q^\times\setminus\{1\}\) shows that \(U_a\) dies
in any abelian quotient of \(S_a\). This proves perfectness.
As before, a normal subgroup containing a nonscalar is transitive.
Its quotient is an image of the solvable line stabilizer, hence
trivial by perfectness.
\end{proof}

\begin{lemma}\label{lem:ordinary-residue}
The image of \(K\) at \(a\) is \(S_a\).
\end{lemma}

\begin{proof}
Let \(J_a\) be the full braid image at \(a\). It acts absolutely
irreducibly. A nonzero invariant subspace contains some \(e_i\)
by the rank-one formulas \(I-M(\sigma_i)=e_iG_{i,\bullet}\)
and invertibility of \(G(a)\). Adjacent generators then give
all the basis vectors. Any system of imprimitivity would consist
of three lines. A monomial three-cycle fixes at most a line
pointwise. A monomial transposition fixing a plane pointwise
must fix the remaining line pointwise and have product one
on the interchanged pair of multipliers, so has order two.
Our generators are semisimple pseudoreflections of order
\(m\ge5\). They would have to preserve all three lines individually,
contradicting irreducibility.

We use the classification of Sere\v{z}kin--Zalesski\u{\i} and
Wagner as stated in \cite[Theorem~1.1]{BM}. For a primitive
subgroup of \(\GL_3(k)\) generated by semisimple pseudoreflections
of order at least three, apart from the small unitary exception requiring order
three, the group lies up to conjugacy between the special and full
linear groups over a subfield, or between the special and full
unitary groups over a subfield with its quadratic involution.
The field of matrix entries in either alternative contains
\(\det A=\lambda\) and so is \(k\). A unitary involution would
invert \(\lambda\), hence fix \(\F_q\), forcing the unitary case.
In that case \(J_a\) already preserves \(H_a\), so cannot contain
\(\SL_3(k)\), whose order exceeds \(|\SU(H_a)|\) by the formulas
above. The special unitary group
supplied by the classification is contained in \(\SU(H_a)\)
by determinant and has the same order. Thus \(S_a\le J_a\)
in both cases.

The image of \(K\) is normal in \(J_a\), lies in \(S_a\) by
determinant, and contains \(x\) with distinct eigenvalues
\(1,\lambda,\lambda^{-1}\). Lemma~\ref{lem:ordinary-groups} gives the claim.
\end{proof}

\subsection{The local layers}
Let \(\mathfrak m_a\) be the kernel of evaluation at \(a\).
We use the completed local coordinates
\[
  \widehat\Lambda_{\mathfrak m_a}\simeq\mathcal O[[z]],
  \qquad t=-\xi(1+z),\qquad \mathfrak m_a=(p,z),
\]
where \(\mathcal O\) is unramified over \(\Z_p\) with residue
field \(k\) and \(\xi\) is the lift of \(\lambda\) of order \(m\).
Indeed, construct \(\mathcal O\) by a monic lift of the minimal
polynomial of \(\lambda\). This polynomial has a unique root
reducing to \(\lambda\) in the completion by successive correction
with its invertible derivative. This gives the map from the
coefficient ring. The same argument for \(X^m-1\) gives \(\xi\).
Sending \(z\) to \(-t/\xi-1\) in the completion inverts the
displayed substitution by uniqueness of the lifts. In the
unitary case the involution preserves the point, acts on the
coefficients by the lift of \(h\mapsto h^q\), and sends
\(z\) to \((1+z)^{-1}-1\).

Write \(\mathfrak l_j=\mathfrak{sl}_3(k)\) in the split case.
In the unitary case set
\[
  \mathfrak l_j=\{X\in\mathfrak{sl}_3(k):
                   X^* H_a=(-1)^{j+1}H_aX\}.
\]
At depth \(n\ge1\) a determinant-one Laurent isometry congruent
to \(I\) modulo \(\mathfrak m_a^n\) has the expansion
\begin{equation}\label{eq:ordinary-layer}
 I+\sum_{j=0}^n p^{n-j}z^j X_j
        \pmod{\mathfrak m_a^{n+1}},\qquad X_j\in\mathfrak l_j.
\end{equation}
Indeed the monomials form a residue field basis of the layer.
The determinant gives trace zero, and in the unitary case the
linear part of the form equation gives the displayed signs since
\(\bar z\equiv-z\bmod z^2\). For split points inversion exchanges
two residue points, which we will treat together below.

\begin{lemma}\label{lem:ordinary-additive}
An additive subgroup of \(\mathfrak l_j\) stable under conjugation
by \(S_a\) and containing a nonscalar matrix is all of
\(\mathfrak l_j\). The conjugation differences
\(gXg^{-1}-X\), for \(g\in S_a\), \(X\in\mathfrak l_j\),
span \(\mathfrak l_j\) additively.
\end{lemma}

\begin{proof}
It suffices to treat \(j=0\). In the unitary case multiplication
by any fixed nonzero \(\eta\in k\) with \(\eta+\bar\eta=0\)
interchanges the two parities. Work in the Witt basis there.

Given a nonscalar \(X\), we may conjugate it so that \(X_{31}\ne0\).
In the split case take an ordered basis of determinant one
whose first and third vectors are \(v,Xv\) with \(v\) independent
of its image. In the unitary
case we use the following observation. A matrix \(D\) over \(k\)
satisfying \(v^*Dv=0\) on every isotropic vector is proportional
to \(J_0\). The vectors \(e_1,e_3\) kill \(D_{11},D_{33}\),
and \((b,0,1)^T\) for trace-zero \(b\) gives \(D_{13}=D_{31}\).
Subtract this common entry times \(J_0\). On \((b,r,1)^T\) with
\(b+\bar b=-\nu(r)\), varying \(b\) gives
\(-D_{12}r+D_{21}\bar r=0\) for all \(r\), so both coefficients
vanish. The remaining polynomial
\[
         D_{22}r^{q+1}+D_{23}r^q+D_{32}r
\]
vanishes on \(k\) and has degree less than \(q^2\). This proves
the observation. Apply it to \(D=J_0X\) and use transitivity on
isotropic lines to obtain the desired nonzero entry.

In either case \(I+b E_{13}\) lies in \(S_a\) for all \(b\) in
the additive group
\[
   B_a=\begin{cases}
           \F_q &\text{in the split case},\\
           \{b\in k:b+\bar b=0\}&\text{in the unitary case}.
        \end{cases}
\]
The difference under conjugation of \(X\) by this matrix has only
diagonal and strictly upper triangular entries. Its \(13\) entry
is \(b(X_{33}-X_{11})-b^2 X_{31}\), nonzero for some \(b\)
since \(|B_a|=q\ge4\). Average this difference over conjugation
by \(\diag(h,h^{-2},h)\), taking \(h\) in \(\F_q^\times\) in
the split case and in the norm-one group otherwise. The order of
this group is prime to \(p\), so averaging uses only
\(\F_p\)-multiples. The weights \(h^{\pm3}\) kill the \(12,23\)
entries since the group has order greater than three. The \(13\)
entry survives. Further conjugation scales this entry by arbitrary
elements of \(\F_q^\times\) while fixing the diagonal, using
\(\diag(h,h^{-1},1)\) in the split case and \(d(h)\) in the unitary
case. Taking differences between such conjugates gives the full
line \(B_a E_{13}\).

In the split case determinant-adjusted permutations give all
off-diagonal positions, and conjugating \(b E_{ij}\) by
\(I+E_{ji}\) supplies the diagonal differences after subtracting
off-diagonal entries. In the unitary case the conjugates include
all \(\eta vv^*J_0\) for isotropic \(v\), with their
\(\F_q\)-multiples, by transitivity on lines. Their annihilator
under the matrix trace pairing over \(k\) consists of the
scalars by the observation applied to \(J_0X\). Hence their
\(k\)-span has dimension eight. Their \(\F_q\)-span must have
dimension at least eight and so fills \(\mathfrak l_0\).
Indeed in an orthonormal basis the skew-Hermitian matrices have
dimension nine over \(\F_q\), and trace zero removes one dimension.
Finally the additive span of conjugation differences is itself
stable and contains a nonscalar by scaling a nonzero \(b E_{13}\).
\end{proof}

\subsection{The two directions at depth one}
We show that words in \(K\) realize the entire direct sum in
\eqref{eq:ordinary-layer} for \(n=1\). First, \(x=CA^{-1}\)
has eigenvalues \(1,-t,(-t)^{-1}\), by the two commuting
rank-one formulas. Their differences are units in the completion,
so the spectral projections split the module there. At \(z=0\)
we have \(x^m=I\) over \(\mathcal O\). In the residue eigenbasis
the coefficient of \(z\) in \(x^m\) is
\[
                        m\diag(0,1,-1).
\]
Indeed the eigenvalues after powering are \(1,(1+z)^m,(1+z)^{-m}\)
and the projections sum to the identity. This coefficient is
nonscalar since \(p\nmid m\). The leading terms supplied with
zero \(p\)-component form an additive group stable under \(S_a\)
by Lemma~\ref{lem:ordinary-residue}. Lemma~\ref{lem:ordinary-additive}
therefore gives every \(z\)-coefficient with zero \(p\)-component.

Now evaluate at \(z=0\) modulo \(p^2\). The kernel of reduction
to \(S_a\) in this image has the form \(I+pX\) with the \(X\)'s
forming a stable additive subgroup of \(\mathfrak l_0\).
Suppose they are all scalar. In any lift of our chosen basis
take a lift in the image of \(I+b E_{13}\) for each \(b\in B_a\).
Dividing by its middle diagonal entry gives a unique representative
\(Y_b\), since the lifts differ only by scalars. The middle diagonal
entry of \(Y_bY_e\) is still \(1\) modulo \(p^2\), as both
off-diagonal contributions are products of multiples of \(p\).
Thus \(Y_b Y_e=Y_{b+e}\), in particular \(Y_b^p=I\).

Write \(Y_b=I+\tilde b E_{13}+p X_b\) for any lift \(\tilde b\)
of \(b\), taking \(X_b\) over \(k\). If \(p\ge5\), binomial
expansion gives \(Y_b^p=I+p\tilde b E_{13}\), a contradiction for
\(b\ne0\). Indeed \((\tilde b E_{13}+pX_b)^2\) is divisible by
\(p\), and in the last power every term with at most one \(pX_b\)
contains adjacent factors \(E_{13}\).

For \(p=3\) the last power contributes \(p b^2(X_b)_{31} E_{13}\).
Thus \((X_b)_{31}=-1/b\) for \(b\ne0\). But this entry is additive
in \(b\) by the product law. For \(b,e,b+e\ne0\) additivity of
these reciprocals would give \((b-e)^2=0\), impossible since
\(B_a\) contains distinct nonopposite nonzero elements.

For \(p=2\) the \(13\) entry of \(Y_b^2=I\) gives
\((X_b)_{11}+(X_b)_{33}=1\) for \(b\ne0\). Comparing the \(13\)
entries of \(Y_bY_e\) and \(Y_eY_b\) now forces \(b=e\) for all
nonzero \(b,e\), again impossible.

Consequently the kernel contains a nonscalar direction.
Lemma~\ref{lem:ordinary-additive} gives the whole \(p\)-coefficient
space, and the pure \(z\)-corrections already constructed remove
any accompanying \(z\)-term.

\subsection{Higher powers of a single maximal ideal}
The brackets of \(\mathfrak l_i\) and \(\mathfrak l_j\) span
\(\mathfrak l_{i+j}\) additively. In the split case use
\([E_{uv},E_{vw}]=E_{uw}\) for distinct indices and
\([E_{uv},E_{vu}]=E_{uu}-E_{vv}\), with arbitrary coefficients.
In the unitary case the bracket span is \(\F_q\)-linear and
lies in the indicated space by the form equations.
Each \(\mathfrak l_j\) spans \(\mathfrak{sl}_3(k)\) over \(k\)
by the trace pairing argument above and multiplication by \(\eta\).
Thus the bracket span also has \(k\)-span of dimension eight
and fills the required space over \(\F_q\). This includes
characteristic three, where the diagonal differences also span
the scalar direction.

The commutator calculation \eqref{eq:bracket} multiplies the
leading monomials and brackets their coefficients. Indeed one
subtracts the two products in opposite orders and multiplies by
the inverse of one of them, which is \(I\) modulo \(\mathfrak m_a\).
Induction from depth one, factoring off \(p\) or \(z\) from a
chosen monomial, now supplies the whole direct sum in
\eqref{eq:ordinary-layer} at every depth.

It follows that the image \(J_{a,n}\) of \(K\) modulo
\(\mathfrak m_a^n\) contains the reduction of each \(D\) in the
proposition. Match the residue by Lemma~\ref{lem:ordinary-residue}
and correct the successive errors by the layers just computed.
Moreover \(J_{a,n}\) is perfect. In its abelianization each
layer dies once the deeper layers have died, since conjugation
differences span every summand by Lemma~\ref{lem:ordinary-additive}.
Descending to the residue leaves a perfect group. The only simple
quotient map up to isomorphism is reduction to \(P_a\), because
the congruence kernel is a normal \(p\)-group and the scalars of
\(S_a\) are central.

\subsection{Distinguishing the residue points}
We show that the epimorphism \(K\to P_a\), up to isomorphism of
the target, determines \(a\) up to Frobenius and inversion.

First \(|P_a|\) determines \(q\) and \(\delta\). Its largest
prime power divisor is \(q^3\). To see this, write the part
prime to \(p\) as
\[
  (q-\delta)^2(q+\delta)\,
    \frac{q^2+\delta q+1}{\gcd(3,q-\delta)}.
\]
The last fraction is smaller than \(q^3\) and coprime to both
preceding factors. The only possible common prime before division
is three, occurring just once in the numerator if
\(q\equiv\delta\bmod 3\). The first two factors can overlap only
at two, and for odd \(q\) one of \(q\pm1\) has 2-part exactly
two. Each prime power contributed by these factors is at most
\(\max\{2(q+1)^2,4(q+1)\}<q^3\).
For a given \(q\) the orders differ since
\((q^3+1)/(q^3-1)\) lies strictly between one and three.

Conjugation by \(A\) normalizes \(K\) and induces an automorphism
of \(P_a\). Any isomorphism identifying two projective maps on
every element of \(K\) must intertwine these automorphisms.
Consider the action on the abelianization of an \(A\)-stable
Sylow \(p\)-subgroup. We may work in \(S_a\), since the scalars
have order prime to \(p\). Indeed a Sylow subgroup maps
isomorphically to its projective image and is the unique Sylow
\(p\)-subgroup of the preimage of that image, which is its
product with the scalars.

In the split case the upper unitriangular group is Sylow by
order. It determines its flag by its fixed line and the fixed
line on the quotient, and it is normal in the flag stabilizer.
By conjugacy of Sylow subgroups, the stable ones correspond to
\(A\)-invariant flags. Such flags exist since \(A\) is diagonalizable.
In an eigenbasis adapted to any such flag, the first superdiagonal
gives the abelianization \(k^2\), as commutators generate the
remaining entry. The multipliers of \(A\) there are the adjacent
ratios of a permutation of \(1,1,\lambda\). At least one ratio is
nonidentity, and each nonidentity ratio is \(\lambda^{\pm1}\).

In the unitary case \(U_a\) is Sylow by order, determines its
unique fixed isotropic line and is normal in the line stabilizer.
The stable subgroups therefore correspond to invariant isotropic
lines. These exist in the nondegenerate plane fixed pointwise
by \(A\), and all lie there since the \(\lambda\)-eigenline is
anisotropic. Complete such a line to a Witt pair inside that
plane. Then \(A=\diag(1,\lambda,1)\) and on the abelianization
with coordinate \(r\) it acts by \(\lambda^{-1}\).

Both abelianizations are elementary abelian, so the induced
linear action over \(\F_p\) is intrinsic. The eigenvalues of
multiplication by a field element are its Frobenius conjugates
with possible repetition, by separability. The nonidentity
eigenvalues thus recover the desired orbit.

\begin{proof}[Proof of Proposition~\ref{prop:large}]
Each finite local quotient factors through a power of its residue
maximal ideal since its radical is nilpotent. Group the points
by Frobenius and inversion within each characteristic. In one
orbit take one representative at the greatest required precision.
Matching there suffices throughout the orbit, both for words and
for the isometry \(D\). Indeed Frobenius conjugates have the same
residue ideal, and inversion carries the ideal to the inverse
point's ideal. The form identity
\(D^*=GD^{-1}G^{-1}\) recovers the inverted matrix to the same
precision since \(G\) is invertible there.

For the representatives of distinct orbits the image of \(K\)
is the full product of the \(J_{a,n}\). Otherwise at the first
failure the image would be a proper subgroup projecting onto
both the preceding product and the last factor. Quotient each
side by the elements paired with the identity on the other side.
The subgroup then identifies the two quotients, which are nontrivial
by properness. Passing to a simple quotient gives a common
nonabelian simple group by perfectness. An epimorphism from a
product onto this group factors through a single factor, since
the factor images are commuting normal subgroups. We would thus
have two projective residue maps agreeing up to isomorphism on
every word in \(K\), contrary to the orbit recovery above.

The product is perfect, so \(N=[K,[K,K]]\) also maps onto it.
Passing from the representatives to the given tests gives a
quotient of this perfect image, and the same simultaneous
matching holds for \(D\).
\end{proof}

\section{Combining the tests and lifting to integral jets}\label{sec:combine}

\subsection{One word for all finite tests}
By \eqref{eq:residual} and Propositions~\ref{prop:small}
and~\ref{prop:large}, we can match \(H\) on either part of a finite
list. The simultaneous image of \(N\) projects onto a solvable group
on the small orders and a perfect group on the remaining orders.
It is the full product. Indeed, as in the preceding product argument,
a proper subgroup with both projections surjective would give a
nontrivial common quotient, which would be both solvable and perfect.
Multiplying the resulting word by \(w\) matches \(D_*\) in all
the finite quotients.

To match also the unreduced lift in a nonzero finite quotient of
characteristic \(b\), let \(\ell\) be the order of its unit \(t\).
Add the reduced test
\[
                 \big(b,\,h(t^\ell-1)\big),\qquad h=1+t+t^2+t^3,
\]
where the second generator is a product. This quotient is finite
since the polynomial is monic with unit constant term. The formula
for \(\widehat D e_4\) in Section~\ref{sec:target} now gives agreement
of the lifts modulo \((b,t^\ell-1)\) by cancellation of \(h\) in
\((\Z/b)[t,t^{-1}]\), where a monic polynomial is a non-zero-divisor.
This suffices in the given quotient. Add such a test for each member
of the list. Restriction in the basis \(R\) preserves all integral
congruences since \(R\) has an integral left inverse, and the change
of convention by \(H_0\) preserves them as well.

\subsection{Taylor coefficients over the integers}
There is an extra point for Salter's topology. Put \(s=t-1\).
The ring \(\Z[s]/(s^r)\) is infinite, so it cannot
simply be added to the finite list. We show that one may impose
this test too, with its integer coefficients unchanged.

Work in the unreduced convention. Retain the finite tests and
add \((n!,s^r)\) for \(n=2,3,\ldots\) in turn. This gives
matrices from \(N\) matching the finite components and converging
coefficientwise modulo every positive integer to the required
integral jet. The constant matrices are permutations and hence
eventually exact. Divide out by one word with those constant
and finite components. It suffices to realize the residual jet
by an element of the following subgroup \(H_1\). For \(1\le j\le r\)
let \(H_j\) consist of jets of words of \(N\) trivial on all the
finite tests and congruent to \(I\) modulo \(s^j\).

We prove by descending induction that any integral invertible jet
which is a coefficientwise profinite limit of elements of \(H_j\)
belongs to \(H_j\). The case \(H_r=\{I\}\) is immediate. For
\(j<r\) the degree \(j\) coefficient maps \(H_j\) additively
onto a lattice in \(\mathbb Z^{16}\) with kernel \(H_{j+1}\).
In Smith coordinates the lattice is given by zero coordinates
and divisibility by fixed positive integers. These conditions
pass to the limit. The corresponding basis coefficients also
converge profinitely to the integral basis coefficients of the
limit, since division by \(a\) on multiples of \(a\) only needs
precision \(ab\) to recover precision \(b\).

Choose lifts in \(H_j\) of the lattice basis. Remove their powers
in a fixed order using the basis coefficients of each term and
of the limit. This preserves convergence because every lift has
finite order after reduction modulo each positive integer.
The corrected sequence lies in \(H_{j+1}\), so induction realizes
the corrected limit. Restoring the removed factors proves the
claim. In particular there is a braid matrix \(D'\) from \(N\)
matching \(D_*\) in all the prescribed tests including \(s^r\).
We use the same symbol for its restriction.

\section{Making the approximating matrices free}\label{sec:free}

It remains to arrange injectivity. We will replace \(D'\) by
\(Z_nD'Z_n\), where \(Z_n\) is invisible in all prescribed tests
but has a very simple limiting projective action at one auxiliary
real parameter. This step uses only the matrices.

In the abstract free group on \(X,Y\)
choose a nonempty reduced word \(w\) in the \(\ell\)-th lower central
subgroup, \(\ell=\max(3,r)\), beginning and ending with positive \(X\).
For instance start with \(Y\) and take \(\ell-1\) successive
commutators with \(X\) on the left. At each step the result still
involves \(Y\). Indeed, writing the preceding word as \(X^a u X^b\)
with \(u\) starting and ending in \(Y^{\pm1}\), its commutator
with \(X\) on the left reduces to \(X^{a+1}uX^{-1}u^{-1}X^{-a}\).
Conjugate by a sufficiently large positive power of \(X\) and
reduce to a word \(v_0\) beginning with \(X\).
Concatenate \(v_0\) with its letter reversal. There is no
cancellation at the join and reversal preserves each lower
central subgroup, being inversion composed with the automorphism
inverting both generators.

Set \(Z_n=w(x^{2n},y^{2n})\). These words lie in \(N\).
Let \(n\) tend to infinity through common multiples of the orders
of the unreduced matrices of \(x,y\) in all the finite tests.
Then \(Z_n\) is trivial in those tests. Both squares are the
identity at \(t=1\) since \(x(1)\) is a product of disjoint
transpositions in unreduced Burau. Commutators add congruence depths, so
\(Z_n\equiv I\bmod s^\ell\) as well. This works also after restriction.

For a real value \(t<-1\), put \(a=-t>1\) and write \(G_i\)
for row \(i\) of \(G\). The eigenvalues of \(x\) on \(e_3,e_1\)
are \(a,a^{-1}\) and its third eigenvalue is 1. The corresponding
left eigenrows are \(G_3,G_1\), respectively. Hence
\[
 a^{-2n}x^{2n}\longrightarrow e_3G_3/(1+t),\qquad
 a^{-2n}x^{-2n}\longrightarrow e_1G_1/(1+t).
\]
The two limits for \(y\) are the conjugates by \(B\).
Use the following nonvanishing facts to choose the real parameter.

\begin{itemize}
\item For \(i,k\in\{1,3\}\) and \(j=\pm1,\pm48,\pm96,\pm144\),
  \(G_i B^j e_k\) is nonzero as a Laurent polynomial. At
  \(-1\) the corresponding two-by-two array is
  \(\left(\begin{smallmatrix}j&-j\\-j&j\end{smallmatrix}\right)\).
\item For \(i=1,3\) the polynomials \(G_i(D')^{\pm1}e_i\) take the
  value 2 at 1 since \(D'(1)=D_*(1)=I\).

\end{itemize}
Avoid the finitely many real zeros. After scaling by \(a^{-2n|w|}\),
\(Z_n\) tends to a \emph{nonzero} multiple of \(e_3G_3\) and its
inverse with the same scaling tends to a nonzero multiple of
\(e_1G_1\). Indeed the rank-one products are nonzero at every
join. Repeated letters of the same generator have the same sign
by reduction, and changes of generator use \(j=\pm1\) above.
The end letters select the indicated column and row. The second
nonvanishing fact now gives the same limiting directions for
\(Z_nD'Z_n\) and its inverse with scaling \(a^{-4n|w|}\).

Consider the four matrices
\[
                 B^{-48j} Z_nD'Z_n B^{48j},\qquad 0\le j\le3.
\]
Their eight signed limits have attracting lines \(B^{-48j}e_i\)
and kernel planes with equations \(G_iB^{48j}=0\), \(i=3,1\)
for the positive and negative signs respectively. The lines
are distinct. Powers of \(B\) preserve the first and third
coordinates, and a nonzero power cannot fix \(e_1\) or \(e_3\)
here since \(B\) has eigenvalues \(1,a\) and fixes neither.
Each plane misses every listed line except the one for the
inverse letter, by the first nonvanishing fact and
\(G_i e_i=1+t\).

Choose disjoint small closed neighbourhoods of the eight lines
in the real projective plane avoiding every plane required by
these incidences. On each allowed neighbourhood the projective
actions converge uniformly to the corresponding attracting point,
since the limiting rank-one matrix has no kernel point there.
For all sufficiently large allowed \(n\), each letter therefore
takes every neighbourhood except that of its inverse into its
own. A nonempty reduced word moves a point chosen in a
neighbourhood different from those of its first letter and the
inverse of its last. This proves projective freeness and hence
freeness of the Laurent matrices, also after the central quotient.

Normality of \(N\) puts all four braid words in \(N\). They
match the four \(D_j\), which gives the required injective map
on the entire free group. This proves Theorem~\ref{thm:approx}. It gives no
density assertion for the whole unitary target.

\section{Twelve factors from folds and strand deletions}\label{sec:twelve}

The fold makes sense on all braids. On pure braids one can also
delete a specified strand. Four such maps at each of two orders
provide eight more coordinates. To use them we first need a
common finite-index domain.

\begin{theorem}\label{thm:twelve}
Each \(\mathcal G\) has a finite-index subgroup surjecting onto
\(F_2^{\,12}\), the direct product of twelve free groups of rank two.
\end{theorem}

\subsection{Finite index from the other embeddings}
\begin{proposition}\label{prop:lattice}
For \(d=8,10,18\) the specialized braid group \(H_d\) has finite
index in \(\mathcal U_d\). The projective kernel in \(B_4\) is
contained in the normal closure of
\[
             A^d,\qquad (AB)^{3j},\qquad (ABC)^4 ,
\]
where \(j=8,5,3\), respectively.
\end{proposition}

At ten we have already computed the exact index. The following
geometric argument gives finiteness uniformly. The basis \(S\)
of Section~\ref{sec:target} takes \(\mathfrak h_d\) to
\(\diag(1,1,t_d+t_d^{-1})\). The table gives all embeddings up to
complex conjugation, writing \(\zeta_l=\exp(2\pi i/l)\).
Weights are curvatures divided by \(2\pi\). The final columns give
denominators of collision angles as fractions of \(2\pi\).
\[
\begin{array}{cclccc}
\toprule
 d&t_d&\text{Other places}&\text{Weights}&
 \text{Half twist}&\text{Mixed twist }j\\
\midrule
 8&\zeta_8^5&\zeta_8&(3,3,3,3,4)/8&8&8\\
 10&\zeta_5^3&\zeta_5&(2,2,2,2,2)/5&10&5\\
 18&\zeta_9^5&\zeta_9,\zeta_9^2&(4,4,4,4,2)/9&18&3\\
\bottomrule
\end{array}
\]

In each row the displayed form has signature \((2,1)\) at the
chosen place and is positive definite at every other place in the
table. Hence the other images of an integral isometry are bounded.
If its projective image ranges over a compact set, the original
matrix is bounded too, since the quotient of the complex unitary
group by its compact scalar circle is proper. An element of
\(\mathbb Z[t_d]\) bounded at every embedding has only finitely
many possibilities for a fixed bound. Indeed the Vandermonde
matrix on all conjugates recovers its integral power-basis
coefficients. Thus the projective integral group is discrete and
the integral scalar kernel is finite.

For the other half of the argument, write \(\mu,\nu\) for the
first and last weight. They satisfy \(4\mu+\nu=2\) and
\(\exp(i(\pi-2\pi\mu))=-t_d\). By
Dlugie \cite[Corollary~1.2 and \S\S3--4]{D}
the projective representation is the monodromy pulled back by
capping the disk. Capping maps onto the mapping classes fixing
the fifth point, with kernel generated by the boundary twist.
The collision fractions are \(1/2-\mu\) and \(1-\mu-\nu\)
by \cite[Lemma~4.2]{D}.
At ten the fifth point is distinguished even though all weights
coincide, as in \cite[Remark~5.3]{D}.
Interchanging it with a moving point is unavailable, so its
collision uses a full turn. Equivalently one can take the
index-five point stabilizer before applying monodromy.

All weights are positive and less than one, and their sum is
two. Each possible pair has sum less than one. The table gives
reciprocals of integers for both types of collision, so the
completions are orbifolds by \cite[Lemma~4.3]{D}. They have
finite volume by Thurston \cite[Theorem~0.2]{Th}. At ten the cover
marking the fifth point inherits finite volume from the orbifold
of five interchangeable points. The maps onto the completed
orbifold groups and the identification with the holonomy groups
follow from Dlugie \cite[Lemmas~4.4--4.5]{D}.
Thus \(\mathrm P H_d\) is a lattice. To match the form, pull the area form
back to the Burau basis. Each generator preserves it up to a
positive scalar, necessarily one by absolute determinant. Its
ratio with \(\mathfrak h_d\) commutes with the three generators and hence
is scalar by the eigenline argument used for the centre. A small
ball about a point with trivial stabilizer in the larger discrete
projective group has disjoint translates. Its copies in the
lattice quotient, one per coset, have positive volume, so there
are only finitely many. The finite scalar kernel gives the linear
index assertion as well.

For the kernel assertion, the same lemmas and
\cite[\S5.1]{D} give normal generators from the collision
meridians and the capping kernel. Indeed the two collision meridians lift to a half twist and
a twist surrounding the other three moving points, and the
last generator accounts for capping. At eight we use only
this inclusion. The linear table in \cite[Theorem~1.3]{D} prints
\(\ell=4\) for \(n=4,d=8\), whereas the scalar \(t_8^4=-1\)
has order two. The projective argument kills the entire boundary
twist and needs no linear exponent. This proves
Proposition~\ref{prop:lattice}.

\subsection{A common domain}
For the rest of the proof use \(X=a^2,\ Y=b^2\) in the respective
triangle groups and write \(m_d=d/2\). The three numbers
\(4,5,9\) are pairwise coprime. Work first in \(\Gamma'\).
Pass to the
intersection of the preimages of \(M(PB_4)(t_d)\) in
\(\Gamma'\), where \(PB_4\) denotes the pure braids.
This has finite index by Proposition~\ref{prop:lattice} and
\([B_4:PB_4]=24\). It contains all pure
braid matrices. It contains the centre and also \(W_0\). The formula for the
lift of \(U\) works at eight as well by the block identity
in Section~\ref{sec:fold}. In \(S_4\),
\(T\) has permutation \((14)\), commuting with the permutation
\((14)(23)\) of \(\Delta\), so the realizing braid for \(W_0\)
is pure. At ten every member of this domain has trivial
permutation at one by reduction modulo \(\mathfrak p\), hence
\(\alpha_{10}\) lands in \(\mathcal K_{10}\).

For each specialization choose a realizing pure braid.
Folding it gives \(\beta_d\) into \(\mathcal K_d\). For eight
and ten we have four more maps into \(\mathcal K_d\), obtained
by deleting any specified strand of that pure braid and taking
the projective three-braid image at \(t_d\).

Here are the descent details. Deletion on pure braids respects
products by tracking the same label. In a conjugated pure twist
the conjugating paths cancel up to conjugation after deletion,
with the label at the twist determined by the first path.
A full twist on a disk of strands remains a full twist on
the surviving strands in that disk, as seen by rotating the
disk. Thus a conjugate of a \(d\)-th power of a half twist
deletes to the identity or to a conjugate of another such power.
A three-strand full twist to power \(j\) deletes either to
a central power or to a two-strand twist to power \(j\).
The latter is killed since \(d\mid 2j\) at eight and ten.
A boundary twist remains central. This proves well-definedness
by Proposition~\ref{prop:lattice}, since every listed normal
generator and every conjugate is pure.
For the fold the same inclusion works since the two full twists
fold to scalars. All these maps kill the Laurent centre. At
eighteen the divisibility fails, so we use only the fold.
In fact \((AB)^9\) specializes to the identity at eighteen
on the span of the first two roots and their common orthogonal
complement, whereas deleting strand three leaves \(a^6\ne1\)
projectively. Thus deletion really does fail there.

\subsection{Pairwise surjectivity}

The resulting twelve coordinates comprise five at eight, five
at ten, \(\alpha_{10}\) and \(\beta_{18}\). Their image projects
onto every pair of factors.

\begin{enumerate}
\item On pure braids each coordinate is onto. For a deletion lift
  the two generating squares on three strands by adjoining a
  stationary strand, moving the labels into place. For a fold
  use \(A^2,B^2\). For two different orders the same generating
  twists can be chosen as conjugates of squares of half twists.
  In the other coordinate their orders divide its \(m_d\), so
  raising to that \(m_d\)-th power kills the other coordinate and
  still generates the desired cyclic subgroup. This works in
  each direction.
\item For a fold and a deletion at the same order, delete strand
  four. The pure braids \(C^2,BC^2B^{-1}\) disappear but fold
  to \(X,bXb^{-1}=X^{-1}Y^{-1}\), respectively.
  Thus we generate the fold while the deletion is trivial. For
  deletions of strands four and three, use \(B^2,A^{-1}B^2A\).
  They disappear when deleting three and give \(Y,a^{-1}Ya\)
  when deleting four. These generate because
  \(X(a^{-1}Ya)Y=(ab)^3=1\). Conjugating the inputs by a
  four-braid permutes the labels and changes each resulting
  map only by conjugacy in the three-braid image, by tracking
  the deleted strand through the conjugating paths. This
  covers every pair of these types, including \(\alpha_{10}\)
  in place of the fold since they agree on braids.
\item For \(\alpha_{10},\beta_{10}\), pure braids supply the
  diagonal of \(\mathcal K_{10}\). Conjugates of \(W_0\)
  by arbitrary braids are in the domain since each specialized
  pure image is normal in its braid image. They supply
  \(1\times\mathcal K_{10}\) as before.
\end{enumerate}

In each case containing one entire factor and projecting
onto the other gives surjectivity to the pair.

\subsection{From pairs to the product}
The step from pairs to a finite-index image uses
the finite abelianizations. Fix one coordinate and prescribe
eleven arbitrary elements there. Lift each with a trivial
entry in a different one of the other eleven coordinates.
Their left-nested commutator is supported on the chosen
coordinate alone. Such commutators generate \(\gamma_{11}\)
of that factor, where \(\gamma_1=\mathcal K_d,\ \gamma_{i+1}=[\gamma_i,\mathcal K_d]\).
Indeed they are closed under simultaneous conjugation and
commutators of products expand into products of conjugates.
Each \(\gamma_{11}\) has finite index. Indeed the commutator
from \(\gamma_i\times\mathcal K_d\) to
\(\gamma_{i+1}/\gamma_{i+2}\) is additive in either entry,
since conjugation of the values disappears in that layer.
It therefore factors through \(\gamma_i/\gamma_{i+1}\) and
the abelianization of \(\mathcal K_d\), and its values
generate the next layer. Starting with the finite
abelianization \((\Z/m_d)^2\), induction gives finite
layers through degree ten. The joint image contains the
product of these twelve finite-index subgroups.

Finally the cyclic shift proof in Section~\ref{sec:retract}
works for every \(m=m_d\). The index-\(m\) kernel has
generators \(Y_0,\ldots,Y_{m-1}\) of order \(m\) with ordered
product one. Map them onto \(C_m*C_m\) by sending them to
\(u,u^{-1},v,v^{-1},1,\ldots,1\) for the two standard
generators \(u,v\). The kernel of \(u,v\mapsto1\) modulo
\(m\) is free of rank \(m-1\) by Section~\ref{sec:disk}. Hence each factor virtually surjects onto a
nonabelian free group. Intersect the domain in each factor
with its \(\gamma_{11}\). The image in \(F_{m-1}\) still has
finite index. An index-\(e\) subgroup of \(F_s\) has rank
\(1+e(s-1)\) by collapsing a spanning tree in its \(e\)-vertex
coset covering of the \(s\)-loop graph. Hence each intersection
surjects onto \(F_2\). The joint image contains the product of
these intersections, so its preimage gives the required
finite-index domain. This proves Theorem~\ref{thm:twelve},
since all coordinates kill the centre. This is a lower bound
on the number of factors.

\section{Alternating quotients and the modular fold}\label{sec:modular}

We first give an elementary route from Theorem~\ref{thm:twelve}
to large alternating quotients of the congruence kernel. It also
explains the role of independence when many copies of one simple
group occur. We then use a single fold to treat all finite groups.

\subsection{Simple sections of Laurent reductions}
A section of a group is a quotient of a subgroup. For finite linear
groups over fields the structure theorem of Larsen and Pink
\cite[Theorem~0.2]{LP} gives a series with a layer of groups of
Lie type below a subgroup of bounded index. In degree at most four
a Sylow argument using the primes \(5,7\) gives an explicit obstruction.

\begin{lemma}\label{lem:alternating}
No finite Laurent congruence image of \(\mathcal G\) has a section
isomorphic to \(A_m\) for \(m\ge49\).
\end{lemma}

\begin{proof}
Sections lift through quotients, so we may work before dividing by
the centre. A simple section of a finite product occurs in a factor.
Indeed, for a subgroup mapping onto a simple group, the kernel of
projection onto the first factor maps either trivially or onto the
simple group. In the first case use the projected subgroup, in the
second continue with the remaining factors. Thus we can work over
one finite local ring by Section~\ref{sec:local}. Reduction to its
residue field of characteristic \(p\) has a \(p\)-group kernel.
Its intersection with the subgroup dies in any nonabelian simple
quotient.

Choose \(\ell\in\{5,7\}\) different from \(p\). Extend the residue
field to size \(s\equiv1\bmod\ell\). For \(1\le j\le d\le4\)
the \(\ell\)-part of \(s^j-1\) equals that of \(s-1\).
Thus the diagonal torus contains a Sylow \(\ell\)-subgroup of
\(\GL_d(\F_s)\). All \(\ell\)-subgroups are abelian, also in
sections since a Sylow subgroup of a preimage maps onto a Sylow
subgroup. But \(A_m\) contains the nonabelian \(\ell\)-group
generated by \(\ell\) disjoint \(\ell\)-cycles and a cyclic shift
of their blocks on \(\ell^2\le49\) letters.
\end{proof}

Everitt \cite[Theorem]{Ev} obtains all sufficiently large alternating
groups as quotients of finitely generated non-elementary Fuchsian
groups, including our hyperbolic triangle groups.
Here each free factor already maps onto every \(A_m\), \(m\ge5\).
For odd \(m\) take \((1\,2\,3)\) and the long cycle, for even \(m\)
take \((1\,2\,m)\) and \((1\,2\,\ldots\,m-1)\). Conjugation gives
successive triples in the first case and successive pairs with
last letter \(m\) in the second. The first two overlapping triples
generate \(A_4\), since their subgroup is transitive with a point
stabilizer of order at least three. Thereafter two-transitivity
gives every triple through each new letter in turn.

Epimorphisms onto nonabelian finite simple groups with distinct
kernels are jointly onto any finite subproduct. At a first failure,
the kernel of projection onto the preceding product would have
trivial image in the last factor by simplicity, since a surjective
image would give the full product. The last map would
then factor through a single preceding coordinate, since the images
of the coordinates commute and are normal. This would identify
two kernels.

Let \(J\) be the finite-index domain in Theorem~\ref{thm:twelve}.
Distinct degrees give distinct kernels and the twelve copies in a
fixed degree come from separate coordinates. Thus \(\overline J
=\widehat J\) maps onto each finite subproduct of
\(\prod_{m\ge49}A_m^{12}\). The normal subgroup
\(\mathcal C\cap\overline J\) still maps onto every coordinate.
Otherwise the coordinate would factor through \(c_{\mathcal G}
(\overline J)\), hence through a subgroup of a finite Laurent
image by continuity and common refinement, contradicting the lemma.
In any finite subproduct the normal image therefore contains each
factor, by commuting with that factor alone and using perfectness.
Compactness gives a continuous surjection
\[
  \mathcal C\cap\overline J \longrightarrow \prod_{m\ge49}A_m^{12}.
\]
The domain is open in \(\mathcal C\).

\subsection{The fold at minus one}
By Section~\ref{sec:combine} restriction identifies the two
congruence topologies. We work in \(\Gamma'\) before passage to
the central quotient. In each completion passage to that quotient
has kernel the closure of the centre, by the finite quotient
description and common refinement of the tests. The profinite
central closure is contained in \(P\) and maps onto the
congruence central closure. Thus both \(\mathcal C\) and
\(\mathcal C_B\) map onto their counterparts downstairs by
correcting lifts centrally. The projective folds kill the centre,
so their images on these kernels are unchanged.

Write \(\tau:\mathcal G\to\PSL_2(\Z)\) for the projective action
of Section~\ref{sec:fold} at \(-1\), using the same symbol for
the map of profinite completions. In the basis
\([e_1,e_2,e_1+e_3]\) the generators \(A,B\) at \(-1\) are
block diagonal with last entry one and respective plane actions
\[
 a_0=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 b_0=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
The elements \(x,y\) of Section~\ref{sec:local} are lower
translations there, with rows \((0,-1),(-1,-1)\) forming an
integral basis. Put
\(L=M(K)=\langle x,y\rangle\) and \(S_0=\langle A,B\rangle\).
Then \(\mathcal B=LS_0\), \(\tau(L)=1\) and
\(\ker(\tau|_{S_0})=\langle(AB)^3\rangle\) on discrete matrices
by Section~\ref{sec:fold}. This central three-braid has
determinant \(t^6\).

In \(\PSL_2(\Z)\) the kernel of reduction modulo two is free on
\(X=\tau(A^2), Y=\tau(B^2)\). Indeed the conjugation identities
of Section~\ref{sec:triangle} hold already in the modular group,
so killing the subgroup generated by the squares gives at most
\(S_3\), attained modulo two. For freeness, nonzero powers of
\(a_0^2\) take \(|z|<1\) into \(|z|>1\) on the real projective
line, and nonzero powers of \(b_0^2\) do the reverse. A mixed
cyclically reduced word starting with an \(X\)-power and ending
with a \(Y\)-power takes infinity to a finite point by these
strict inclusions. Each generator has infinite order.

Let \(F\) be the completion of this free group, an open subgroup
of \(\widehat{\PSL_2(\Z)}\) by finite-index cores. We use
\[
 \begin{aligned}
 \lambda:F&\longrightarrow\SL_2(\widehat\Z),&
                  (X,Y)&\longmapsto(a_0^2,b_0^2),\\
 j:F&\longrightarrow P,& (X,Y)&\longmapsto(A^2,B^2),
 \end{aligned}
\]
and the abelianization \(\sigma:F\to\widehat\Z^{\,2}\) in this
basis. In particular \(\tau j\) is the identity on \(F\).

Already the preimages under \(\tau\) of the projective principal
subgroups at levels \(2^k\) give countably many independent copies
of every \(A_m\), \(m\ge49\), on \(\mathcal C\) itself. Indeed
these preimages are congruence open, so their completions contain
\(\mathcal C\). They map onto the completions of free groups of
unbounded rank, since the indices in the level-two group grow by
the upper shear and ranks follow from the coset graph formula of
Section~\ref{sec:twelve}. For fixed \(m\) use separate pairs of
free generators to map onto arbitrarily large finite powers of
\(A_m\). The normal image argument above preserves each such
surjection on \(\mathcal C\). Thus there are infinitely many
distinct kernels for each degree on this one group. Choose countably
many in each degree and apply finite independence and compactness.

\section{First jets and the braid part of the kernel}\label{sec:jetskernel}

To compute \(\tau(\mathcal C_B)\) we will start with a prescribed
element of \(F\) and correct its lift under \(j\) by a limit of
words in \(L\). The approximation argument gives a short list of
conditions for such a correction.

\subsection{Approximation of limits}
Write \(\overline L^{\,c}=c_{\mathcal G}(\overline L)\) for
closure in \(\mathcal G_{\rm cong}\).
Let \(E\) record the determinant, the matrix modulo
\(f=(t^2-1)^2\rho\), with \(\rho=t^2-t+1\), and the action at
\(i\) modulo the radical. The radical vector \((1,1+i,i)^T\)
is fixed by the lift condition of Section~\ref{sec:target}.
Determinants \(\pm t^w\) are read in
\(\{\pm1\}\times\widehat\Z\) by reduction modulo \((3,t^n-1)\)
for all \(n\). Equality modulo \(f\) means equality of the first
jets (values and derivatives) at \(1,-1\) and the values modulo
\(\rho\), all over \(\widehat\Z\). Indeed the finite free coefficient
module injects into the separate tests after extension to \(\Q_p\)
at each prime. This uses no interpolation modulo individual integers.

We claim that in \(\mathcal G_{\rm cong}\)
\begin{equation}\label{eq:test}
                      \ker E\ \subseteq\ \overline L^{\,c}.
\end{equation}
In fact the correcting words may be taken in \(M(N)\). To check
the starting conditions, regard a point of \(\ker E\) as a
determinant-one isometry in the product of completed local rings
of Section~\ref{sec:local}. The Chinese remainder theorem on powers
of maximal ideals gives this product, with inversion relating
paired factors. For odd \(p\) the induction in Section~\ref{sec:small}
starts with divisibility of the difference from \(I\) by
\((t-1)^2\) at \(1\) and by \((t+1)^2\rho/t^2\) at the combined
orders one and three. Both follow from \(f\), including at \(p=3\).
At order four the required translation is supplied by the last
test in \(E\) and Lemma~\ref{lem:smallfour} applies.

At \((2,t-1)\) use the basis \(O\) from Section~\ref{sec:small}.
Every block of the difference from \(I\) vanishes modulo
\((t^2-1)^2\), and all except the lower left vanish also modulo
\(t^2+1\). These three blocks are divisible in \(\Z_2[[t-1]]\)
by the monic product \(b=(t^2-1)^2(t^2+1)\). Indeed the quotient
by \(b\) is \(\Z_2[t]/b\), already complete since \(t-1\) is
nilpotent modulo two there. Polynomial division extends to the
series by density, as the ideal generated by \(b\) is compact
and hence closed. The finite free quotient injects into the
separate tests over \(\Q_2\). This gives precisely the divisibility
needed for the first level of \eqref{eq:smallmodule}, so
Lemma~\ref{lem:smalltwo} applies. At \((2,\rho)\) the proof of
Proposition~\ref{prop:small} requires only congruence modulo
\(\rho\), preserved by the preceding words in \(N\).

For larger orders the residue and layer corrections in
Section~\ref{sec:large} apply unchanged. Their conditions on the
target are the residue determinant and form, the linear equations
in \eqref{eq:ordinary-layer} and the inversion identity on paired
points, all valid in the completions. Independence of the finite
images across orbits, across primes at small orders and between
the solvable and perfect parts uses only the word images.
This proves \eqref{eq:test} by matching every finite list.
Consequently \(\overline L^{\,c}\) and \(Q\) are the full
preimages under \(E\) of the closures of \(E(L)\) and
\(E(\mathcal B)\), respectively, by compactness.

\subsection{The two derivatives}
At \(1\) the form \(G(1)\) is the dot product on the sum-zero
space in the difference basis. A matrix with value \(I\) there
has self-adjoint derivative by differentiation of the form
identity, since inversion negates the tangent. Express this
derivative as a sum of the six matrices
\((e_r-e_s)(e_r-e_s)^T\) on that space with coefficients
\(\ell_{rs}\) in order \(12,13,14,23,24,34\).
Indeed, extend by zero on the constant line over each \(\Q_p\).
The resulting symmetric matrix has zero row sums, so the negatives
of its off-diagonal entries are exactly these coefficients.
Projection along the constant line introduces at most a denominator
four. The trace is \(2\sum_{r<s}\ell_{rs}\).
These coefficients add under multiplication and braid conjugation
permutes the edges. For pure braids they are integral, since each
adjacent square contributes one on its own edge by the generator
formula, and their conjugates generate the pure group by the
presentation of \(S_4\).

For pure braid matrices and their profinite limits,
\begin{equation}\label{eq:edges}
 \begin{aligned}
 \sigma\tau&=(s_1-s_3,s_2-s_3),\\
 (s_1,s_2,s_3)&=(\ell_{12}+\ell_{34},\ell_{23}+\ell_{14},
                                            \ell_{13}+\ell_{24}).
 \end{aligned}
\end{equation}
In fact \(\tau\) sends the three adjacent squares to \(X,Y,X\).
On abelianization the conjugation identities of
Section~\ref{sec:triangle} permute \([X],[Y],-[X]-[Y]\)
as the three indicated pairs of opposite edges. This proves
\eqref{eq:edges} on all generating conjugates and hence on the
closure by continuity. Purity is a finite test at \(1\).

At \(-1\), if a determinant-one matrix has value \(I\), its
derivative in the basis of Section~\ref{sec:modular} has form
\begin{equation}\label{eq:jetminus}
               \begin{pmatrix}a&0&0\\0&a&0\\r&s&-2a\end{pmatrix}.
\end{equation}
Indeed this derivative is traceless and self-adjoint for the
alternating form with radical last. The upper right column is
zero, the two plane diagonal entries agree and twice each
off-diagonal plane entry vanishes. There is no two-torsion in
\(\widehat\Z\). For a constant last row, as in \(S_0\), the
derivative therefore vanishes. With that same last row and
value \(I\) only modulo an even integer \(n\), the argument
modulo \(n\) gives vanishing of the derivative modulo \(n/2\),
since the trace still gives \(2a=0\bmod n\).

\subsection{The exponent lattice}
Set \(H=\lambda(F)\) and write \(H'\) for its closed derived
subgroup. We have
\begin{equation}\label{eq:exponents}
 \sigma(\ker\lambda)=\mathcal A
   =\{(8u,8v):u,v\in\widehat\Z,\ u+v\equiv0\bmod3\}.
\end{equation}
This lattice has index \(192\). Modulo \(16\) the commutator
of \(a_0^2,b_0^2\) is
\(\left(\begin{smallmatrix}13&8\\8&5\end{smallmatrix}\right)\),
central in their image and of order four. A product
\(a_0^{2r}b_0^{2s}\) in that derived subgroup has lower right
entry one, so is the identity since \(5\) has order four modulo
\(16\). Hence \(8\mid r,s\). Modulo three the two squares
are conjugate and have the same nonzero class under
\(\PSL_2(\F_3)\simeq A_4\to C_3\) by their action on the four
lines. These give the asserted restrictions.

Conversely, profinite powers of the generators give both elementary
shears with entries in \(2\widehat\Z\), independently at each
prime. Write \(U(b),V(c)\) for upper and lower shears. For
\(d=1+bc\) a unit,
\[
  V(-c/d)U(b)V(c)U(-b/d)=\diag(d,d^{-1}).
\]
Thus at odd primes all of \(\SL_2(\Z_p)\) is available by
elimination, adding the second row to the first if needed for
a unit pivot. Use the displayed identity with \(b=c=2\) at
two and \(b=c=1\) elsewhere. Commuting the resulting diagonal
with the two shears multiplies their entries by \(d^2-1\)
and \(d^{-2}-1\), respectively. Hence \(H'\) contains both
shears of level \(48\widehat\Z\), with local levels \(16\) at
two, \(3\) at three and \(1\) elsewhere. In particular it
contains the principal subgroup of level \(48^2\), since at
two and three its unit pivot is \(1+bc\) with both \(b,c\)
of level \(48\), and at all other primes elimination gives the
full group.

It follows that \(a_0^{16u}b_0^{16v}\in H'\) for the pairs
in \eqref{eq:exponents}. At three use also conjugacy of the
two squares in the local factor to add their exponents modulo
three. Since \(\lambda(\ker\sigma)=H'\) by commutators and
compactness, we can correct \(X^{8u}Y^{8v}\) into \(\ker\lambda\)
without changing its exponents. This proves \eqref{eq:exponents}.

\subsection{Two small specializations of the lift}
We need two consequences of classical reduction for \(j(g)\),
\(g\in F\). First, if \(\lambda(g)=I\bmod3\), then
\(j(g)=I\bmod\rho\). At a primitive sixth root the first
two coordinates have an orthogonal fixed complement, since
\(1+t+t^2\ne0\) and the two generators fix that complement.
On the plane the linear image of \(A,B\) has order at most 24.
Indeed \((aba)^2=(ab)^3=-I\) and \(a^3=I\) there. Modulo
\(\{\pm I\}\) put \(s=aba,\ z=ab\). Then
\(s^2=z^3=(z^{-1}s)^3=1\). The three conjugates of \(s\)
by powers of \(z\) have product one in cyclic order, so the
first two commute and generate all three. This gives at most a
Klein four group normalized by \(z\). Reduction at \(t=-1\bmod3\)
gives all of \(\SL_2(\F_3)\), of order 24, hence is injective
on the linear image.

Second, if \(\lambda(g)=I\bmod8\) and both exponents of \(g\)
are divisible by four, then \(j(g)\) acts trivially modulo
the radical at \(i\). There \(e_1,e_2\) give a quotient basis.
Direct multiplication gives two involutions \(a^2,b^2\)
whose product squares to \(-I\). Their commutator is thus
central of order two. In the classical image modulo eight
the two generators have order four and their commutator is
\(5I\), also central of order two. Collect a word in either
group into the two generator powers followed by a commutator
power, using the same exponents. The generator powers vanish
in both, and triviality modulo eight forces an even commutator
exponent. Both arguments pass to limits since the images are
finite.

We conclude that
\begin{equation}\label{eq:sandwich}
  \tau(\mathcal C_B)=D:=\ker\lambda\cap\ker\sigma,\qquad
                  D\le\tau(\mathcal C)\le\ker\lambda .
\end{equation}
Indeed \(\mathcal C\) acts trivially at \(-1\) modulo every
integer. Its modular image lies in \(F\) by reduction modulo
two. There the actual plane action and the representative
given by \(\lambda\tau\) agree up to a single sign, by density
from integral matrices in the preimage of \(F\). The diagonal
entries in \(\lambda(F)\) are one modulo four, so the sign
for identity action is positive. For \(\mathcal C_B\) the
first jet at \(1\) kills \(\sigma\tau\) by \eqref{eq:edges}.

Conversely \(j(D)\) has determinant one and trivial first jet
at \(1\) since both exponents vanish. At \(-1\) the value
is \(I\) and the last row is constant, so \eqref{eq:jetminus}
gives the trivial jet there as well. The two specializations just
proved give the remaining tests in \(E\). By \eqref{eq:test}
each \(j(g)\) with \(g\in D\) can be divided by an element of
\(\overline L\) with the same congruence image. The quotient
belongs to \(\mathcal C_B\) and still maps to \(g\) under
\(\tau\), as required.

\section{Free profinite quotients of both kernels}\label{sec:freequot}

Mel'nikov \cite[\S4, after Proposition~4.2]{Mel} uses central
subgroups in the congruence quotient to prove countable profinite
freeness of the classical \(\SL_2(\Z)\) congruence kernel.
Here we give a lifting argument that allows the additional
abelian condition in \eqref{eq:sandwich}. The idea is to impose
one extra sign at a large prime. A lift to two copies interchanged
by that sign will be forced to remain onto in each copy when
restricted to the subgroup of interest.

Let \(N_0\) be any closed normal subgroup of \(F\) between \(D\)
and \(\ker\lambda\). Given continuous epimorphisms
\(N_0\to B_1\) and \(A_1\to B_1\) with \(A_1,B_1\) finite,
we will lift the first to a continuous epimorphism \(N_0\to A_1\).
Extend the given map to \(N_0V\) by killing an open normal
subgroup \(V\) of \(F\) with \(N_0\cap V\) in its kernel.
This works since \(N_0V/V=N_0/(N_0\cap V)\).

Under \((\lambda,\sigma)\) the group \(F/D\) contains
\(H'\times1\) by commutators and compactness. In particular
it contains every \(\SL_2(\Z_p)\) factor for \(p\ge5\)
separately, by the proof of \eqref{eq:exponents}. The image
of \(V\) is open in \(F/D\), so contains all these factors
outside a finite set. For such a prime \(p\) put
\[
 U=\{g\in N_0V:\lambda(g)\equiv\pm I\bmod p\}.
\]
This group contains \(N_0\) and maps onto \(B_1\times C_2\)
by the extension and the sign. In fact a lift in \(V\) of
the element \(-I\) supported only at \(p\) in \(F/D\)
has negative sign and is central modulo \(N_0\).

The open subgroup \(U\) is free profinite of rank \(1+[F:U]\)
by the coset graph computation on the dense abstract free group
and the full induced topology on finite-index subgroups. The
rank grows without bound since reduction on \(V\) is onto
\(\SL_2(\F_p)\). For sufficiently large \(p\) lift the map on
\(U\) to an epimorphism onto the group on the left in
\[
 (A_1\times_{B_1}A_1)\rtimes C_2 \longrightarrow B_1\times C_2,
\]
where the involution swaps the copies. Indeed keep a bounded
subset of basis elements whose images generate the target on
the right, and choose lifts. Multiply each spare basis element
by a word in the chosen ones to make its image trivial on the
right. This is an invertible basis change, so the spare elements
can now supply generators of the finite kernel.

The image of \(N_0\) lies in the base and projects onto the same
normal subgroup \(M_1\) of \(A_1\) in both coordinates, by
normality and the swap. \(M_1\) maps onto \(B_1\). If \(M_1\ne A_1\)
we obtain a sign-preserving epimorphism
\[
 U/N_0\longrightarrow (A_1/M_1)^2\rtimes C_2 .
\]
Indeed the kernel of \(A_1\to B_1\) maps onto \(A_1/M_1\),
giving independent coordinates. No element with negative sign
can centralize this base, since it exchanges the two factors.
This contradicts the central element above. Hence projection
onto the first copy gives the required epimorphic lift on \(N_0\).

For completeness this lifting property identifies \(N_0\). The
free profinite group on a sequence tending to one is the inverse
limit over finite marked quotients killing all but finitely many
basis elements. It has a countable base and the same lifting
property by using spare generators. Also \(N_0\) has a countable
base as a subgroup of \(F\). Starting at the trivial common
quotient, alternately refine the map on one side by adjoining
the next finite quotient on a countable cofinal list, taking the
joint image. Lift the other map onto this image by the property
just proved. The common inverse system is cofinal on both sides,
giving the isomorphism.

Both images in \eqref{eq:sandwich} are normal in \(F\), since
\(\tau(P)\) contains \(F\). Thus each kernel maps onto the free
profinite group of countably infinite rank. For any countable
product of finite groups, send successive basis elements to
finite generating sets supported on one coordinate at a time.
These images tend to one and generate densely, so compactness
gives surjectivity. Taking countably many copies of each \(A_m\)
for \(m\ge5\) proves Theorem~\ref{thm:kernel}.

\section{One finite test for the congruence closure}\label{sec:finite-test}

We now solve the conditions imposed by \(E\) on a neighbourhood
of the identity. We work in reduced coordinates upstairs, and
identify profinite elements with their images under \(c_{\mathcal G}\)
when evaluating congruence tests.

\subsection{Changing just the derivative at one}
By \eqref{eq:exponents} take \(g\in\ker\lambda\) with
\(\sigma(g)=(8,-8)\). Then \(j(g)\) has determinant one and
trivial first jet at \(-1\) by \eqref{eq:jetminus}. Both small
specializations of Section~\ref{sec:jetskernel} are trivial.
At \(1\) the value is \(I\) and the edge vector has entries
\(8,-8\) on \(12,23\), with all others zero, by the definition
of \(j\). Conjugating by braids gives the scaled differences of
any two edges sharing a vertex. The graph on edges defined by
this adjacency is connected. Adding along paths and taking
profinite powers, we can thus realize every sum-zero vector in
\(8\widehat\Z^{\,6}\) in \(Q\), with all other tests unchanged.

For the other corrections put
\[
 u=[x,y],\quad v=[x,u],\quad w=[y,u],\quad z=[xy,u],\qquad
 D_\circ=t^{16} W_0 .
\]
The scalar is central by Section~\ref{sec:target}. The five
matrices have determinant one and value \(I\) at \(1,-1\).
Here are their remaining tests. The second column uses
\eqref{eq:jetminus} and the fourth is the action modulo the radical.
\begin{equation}\label{eq:correctiontable}
\begin{array}{c@{\quad}r@{\quad}ccr}
\toprule
 & (a,r,s)&\bmod\rho&i&(\ell_{12},\ell_{13},\ell_{14},\ell_{23},\ell_{24},\ell_{34})\\
\midrule
 D_\circ &(-2,-102,0)&t^2I&-I&(3,3,-13,-3,5,5)\\
 u&(-2,6,6)&t^2 I&-I&(-1,1,1,-1,-1,1)\\
 v&(0,0,6)&I&I&(0,-2,-2,2,2,0)\\
 w&(0,6,6)&I&I&(2,0,-2,2,0,-2)\\
 z&(0,6,12)&I&I&(2,-2,0,0,2,-2)\\
\bottomrule
\end{array}
\end{equation}
These identities follow by multiplying \eqref{eq:construction}
and the two translation words in the indicated rings. For the last
column one can check the weighted sum of edge matrices on each
of the three consecutive differences against the derivative.

\subsection{Proof of Theorem~\ref{thm:open}}
Take a discrete matrix congruent to \(I\) modulo
\(\mathfrak a\) in \eqref{eq:oneideal}. Put \(n=2304=48^2\).
The value at \(1\) is a permutation and therefore exactly \(I\).
The determinant is \(t^k\) with \(n\mid k\) by its derivative.
The value modulo \(\rho\) and the action modulo the radical at
\(i\) are also exactly trivial. In fact the diagonalization by
\(S\) of Section~\ref{sec:target} makes \(G/(1+t)\) positive
definite at both values after removing any radical. Integral
isometries of these imaginary quadratic lattices form finite
groups by boundedness. At \(i\) the quotient lattice is free
since the radical vector has a unit coordinate. On a free integral
lattice the kernel of reduction modulo three is torsion-free.
For a prime-order element \(I+3^a U\), with \(a\ge1\) maximal,
the first nonconstant term in the binomial expansion of that
power has valuation \(a\) or, for order three, \(a+1\).
All later terms have higher valuation. This proves the assertion
since \(3\mid n\).

We remove factors of \(Q\) on the right, keeping these three
values fixed. We track the divisibility of both derivatives.

\smallskip
\noindent\emph{Determinant and plane action.}
Divide by \(t^{k/3}I\), a central braid scalar with exponent
divisible by twelve. Both jets still equal the identity modulo
\(n/3\), and the value at \(-1\) is unchanged. Its plane action
lies in the principal subgroup of level \(n\), hence equals
\(\lambda(g)\) for some \(g\in\ker\sigma\) by the proof of
\eqref{eq:exponents}. Divide by \(j(g)\). Its determinant is one,
both small specializations are trivial, and its derivative is
zero at \(1\) and divisible by \(n/2\) at \(-1\) by the constant
last row calculation following \eqref{eq:jetminus}. The remaining
value at \(-1\) is a translation of level \(n\), since the
radical vector is fixed.

\smallskip
\noindent\emph{Translation.}
Remove it using powers of \(x,y\) with exponents in \(n\widehat\Z\),
since their two rows are an integral basis. Their orders divide
\(2,3,4\) respectively at the three fixed tests by the generator
formulas. At \(1\) the derivatives of these powers are divisible
by \(n/2\). Modulo \((t+1)^2\) we have \((x-I)^4=(y-I)^4=0\),
since the squares vanish at \(-1\). The first three positive-degree
binomial coefficients of an integer multiple of \(n\) are divisible
by \(n/6\), and the same holds by continuity for profinite powers.
Thus the values at \(1,-1\) are now \(I\), with derivatives
divisible by \(384=n/6\).

\smallskip
\noindent\emph{The two derivatives.}
In \eqref{eq:correctiontable} use exponent \(-a/2\) on \(u\)
to remove the diagonal at \(-1\). This is a multiple of \(192\)
and hence of six. Divide the remaining two bottom entries by six
and use the unimodular rows \((0,1),(1,1)\) of \(v,w\).
The resulting exponents are multiples of eight and all these
corrections preserve the three fixed values. At \(1\) the initial
divisibility by \(384\) gave edge coefficients divisible by \(96\)
even allowing for the denominator four. The corrections preserve
divisibility by eight. The coefficients sum to zero by the
determinant, so the adjacent-edge correction finishes the matching.

The remainder belongs to \(Q\) by \eqref{eq:test}. Discrete points
of the kernel of reduction modulo \(\mathfrak a\) are dense in the
completed kernel since it is open. Thus this whole kernel lies
in \(Q\). This proves the claimed inverse image description, also
under restriction and in the central quotients since the centre
lies in the braids. We make no minimality claim for \(\mathfrak a\).

\subsection{The normalized conjugator}
By \eqref{eq:correctiontable} the only nontrivial test for
\(D_\circ u^{-1}v^{-17}w^{18}\) is the derivative at \(1\),
with vector \((40,36,-16,0,-28,-32)\). The word \(vwz^{-1}\)
also has just that derivative, with vector \((0,0,-4,4,0,0)\).
Subtract the latter after interchanging labels \(3,4\) by braid
conjugation. All entries are now divisible by eight. The same
edge correction and \eqref{eq:test} put \(D_\circ\), hence \(W_0\),
in \(c_{\mathcal G}^{-1}(Q)\). This completes the proof of
Theorem~\ref{thm:open}. Section~\ref{sec:triangle} now gives
all pairs \((1,k)\), \(k\in\mathcal K_{10}\), on discrete
elements passing the congruence tests.

\section{The exact modular image}\label{sec:lee}

To attain the upper bound in \eqref{eq:sandwich} we must supply
all of \(\mathcal A\) in \eqref{eq:exponents}. For example the
edge vector of \(D_\circ\) forces \((0,-24)\) on a matching
profinite braid by \eqref{eq:edges}. Its conjugates give only
multiples of \(24\). A three-strand example of Lee supplies
the missing classes modulo three.

\subsection{An integral matrix}
We spell out the product from Lee \cite[Definition~4.8 and
p.~32]{L3} to fix both the rational parameters and the signs.
Put
\[
  \Phi=1+t+t^{-1},\qquad
  G(r)=\begin{pmatrix}t-r^2&r\\-\Phi r&t^{-1}-r^2\end{pmatrix}.
\]
Form a list of forty rationals in the following order.
\begin{enumerate}
\item For \(k=1,\ldots,9\) use \(-1/k\) for odd \(k\) and \(k\)
for even \(k\).
\item Append
\[
 -\tfrac{11}8,\ \tfrac{13}{17},\ -\tfrac{18}{19},\
 \tfrac{25}9,\ \tfrac8{31},\ -\tfrac{41}{17},\
 \tfrac{31}{46},\ -\tfrac{38}{43},\ \tfrac{29}{37},\
 -\tfrac{20}{23}.
\]
\item For \(k=21,20,\ldots,1\) use \(-k\) for odd \(k\)
and \(1/k\) for even \(k\).
\end{enumerate}
For \(r=n/m\) in lowest terms use \(m^2G(r)\) at odd positions
and its adjugate at even positions. Multiply from left to right
and divide by the positive gcd of all Laurent coefficients.
Direct multiplication gives
\[
 \begin{pmatrix}a&b\\-\Phi\bar b&\bar a\end{pmatrix},
 \qquad a\bar a+\Phi b\bar b=1.
\]
Conjugate by \(\diag(-\Phi,1)\) over the fraction field, then
change basis to obtain
\[
 S_2=\begin{pmatrix}1&1\\0&1+t\end{pmatrix},\qquad
 M_2=S_2\begin{pmatrix}a&-\Phi b\\\bar b&\bar a\end{pmatrix}S_2^{-1}.
\]
This preserves the leading plane form \(G_2\) since
\(S_2^*G_2S_2=(1+t)\diag(1,\Phi)\).
Use \(\diag(M_2,1)\) in the basis
\([e_1-e_2,e_2-e_3,(1,t,t^2)^T]\) in three strands, then append
a fixed fourth strand. Cancelling denominators gives an integral
matrix preserving the unreduced form and fixing the distinguished
vector. Denote its restriction by \(D_L\).
The determinant is one. The other identities needed from the
product are
\[
 \begin{gathered}
 D_L(1)=D_L(i)=I,\qquad D_L\equiv I\bmod\rho,\\
 M_2(-1)=\begin{pmatrix}1&3600\\0&1\end{pmatrix}=a_0^{3600},
 \qquad M_2'(1)=\begin{pmatrix}-8&16\\8&8\end{pmatrix},\\
 \ell(D_L)=(-8,8,0,0,0,0).
 \end{gathered}
\]
In particular \(D_L\in\Gamma'\). For the singular change of basis
at \(-1\), one finds \(a(-1)=1,\ b(-1)=0,\ a'(-1)=-900\)
and \(b'(-1)=900\). Thus the upper right entry is
\(-2a'(-1)+2b'(-1)=3600\), giving \(\tau(D_L)=X^{1800}\).

\subsection{Correcting the matrix}
Choose \(g\in F\) with \(\lambda(g)=a_0^{3600}\) and
\(\sigma(g)=(-16,-8)\). This is possible by \eqref{eq:exponents}
since the change from \(X^{1800}\) is \((-1816,-8)\in\mathcal A\).
Put \(h=j(g)(AB)^{24}\in P\). Its determinant is one. Each
three-strand full twist adds one on \(12,13,23\), so
\(\ell(h)=\ell(D_L)\). The small values agree by
Section~\ref{sec:jetskernel}, since \((AB)^3\) acts by \(t^3I\)
on the plane. At \(-1\) the plane actions agree and so do the
actions on the fixed complement, since both use the same
three-strand lift, invertible there. The ratio has constant
last row, so \eqref{eq:jetminus} gives equality of the first
jets there as well.

By \eqref{eq:test} we can divide \(D_Lh^{-1}\) by an element
of \(\overline L\) with the same congruence image. We obtain
\(c\in\mathcal C\) with \(\sigma\tau(c)=(1816,8)\), since
\(\tau\) kills \(L\) and the three-strand full twist.
Conjugating by braids permutes the three pair classes modulo
the diagonal. After division by eight the resulting vectors
are \((r-s,q-s)\) for permutations \((r,q,s)\) of \((227,1,0)\).
Their coordinate sums vanish modulo three and the gcd of their
two-row minors is three. Hence the closed span before division
is all of \(\mathcal A\). Since \(\tau(\mathcal C)\) already
contains \(D\) by \eqref{eq:sandwich}, we have proved
\begin{equation}\label{eq:modularimage}
 \tau(\mathcal C)=\ker\lambda,\quad
 \tau(\mathcal C_B)=D,\quad
 \tau(\mathcal C)/D\cong\mathcal A\cong\widehat\Z^{\,2}.
\end{equation}
The last isomorphism uses the completion of a rank-two integral
lattice of index \(192\). Thus \(\sigma\tau\) gives the group
quotient of Theorem~\ref{thm:comparison}.

\section{The joint comparison}\label{sec:joint}

Write \(K_5=\mathcal K_{10}=\Delta(5,5,5)\) and
\(K'_5=[K_5,K_5]\), of index \(25\). All finite-index subgroups
here have the full induced profinite topology by taking cores.
Abbreviate the two completed comparisons by
\(\alpha=\alpha_{10},\ \beta=\beta_{10}\).
On the inverse image of \(F\) under \(\tau\) we have
\(\alpha=\pi\tau\), where
\[
   \pi:F\longrightarrow\widehat K_5
\]
imposes \(X^5=Y^5=(XY)^5=1\) by Section~\ref{sec:triangle}.
We use the same letters for the generators and their images.
Projectivizing \(\lambda\) modulo five gives a surjection
\(\chi:\widehat K_5\to\PSL_2(\F_5)\). Indeed the shears
generate modulo five and satisfy the relations projectively
since their product has trace \(-2\). Put \(R=\ker\chi\).

\subsection{The first comparison}
We claim that
\begin{equation}\label{eq:firstimage}
      \pi(D)=R\cap\widehat{K'_5},\qquad \pi(\ker\lambda)=R .
\end{equation}
For the first equality the inclusion follows from the two
defining conditions on \(D\). The image \(F/D\) in
\(H\times\widehat\Z^{\,2}\) is a product of the closed local
images of the two marked generators. Indeed taking profinite
powers supported at just one prime isolates precisely that
component of each generator by unipotence. In
\(\widehat K_5/\pi(D)\) every factor except that at five dies
since both generators have order dividing five.

At five we have \(\SL_2(\Z_5)\times\Z_5^2\) by the commutator
calculation for \eqref{eq:exponents}. Commuting the fifth powers
of the generators with \(\diag(2,1/2)\) kills both level-five
shears separately from the abelian part, since the multipliers
\(4-1,1/4-1\) are units. Their normal closure contains the full
principal subgroup of level five. To see the diagonal step,
write \(U(b),V(c)\) for upper and lower shears. For \(a=1+5c\),
\[
  \diag(a,a^{-1})=V(-c/a)\,U(5)\,V(c)\,U(-5/a).
\]
After killing level-five shears this reduces to \(V(c-c/a)\),
also of level five. Ordinary elimination now gives the assertion.
Thus the fifth-power relations kill \(5\Z_5^2\) as well.
Finally \((XY)^5\) kills \(-I\) modulo five by the trace
calculation. The quotient is therefore at most
\(\PSL_2(\F_5)\times\F_5^2\), and maps onto that product by
\(\chi\) and abelianization, using the full local product.
This proves the first equality of \eqref{eq:firstimage}. For the
second, \(\pi(\ker\lambda)\) lies in \(R\), contains \(\pi(D)\)
and maps onto all of \(\F_5^2\) by \eqref{eq:exponents}.

\subsection{The second comparison}
We first show \(\beta(\mathcal C)\subseteq\widehat{K'_5}\).
The permutation test already gives containment in \(\widehat K_5\).
For the abelianization take a discrete element congruent to \(I\)
at \(t_{10}\) modulo \((1-t_{10})^2\). Choose a braid realizing
this specialization by Proposition~\ref{prop:ten}. It is pure by
faithful permutation reduction modulo \(1-t_{10}\). Taylor expansion
now makes its derivative at \(1\) vanish modulo five, since
\(\Z[t_{10}]/(1-t_{10})=\F_5\). All six edge coefficients vanish
modulo five as four is a unit. By \eqref{eq:edges} and agreement
of the folds on braids, its class in \(K_5/K'_5\) vanishes.
The kernel of this finite Laurent test is open, so the inclusion
follows by density.

For the converse use the approximation of \(D_*=[W_0,L_0]\)
by \(M(N)\subseteq L\) in Section~\ref{sec:closures}. Dividing
by a matching limit gives an element of
\(\mathcal C\cap\ker\tau\), since \(\tau(W_0)=1\).
Both comparisons kill \(L\). Thus by Section~\ref{sec:retract}
the second comparison still gives
\[
                       [Y,Y^{-1}X^{-1}Y^{-3}] .
\]
Its normal closure in \(K_5\) is \(K'_5\), since killing it
makes \(X,Y\) commute. Pure braid conjugations realize all of
\(K_5\). Taking closures gives the full second axis. Together
with \eqref{eq:modularimage} and agreement on \(P\) this gives
\begin{equation}\label{eq:jointimage}
 \begin{aligned}
 (\tau,\beta)(\mathcal C)&=\ker\lambda\times\widehat{K'_5},\\
 (\tau,\beta)(\mathcal C_B)&=\{(d,\pi(d)):d\in D\}.
 \end{aligned}
\end{equation}
In particular \eqref{eq:firstimage} gives the two order-ten images
\[
 (\alpha,\beta)(\mathcal C)=R\times\widehat{K'_5},\qquad
 (\alpha,\beta)(\mathcal C_B)=\diag(R\cap\widehat{K'_5}).
\]

\subsection{Which cosets the two comparisons distinguish}
The exact quotient of \eqref{eq:cosets} seen by \eqref{eq:jointimage}
is the compact space
\begin{equation}\label{eq:relative}
 \begin{gathered}
 \{(v,k)\in\mathcal A\times\widehat K_5:
                       [k]_{\rm ab}=-v\bmod5\},\\
 c\mathcal C_B\longmapsto
      \bigl(\sigma\tau(c),\,\beta(c)\alpha(c)^{-1}\bigr).
 \end{gathered}
\end{equation}
The formula is constant on right multiplication by \(\mathcal C_B\).
For a prescribed pair choose \(n\in\ker\lambda\) with
\(\sigma(n)=v\). Then \(k\pi(n)\in\widehat{K'_5}\), so take
\((n,k\pi(n))\) in \eqref{eq:jointimage}. Two pairs in the first
image in \eqref{eq:jointimage} with the same invariant differ on
the right by an element of the graph in its second line. Thus the
induced map from the coset space of those images is a continuous
bijection of compact Hausdorff spaces. Projection to \(\widehat K_5\)
is onto since \(\mathcal A\) surjects modulo five. This completes
the proof of Theorem~\ref{thm:comparison}. Whether these comparisons
separate all points of \eqref{eq:cosets} is a further question.

\section{The remaining separability question}\label{sec:separability}

Work in \(\mathcal G=\Gamma'\) before dividing by the centre.
We prove Theorem~\ref{thm:match} by successively matching the fold,
the three specializations and the integral tests \(E\) of
Section~\ref{sec:jetskernel}. At each step we divide out a braid
on the right. We need the remainder to lie in the ambient
profinite closure of the braids trivial on \emph{all} tests
already matched.

Write \(\omega\) for the exponent of \(t\) in the determinant.
The map \((\tau,\omega)\) identifies \(S_0=\langle A,B\rangle\)
with
\[
  \{(u,n)\in\PSL_2(\Z)\times\Z:
                      [u]_{\rm ab}=n\bmod 6\}.
\]
Indeed the modular abelianization is cyclic of order six with
both generators of class one. The kernel of \(\tau\) on \(S_0\)
is generated by \(Z=(AB)^3\), with \(\omega(Z)=6\), by
Section~\ref{sec:fold}. The inverse image of the displayed subgroup
in \(\mathcal G\) therefore retracts onto \(S_0\). It has finite
index and contains \(\mathcal B=LS_0\), on which the retraction
\(r\) is the fold with kernel \(L\). Thus every
\(g\in\mathcal G\cap P\) belongs to this open subgroup and
\[
                         g r(g)^{-1}\in\overline L
\]
by continuity of \(u\mapsto u r(u)^{-1}\) in the profinite topology.

\subsection{Three specializations}
Put \(T_0(g)=(g(t_8),g(t_{10}),g(t_{18}))\). Write \(H_d,L_d,S_d\)
for the evaluations of \(\mathcal B,L,S_0\) at \(t_d\).
We need two properties of \(T_0(L)\). Every discrete matrix
in \(\overline L\) specializes into \(T_0(L)\), and every finite
quotient of \(T_0(L)\) is detected by finite quotients of the
three evaluated ambient groups.

First, \(H_d\) has finite index in \(\mathcal G(t_d)\) by
Proposition~\ref{prop:lattice}. The same proposition gives the
projective fold \(\beta_d:H_d\to\mathcal T_d\), since the normal
generators listed there fold to scalars. We claim that
\[
                     L_d=\ker(\beta_d,\det)\quad\text{in }H_d.
\]
The inclusion from left to right follows from the definition
of \(L\). Since \(H_d=L_dS_d\), it suffices to check \(S_d\).
By the triangle presentation in Section~\ref{sec:triangle},
a word in \(A,B\) with trivial projective fold is a product of
conjugates of \(A^d\) and a power \(Z^j\). The former vanish at
\(t_d\). On the first two coordinates \(Z\) acts by \(t_d^3 I\),
fixing the complementary orthogonal line since
\(1+t_d+t_d^2\ne0\). Thus \(L_d\cap S_d\) is finite.
For determinant one we need \(d\mid 6j\), which kills \(Z^j\)
at ten and eighteen. At eight we get \(4\mid j\), and \(Z^4\)
specializes into \(L_8\) because \((ABC)^8\) specializes to the
identity and folds to \(Z^4\). This proves the claim.

The determinant image on \(H_d\) is finite and \(\mathcal T_d\)
is residually finite. Indeed a nonscalar integral representative
remains nonscalar modulo a prime ideal avoiding a nonzero
off-diagonal entry or diagonal difference. Hence \(L_d\) is
closed in the profinite topology of \(\mathcal G(t_d)\).

Moreover this topology induces the full profinite topology on
\(L_d\). Any finite-index subgroup of \(L_d\) contains a
characteristic subgroup \(V\) of finite index, by intersecting
all subgroups of that index in the two-generator group \(L_d\).
By matrix reduction choose a finite-index subgroup \(S'\)
of \(S_d\) avoiding the finitely many nonidentity elements
of \(L_d\cap S_d\). Since \(S_d\) normalizes \(V\), the subgroup
\(VS'\) has finite index in \(H_d\) and meets \(L_d\) in \(V\).
Taking its core in \(\mathcal G(t_d)\) gives the required finite test.

We now identify \(T_0(L)\) with the fibre product of the \(L_d\)
over the common permutation group
\(V_4=\langle x(1),y(1)\rangle\) of double transpositions and
the identity. Sending \(t_d\) to \(1\) modulo \(2,5,3\),
respectively, recovers the permutation. Even in characteristic
two the supports of the differences \(e_j-e_k\) detect every
unordered pair. To isolate one coordinate, raise \(x=CA^{-1}\)
and \(y=BxB^{-1}\) to the least common multiple of the other two values of \(d\). Their orders at \(t_d\) divide \(d\) since \(A,C\)
commute. The exponent has gcd two with \(d\), so further powers
give the squares in that coordinate alone. Their \(H_d\)-conjugates
are also available by normality of \(L\) in \(\mathcal B\).
Killing all these conjugates in \(L_d\) leaves two involutions
whose product squares to one by \(AyA^{-1}=x^{-1}y\).
The quotient therefore has order at most four, proving that
we have isolated each permutation kernel. The common permutation
is arbitrary, which proves the fibre product assertion.

In particular, for \(g\in\mathcal G\cap\overline L\) the
specializations belong to \(L_d\) by closedness and have the
same permutation, so \(T_0(g)\in T_0(L)\). Also \(T_0(L)\)
has finite index in the product. The kernel of any finite
quotient of \(T_0(L)\) thus contains a product of finite-index
subgroups of the factors, by intersecting with each axis.
The induced topologies just proved give the second property.

\subsection{Preserving the earlier matches}
Here is the observation that allows us to keep one braid throughout.
Let \(H\le D\le\mathcal G\) and let \(q:D\to R\) be a homomorphism.
Suppose that for every finite quotient of \(q(H)\) there is a
finite test on \(\mathcal G\) killing \(\ker q\) whose kernel
on \(H\) maps trivially to that quotient. Then
\[
        \ker q\cap\overline H=\ker q\cap\overline{H\cap\ker q}.
\]
Indeed, given any finite test \(p\) on \(\mathcal G\), apply the
hypothesis to the quotient \(p(H)/p(H\cap\ker q)\) of \(q(H)\).
Approximate a point of the left side by an element of \(H\)
matching both \(p\) and the additional test. Its \(p\)-value
lies in \(p(H\cap\ker q)\), as required.

Starting with \(g\in\mathcal G\cap\overline L\), divide by an
element of \(L\) matching \(T_0(g)\). The observation with
\(q=T_0\) puts the remainder in \(\overline{L\cap\ker T_0}\).
Its determinant is one by finite Laurent reductions. The value
at \(1\), the value modulo \(\rho=t^2-t+1\) and the action
modulo the radical at \(i\) together form a finite test.
Indeed the first is a permutation and the other two preserve
positive definite forms on lattices over imaginary quadratic
integer rings, using the quotient form at \(i\).
Divide by a word of \(L\cap\ker T_0\) matching this test.
The observation applies immediately to a finite test, so the
remainder lies in the closure of the subgroup also killing
these values.

Two additive steps finish the argument. At \(-1\) the elements
of \(L\) are translations with rows in \(\Z^2\), as seen on
\(x,y\) in Section~\ref{sec:modular}. The remainder is also a
translation by reduction modulo every integer. On the subgroup
\(D\) of such matrices take \(q\) to be the row. After matching
the row, take \(D\) to consist of matrices with identity values
at both \(1\) and \(-1\), and \(q\) to be the \emph{pair} of
derivatives there, additive by the product rule.

In each step let \(H\) be the subgroup of \(L\) killing the
tests matched so far. The image \(q(H)\) is a subgroup of a
finite-rank integral lattice. In Smith coordinates it is defined
by divisibility and zero conditions. Thus an integral point
approximated modulo every integer belongs to it, and every
finite quotient of it is detected by reduction modulo some
integer. The latter reductions come from ambient finite tests
on the value at \(-1\) or on the two first jets. We can
therefore divide by a matching word in \(H\) and apply the
observation at each step.

\subsection{A criterion in the folding kernel}
Set \(U_0=\ker(E,T_0)\) and \(L_1=L\cap U_0\).
Restoring the factors, including the initial fold, gives
\[
        \mathcal G\cap P=(U_0\cap\overline{L_1})\,\mathcal B .
\]
This proves Theorem~\ref{thm:match}. Since \(\tau,\omega\)
vanish on \(U_0\), we have \(\mathcal B\cap U_0=L_1\).
Consequently
\begin{equation}\label{eq:reduction}
  \mathcal B\text{ is separable in }\mathcal G
       \quad\Longleftrightarrow\quad
  U_0\cap\overline{L_1}=L_1 .
\end{equation}
The left side is unchanged by the unreduced lift or passage to
the central quotient. Indeed the centre lies in the braid image,
so quotienting a separating finite image by the image of the
centre preserves separation.

By \eqref{eq:test} every element of \(U_0\) already passes the
congruence tests for \(L\). The closure in \eqref{eq:reduction}
uses the ambient profinite topology. More explicitly, put
\(J_0=\ker(\tau,\omega)\). The open subgroup of the retraction
is \(J_0\rtimes S_0\). Ambient finite tests restrict on \(J_0\)
to quotients by \(S_0\)-invariant finite-index normal subgroups.
Conversely each such quotient extends to a finite semidirect
product using the induced action of \(S_0\), and taking a core
gives an ambient test detecting it. It remains open whether
these tests separate every \(g\in U_0\setminus L_1\) from \(L_1\).

\section{One conjugacy orbit and its apartment}\label{sec:frame}

Keep \(\mathcal G=\Gamma'\) and \(J_0=\ker(\tau,\omega)\).
For \(g\in J_0\), membership in \(L=\langle x,y\rangle\) can be
read from the image under \(g\) of the ordered eigenlines of
\(x=CA^{-1}\). Those lines determine \(g\) up to right multiplication
by a power of \(x\).
Write \({}^g x=gxg^{-1}\) and \({}^H x=\{{}^h x:h\in H\}\).

\begin{theorem}\label{thm:frame}
For every nonzero integer \(m\),
\[
 C_{\mathcal G}(x^m)=\langle A,C,t^4I\rangle\cong\Z^3,\qquad
 C_{J_0}(x^m)=\langle x\rangle.
\]
The subgroup \(\langle x\rangle\) is malnormal in \(J_0\).
If \({}^L x\) is closed relative to \({}^{J_0}x\) in the ambient
profinite topology, then \(\mathcal B\) is separable in \(\mathcal G\).
\end{theorem}

\begin{proof}
Put \(q=-t\) and \(v_x=(1,1+t,t)^T\). In the ordered frame
\((e_1,v_x,e_3)\) the matrices \(A,C\) are diagonal with entries
\((q,1,1)\) and \((1,1,q)\), respectively. Thus \(x^m\) has distinct
eigenvalues \(q^{-m},1,q^m\). A commuting matrix \(D\) acts on the
three vectors by Laurent units \(\alpha,\beta,\gamma\), since each
has a unit coordinate and we may apply both \(D\) and \(D^{-1}\).
The second column in the original basis is
\[
 De_2=\beta e_2+\frac{\beta-\alpha}{1+t}e_1
                 +t\frac{\beta-\gamma}{1+t}e_3.
\]
Integrality forces a common value of the three units at \(-1\).
The lift condition \(D\eta\equiv\eta\bmod (1+t)(1+t^2)\) of
Section~\ref{sec:target} makes this value one, since
\(\eta(-1)=e_1+e_3\). Write the units as \(q^r,q^s,q^u\).
At \(i\) we have \(\eta(i)=v_x(i)\), so \(4\mid s\). Hence
\(D=A^{r-s}C^{u-s}(t^4I)^{s/4}\). The three generators commute
with \(x\) and are independent by their diagonal entries.

At \(-1\) the displayed column gives a shear of parameter
\(r+u-2s\) on the quotient plane in coordinates \((w_1-w_3,w_2)\).
In \(J_0\) we have \(r+s+u=0\), so the shear parameter is \(-3s\).
Projective triviality forces \(s=0\), giving \(D=x^u\).

If \(j\in J_0\) conjugates a nonzero power of \(x\) to another,
comparison of spectra leaves only the same power or its inverse.
The braid \(\Delta=(ACB)^2\) interchanges \(A,C\) by conjugation
and has \(\tau(\Delta)=1\), \(\omega(\Delta)=6\).
Thus an inverter belongs to \(\langle A,C,t^4I\rangle\Delta\).
Triviality under \(\tau\) forces the two exponents of \(A,C\)
to sum to zero, leaving determinant exponent \(6\bmod 12\).
This rules out inversion and proves malnormality.

Finally \(J_0\) is closed, since both \(\PSL_2(\Z)\) and \(\Z\)
are residually finite. If \(g\in\mathcal G\cap\overline L\), then
\(g\in J_0\) and \({}^g x\in\overline{{}^L x}\). Relative closedness
would give \({}^g x={}^\ell x\) for some \(\ell\in L\), hence
\(\ell^{-1}g\in\langle x\rangle\). This would give separability of
\(L\), and then of \(\mathcal B\) by the retraction in
Section~\ref{sec:separability}.
\end{proof}

The distinction between two centralizers matters here. Compactness
gives \(\overline{{}^L x}={}^{\overline L}x\) in
\(\widehat{\mathcal G}\). Taking preimages under \(g\mapsto{}^g x\)
and using Theorem~\ref{thm:frame} on the discrete orbit gives
\begin{equation}\label{eq:orbit-closure}
 {}^{J_0}x\cap\overline{{}^L x}={}^L x
 \quad\Longleftrightarrow\quad
 J_0\cap\overline L\,C_{\overline{J_0}}(x)=L .
\end{equation}
Replacing \(C_{\overline{J_0}}(x)\) by \(\overline{\langle x\rangle}\)
would require the relative centralizer condition for \((J_0,x)\)
in \(\mathcal G\), since finite Laurent reductions separate matrices
and hence \cite[Proposition~12.1]{Min} applies. We make no such
assumption.

\subsection{The graph at infinity}
Lee \cite[Theorem~4.5 and Lemma~4.7]{L} uses a simply transitive
action on building vertices and finds eleven neighbours of type one
in a spanning subcomplex. Simple connectivity of that complex is a
hypothesis in \cite[Theorem~1.5]{L}. Here we work directly with the
integral \(J_0\)-orbit in the difference basis. Its vertices have
the same type, so we must look beyond the immediate neighbours in
the building.

Put \(\varpi=t^{-1}\) and \(O=\Q[[\varpi]]\). Vertices of the affine
building are homothety classes of full \(O\)-lattices in
\(\Q((\varpi))^3\), with adjacency given by
\(\varpi V\subsetneq W\subsetneq V\) for suitable representatives.
Let \(o=[O^3]\) and let \(\mathcal A_x\) be the apartment of the
eigenframe, consisting of the vertices represented by direct sums of
lattices on its three lines. Join vertices of \(J_0o\) at building
distance two and write \(\mathcal D\) for the component of \(o\)
in this graph. Set \(z=x^{-1}y\).

\begin{theorem}\label{thm:apartment}
The action of \(J_0\) on \(J_0o\) is free. The neighbours of \(o\)
in the graph are exactly \(x^{\pm1}o,z^{\pm1}o\). For \(g\in J_0\),
\[
  g\mathcal A_x\cap J_0o=\{gx^n o:n\in\Z\}
\]
and
\[
 {}^g x\in{}^L x
 \iff g\mathcal A_x\cap\mathcal D\ne\varnothing
 \iff go\in\mathcal D
 \iff g\in L .
\]
\end{theorem}

\begin{proof}
For a matrix \(D\) with elementary divisor exponents \(a\le b\le c\),
the building distance \(d(o,Do)\) is \(c-a\). Indeed, a path of
length \(n\) gives nested representatives between \(O^3\) and
\(\varpi^n O^3\). Conversely, after shifting \(a\) to zero by
homothety, truncate each exponent successively at \(0,1,\ldots,c-a\)
in a diagonal basis to obtain a shortest path.

For \(D\in J_0\), the determinant is constant and equals one at
\(-1\) since the radical is fixed and the plane action is \(\pm I\).
Thus \(a+b+c=0\), so distance at most two allows only \((0,0,0)\)
and \((-1,0,1)\). Equivalently the entries of \(D,D^{-1}\) have
Laurent exponents at most one, since their minimum valuations are
\(a,-c\). As \(\varpi G\in\GL_3(O)\) and \(D^{-1}=G^{-1}D^*G\),
this says exactly that the entries of \(D\) have support in
\([-1,1]\).

We enumerate the columns with this support. At \(1\) the permutation
\(p\) must lie in \(V_4\). Indeed modulo two it acts trivially on
the sum-zero space modulo the constant line, by the plane action at
\(-1\). The three nonzero classes correspond to the three partitions
into two pairs. For each such \(p\) and column index \(j\), let \(w\)
be the coordinates of \(e_{p(j)}-e_{p(j+1)}\) in the difference basis.

At \(\zeta=e^{\pi i/3}\) write the column as \(a+b\zeta\) with
\(a,b\in\Z^3\). The Hermitian matrix \(G(\zeta)/(1+\zeta)\)
has diagonal ones and adjacent entries of modulus \(1/\sqrt3\).
Its smallest eigenvalue is \(1-\sqrt{2/3}\). Since the column has
norm one for this form,
\[
 \sum_k(a_k^2+a_kb_k+b_k^2)\le(1-\sqrt{2/3})^{-1}<6 .
\]
Completing the square bounds each coordinate by two in absolute
value. Of the \(5^6\) pairs in this box, \(1459\) satisfy the bound.
Use \(\zeta^{-1}=1-\zeta\) to recover the unique candidate column
\[
 f_j=t^{-1}r+(w-r-u)+tu,\qquad u=w-a,\qquad r=u-b .
\]
For each common sign \(\epsilon=\pm1\), retain those with
\(f_j^*Gf_j=1+t\) and \(f_j(-1)-\epsilon e_j\) on the radical
line \(\Q(e_1+e_3)\). This gives two choices per column for every
\(p,\epsilon\), hence \(4\cdot2\cdot2^3=64\) triples. Requiring
\(f_j^*Gf_k=G_{jk}\) for \(j<k\) and
\(f_1(-1)+f_3(-1)=e_1+e_3\) leaves ten. The tests
\(\det D=1\) and \(D(i)\eta(i)=\eta(i)\) leave precisely
\(I,x,x^{-1},z,z^{-1}\). All five belong to \(J_0\) by their
braid expressions. Only \(I\) has constant entries, as required
for distance zero by the same valuation argument. This proves
freeness and the neighbour list.

The frame \((e_1,\varpi v_x,e_3)\) is an \(O\)-basis of \(O^3\),
so \(o\in\mathcal A_x\). On this apartment \(x\) translates the
exponents by \((1,0,-1)\), moving each vertex distance two. If
\(jo\in\mathcal A_x\) with \(j\in J_0\), then \(j^{-1}xj\) is one
of \(x^{\pm1},z^{\pm1}\). The translation rows of \(x,z\) at
\(-1\) are \((0,-1),(-1,0)\), respectively. Conjugation by \(j\)
can only change the sign of a row, since \(j\) fixes the radical
and acts by \(\pm I\) on the plane. Thus \(j^{-1}xj=x^{\pm1}\),
so \(j\in\langle x\rangle\) by Theorem~\ref{thm:frame}.
Translating gives the asserted intersection.

Every step from \(jo\) is right multiplication of \(j\) by one of
\(x^{\pm1},z^{\pm1}\). As \(y=xz\), the components are the copies
\(jLo\) of the Cayley graph of \(L\). Hence \(\mathcal D=Lo\).
The intersection formula and \(C_{J_0}(x)\subseteq L\) now give
all three equivalences.
\end{proof}

For a given word in \(x^{\pm1},z^{\pm1}\), a canonical word for its
ordered frame can be found by testing words up to the given length.
Compare the conjugates of \(x\) as Laurent matrices and take the first
match in order of length, breaking ties lexicographically. For an
arbitrary \(g\in J_0\) the criterion gives no stopping rule for
an unsuccessful search.

Even for a positive instance the shortest path to the translated
apartment can be long. For \(n\ge1\) put \(s=AB^{-1}\) and
\(j_n=s^n x s^{-n}\), which belongs to \(L\) by normality in
\(\mathcal B\). Then \(d(o,j_n o)\le 2n\,d(o,so)+2\), but the
translation row of \(j_n\)
at \(-1\) is
\[
 (0,-1)\begin{pmatrix}2&1\\1&1\end{pmatrix}^{-n}.
\]
Its first entry is \((\lambda^n-\lambda^{-n})/\sqrt5\), where
\(\lambda=(3+\sqrt5)/2\). Each graph step changes this entry by at
most one, and right multiplication by \(x^k\) leaves it unchanged.
Hence every graph path from \(o\) to \(j_n\mathcal A_x\) has at
least \((\lambda^n-\lambda^{-n})/\sqrt5\) steps.

\subsection{Which finite covers suffice?}
The quotient by left \(J_0\) is a bouquet of two loops labelled
\(x,z\). For an \(S_0\)-invariant finite-index normal subgroup
\(V\) of \(J_0\), quotienting instead by left \(V\) gives a finite,
possibly disconnected, cover of this bouquet. The images of
\(g\mathcal A_x\cap J_0o\) and \(\mathcal D\) meet exactly when
\(g\in VL\), since they are the images of \(g\langle x\rangle o\)
and \(Lo\).

Consequently separability of \(\mathcal B\) is equivalent to finding
such a cover keeping these sets apart for each \(g\in U_0\setminus L_1\).
Indeed, separability would give an ambient finite quotient separating
\(g\) from \(\mathcal B\), hence from \(L\). Conversely, separation
from \(L\) in these covers gives ambient separation from \(L_1\)
by the extension argument of Section~\ref{sec:separability}, so
\eqref{eq:reduction} applies. An arbitrary finite cover supplies only
two permutations for \(x,z\). The requirement that they come from
a quotient of \(J_0\) with the indicated invariance remains essential.

\section{A finite quotient separating conjugates}\label{sec:orbit}

The two folds that distinguish \(D_*\) from the braids both send
\({}^{D_*}x\) to \(1\), just as they do \(x\). To recover information
about a conjugator from its effect on \(x\), we keep an extra term
of the lower central series. The square \(x^2\) is pure. Its class
is the difference of two pair twists, and bracketing with this
difference detects the first four degrees of a pure conjugator,
up to twists that commute with \(x\).

\begin{theorem}\label{thm:finite-orbit}
There is a finite quotient \(\theta\) of \(\Gamma'\) in which
\(\theta({}^{J_0}x)\) consists of exactly \(5^7=78\,125\)
conjugacy orbits under \(\theta(L)\). Exactly \(5^6=15\,625\)
of these orbits have representatives \(\theta({}^g x)\) with
\(g\in J_0\) in the Laurent congruence closure of \(L\).
The elements \(\theta({}^{D_*}x)\) and \(\theta(x)\) lie in
distinct orbits. The same assertions hold for the images of these
sets after passage to a quotient killing the centre of \(\Gamma'\).
\end{theorem}

For each of those \(5^6\) orbits choose such a \(g\). In every
finite Laurent reduction a word of \(L\) matches \(g\), so its
conjugate of \(x\) matches \({}^g x\). Thus a single finite group
quotient distinguishes \(15\,624\) further orbits from the one
containing \(x\) even though every finite Laurent test on these
representatives gives the same orbit.

\subsection{The quotient and its fold}
Let \(P_n\) denote pure braids, \(\gamma_1 H=H\) and
\(\gamma_{r+1}H=[H,\gamma_r H]\). In the abstract braid groups write
\(Z=(AB)^3\) and \(\Omega=(ABC)^4\). Form
\[
 R_5=\langle\!\langle A^{10}, Z^5, \Omega^5\rangle\!\rangle_{B_4},
 \qquad
 Q_5=B_4/(R_5\,\gamma_6 P_4).
\]
The three relators are fifth powers of full twists on two, three
and four strands. All are pure. The image \(N_5\) of \(P_4\) in
\(Q_5\) has class at most
five. Its abelianization is generated by six pair twists of order
dividing five. Hence every lower central layer is a finite
\(\F_5\)-space, since it is generated by multilinear brackets
of these classes. This proves finiteness of \(Q_5\), which has
permutation quotient \(S_4\).

By Proposition~\ref{prop:ten}, every \(g\in\Gamma'\) agrees at
\(t_{10}\) with a braid. Any two choices differ by an element
of \(R_5\), by the order-ten row of Dlugie \cite[Theorem~1.3]{D}
as checked in Section~\ref{sec:fold}. Taking the class of this
braid defines an epimorphism
\(\theta:\Gamma'\to Q_5\). Its permutation agrees with \(g(1)\)
by reduction modulo \(1-t_{10}\). Use braid letters also for
their images in \(Q_5\), and put \(L_\theta=\theta(L)\).
This is normal in \(Q_5\) as it is the image of the folding kernel.

By Section~\ref{sec:modular}, \(P_3/\langle Z\rangle\) is free
on the classes \(X=A^2,\ Y=B^2\). Denote this discrete group by
\(F_2\) and put
\[
   \Phi=F_2/(F_2^5\gamma_5 F_2),
   \qquad |\Phi|=5^{2+1+2+3}=5^8,\qquad |\Phi'|=5^6 ,
\]
where \(F_2^5\) is generated by all fifth powers. To check the
orders, in any group of class at most four generated by two
elements of order dividing five, the layer dimensions are at most \(2,1,2,3\).
Indeed the two mixed outer bracketings of \([X,Y]\) are equal
by Jacobi. Conversely use the units \(1+u,1+v\) in the associative
algebra of noncommuting polynomials over \(\F_5\) truncated after
degree four. They generate a group of exponent five and class
at most four by degree. The leading terms of commutators are
associative brackets. Starting with \([u,v]\), bracket on the
left by \(u\) or \(v\) up to twice. Take one bracket per
multidegree, using just one of the two equal mixed brackets.
These polynomials are nonzero and independent within each
degree, giving the lower bounds.

The fold on braids sends \(P_4\) onto \(P_3\) and \(\Omega\) to
\(Z^2\). The preimage of \(P_3\) is the group with permutation
in \(V_4\), since the fold on permutations is the quotient
\(S_4\to S_3\) on pair partitions. In \(Q_5\) this subgroup is
\(N_5 L_\theta\). The fold therefore induces
\begin{equation}\label{eq:orbit-fold}
 b:N_5 L_\theta\longrightarrow\Phi,\qquad
 \ker b=L_\theta\langle\Omega\rangle\gamma_5 N_5 .
\end{equation}
Indeed, the bases of the fifth powers defining \(R_5\), including
their conjugates, fold to pure braids. The fold sends \(\Omega\)
to \(Z^2\), so the displayed product lies in the kernel.
In the quotient by that product, every braid equals its fold
on the first three strands. Both \(Z^2\) and \(Z^5\) die, hence
so does \(Z\). This leaves a group of class at most four generated
by two squares of orders dividing five. The upper bound \(5^8\)
just proved gives equality of the kernels.

\subsection{The centralizer in the pure image}
The key bound is
\begin{equation}\label{eq:pure-centralizer}
   C_{N_5}(x^2)\ \subseteq\
                    \langle A^2,C^2,\Omega\rangle\,\gamma_5 N_5 .
\end{equation}
We first bound the number of possible independent brackets.
We then detect them by their action on noncommutative polynomials,
keeping track of the fifth-power relations in the last degree.

Write \(T_{ij}\) for the classes of pair twists in degree one
of the lower central Lie ring of \(P_4\). Recall the Artin action
and the splitting obtained by forgetting one strand
\cite[\S6, (6.0.1)--(6.1.2)]{Da}. At each stage the loops of the
last point around the other points generate the punctured plane
fibre. Thus the six pair twists generate \(P_4\), and the linking
numbers recover their exponents in the abelianization. Braids
permute the classes as pairs, and the full twist on a subset \(S\)
has class \(\sum_{i<j\in S}T_{ij}\). Disjoint pairs bracket to
zero by taking disjoint arcs. For distinct \(i,j,k\) we have
\[
                         [T_{ij},T_{ik}+T_{jk}]=0
\]
by commuting a pair twist with the enclosing triple twist.
These relations pass to the graded Lie algebra of \(N_5\).

In each degree the algebra is spanned by brackets formed separately
in each of the lists
\[
           (T_{12}),\qquad (T_{13},T_{23}),\qquad
           (T_{14},T_{24},T_{34}).
\]
In fact bracketing a letter of an earlier list with one of a later
list gives zero or a bracket in the later list, by the two relations
above. Extend by Jacobi. On \(r\) letters the upper bounds through
degree four are
\[
  r,\quad \binom r2,\quad r\binom r2-\binom r3,\quad
          r\left(r\binom r2-\binom r3\right)-\binom r2-3\binom r3 .
\]
Here \(r\le3\). Use right-nested brackets. In degree three eliminate
one word per distinct triple by Jacobi. In degree four the two mixed
bracketings on each pair coincide. For three letters \(a,b,c\) there
is a further relation for each choice of repeated letter \(a\).
Expand \([[a,b],[a,c]]+[[a,c],[a,b]]=0\) to obtain
\[
 [a,[b,[a,c]]]-[b,[a,[a,c]]]+[a,[c,[a,b]]]-[c,[a,[a,b]]]=0 .
\]
The term with outer letter \(b\) survives the degree-three
eliminations, which only affect terms with outer letter \(a\) in
this multidegree. The three choices of repeated letter give distinct
multidegrees, also distinct from the pair relations. This gives
\(3\cdot8-3-3=18\) for the three-letter list in degree four.
Summing for \(r=1,2,3\) gives \(6,4,10,21\).

\subsection{Detecting brackets modulo fifth powers}
Use the associative algebra of four noncommuting letters \(u_i\)
over \(\F_5\) truncated after degree six. Write \(s_i=1+u_i\).
The Artin substitution at adjacent positions sends
\((s_i,s_{i+1})\) to \((s_i s_{i+1}s_i^{-1},s_i)\), fixing the
other two. This is invertible, and both braid triples on \(a,b,c\)
give \((abc b^{-1}a^{-1},aba^{-1},a)\).
Pure substitutions induce the identity on degree one. Say that a
substitution has depth at least \(r\) if its difference from the
identity raises degree by at least \(r\). At positive depth the leading
operator is a derivation by the product rule. Multiplying operators \(1+D\)
and \(1+E\) shows that the commutator at the sum of depths is
represented by \(DE-ED\), also when this leading term vanishes.
In particular \(\gamma_6 P_4\) acts trivially.

An adjacent square conjugates both letters \(s_i,s_{i+1}\) by
their product. Thus \(T_{ij}\) acts in degree one by the derivation
\[
  D_{ij}(u_i)=[u_j,u_i],\qquad D_{ij}(u_j)=[u_i,u_j],\qquad
  D_{ij}(u_k)=0\quad(k\ne i,j)
\]
using associative brackets and permutation of letters. Write
\(W=D_{34}-D_{12}\) for the action of \(x^2\).
A fifth power of a pure substitution \(1+D\) is \(1+D^5\) in
the operator ring. The only possible contributions of \(R_5\)
occur at depth five and lie in the span
\[
  \mathcal R=\operatorname{span}_{\F_5}
   \left\{\left(\sum_{i<j\in S}D_{ij}\right)^5:
                    S\subseteq\{1,2,3,4\},\quad |S|\ge2\right\}.
\]
Indeed conjugation by a braid acts on this top layer by permuting
the letters. We always take depth five modulo \(\mathcal R\).
Thus a commutator trivial in \(Q_5\) has zero leading term below
depth five and top term in \(\mathcal R\) if it reaches depth five.

The following are ranks over \(\F_5\).
Each row starts with all right-nested brackets of length \(r\)
in one of the three lists, replacing \(T\) by \(D\). The middle
rank is computed by bracketing each such column on the left by
\(W\). The last rank includes the relation columns where necessary.
\[
 \begin{array}{c@{\qquad}ccc}
 \toprule
 r & \text{Brackets} & \text{After }[W,-] & \text{With relations}\\
 \midrule
 1 & 6&3&3\\
 2 & 4&4&4\\
 3 &10&10&10\\
 4 &21&21&32\\
 \bottomrule
 \end{array}
\]
To reproduce the table, index a coefficient by the input letter
and the output word. For a composition replace one letter of
the inner output at a time by the outer derivation's value and
add over positions. Subtract the reversed composition for brackets.
For the eleven relation columns one may instead apply
\([(\sum_{i\in S}u_i)^5,u_j]\) to \(j\in S\) and zero elsewhere,
by the fifth power of the inner derivation on these letters.
These columns alone have rank eleven. All ranks are by elimination
modulo five.

Thus in degrees two through four the bracket test is injective.
The images of the spanning columns have rank equal to the whole
upper bound, including \(32-11=21\) after removing the relations
in degree five. In degree one the kernel is exactly the span of \(T_{12}\),
\(T_{34}\) and the sum of all six, three independent classes
represented by elements commuting with \(x\). For \(n\in C_{N_5}(x^2)\),
strip off those three powers. The residual is in \(\gamma_2 N_5\)
and still centralizes \(x^2\). The rows for degrees two, three
and four successively put it in \(\gamma_5 N_5\). This proves \eqref{eq:pure-centralizer}.
No exponent-five assumption on all of \(N_5\) was made.

\subsection{Counting the orbits}
We first have
\[
                b(C_{Q_5}(x)\cap N_5 L_\theta)=\langle X\rangle.
\]
If \(c\in N_5 L_\theta\) centralizes \(x\), its permutation in \(V_4\)
fixes \(T_{34}-T_{12}\) in degree one. Only the identity and
\((12)(34)\) do so. Multiplying by \(x\) if needed makes it pure
without changing \(b(c)\). Now use \eqref{eq:pure-centralizer}
and \eqref{eq:orbit-fold}. Conversely \(A^2\) centralizes \(x\)
and gives \(X\).

For \(g\in J_0\), \(\theta(g)\in N_5 L_\theta\) by its permutation.
Put \(\nu=b\theta|_{J_0}\). This is the order-ten comparison
\(\beta_{10}\) followed by the quotient from
\(\mathcal K_{10}=\Delta(5,5,5)\) to \(\Phi\), since the three
fifth-power relations hold there. It is onto. Indeed
\(D_\circ=t^{16}W_0\in J_0\) maps to \(Y\) by
Sections~\ref{sec:fold} and~\ref{sec:finite-test}. Conjugation by \(ABA\) gives \(X\).

For \(g,h\in J_0\) we claim the exact criterion
\begin{equation}\label{eq:orbit-test}
 \theta({}^g x)\text{ and }\theta({}^h x)
 \text{ are conjugate by }L_\theta
 \quad\Longleftrightarrow\quad
              \nu(h)^{-1}\nu(g)\in\langle X\rangle .
\end{equation}
Normality of \(L_\theta\) reduces to \(h=1\), when necessity
follows from the centralizer image. For sufficiency remove a
power of \(A^2\) on the right. By \eqref{eq:orbit-fold} the
remainder lies in \(L_\theta\langle\Omega\rangle\gamma_5 N_5\).
The full twist is central. On the last layer, central in \(N_5\)
and of exponent dividing five, conjugation by \(x\) has square one
because \(x^2\in N_5\). For \(u\) in that layer,
\[
                     \bigl(u(xux^{-1})\bigr)^3\equiv u\pmod{L_\theta}
\]
since \(x\in L_\theta\). The left side centralizes \(x\), so
each such \(u\) has a centralizing representative modulo
\(L_\theta\). This proves \eqref{eq:orbit-test}.

The criterion persists in \(Q_5/\langle\Omega\rangle\), which
kills the Laurent centre. Indeed if a conjugator over \(V_4\)
centralizes \(x\) up to \(\Omega^k\), comparison on \(x^2\)
in degree one gives a permutation of \(T_{34}-T_{12}\) differing
from it by \(2k\) times the sum of all six classes. Only a
sign change is possible in \(V_4\), so \(k=0\bmod5\).

There are \(|\Phi|/|\langle X\rangle|=5^7\) orbits. For
conjugators in \(J_0\) passing every Laurent test for \(L\),
the image under \(\nu\) is exactly \(\Phi'\). For containment,
Section~\ref{sec:joint} shows that reduction at \(t_{10}\)
modulo \((1-t_{10})^2\) detects the abelianization of the pure
second comparison, which kills \(L\). For the reverse inclusion
take \(D_*\in J_0\). Theorem~\ref{thm:approx} puts \(D_*\)
in the Laurent closure of \(L\), and the same holds for all
its braid conjugates by normality of \(L\) in \(\mathcal B\).
By Section~\ref{sec:joint} we have
\[
                  \nu(D_*)=[Y,Y^{-1}X^{-1}Y^{-3}] .
\]
Killing this element forces \(X,Y\) to commute. In the truncated
algebra used for \(\Phi\) its expansion through degree two is
\(1+uv-vu\), so it is nontrivial. Pure braids realize all
conjugations by \(\Phi\). This gives the whole derived subgroup,
and \(\Phi'\cap\langle X\rangle=1\). Hence exactly \(5^6\)
orbits occur, including the two distinct orbits represented by
\(x\) and \({}^{D_*}x\). This proves Theorem~\ref{thm:finite-orbit}.

Taking \(V=J_0\cap\ker\theta\) gives a finite cover of the kind
described in Section~\ref{sec:frame}. Its construction also explains the
limit of this test. It factors through evaluation at \(t_{10}\),
so it kills all of \(U_0\). Whether the available ambient covers
separate every \(g\in U_0\setminus L_1\) from \(L\), equivalently
whether \eqref{eq:reduction} holds on the right, remains open.

\paragraph{Exact calculations.}
The supplement \texttt{verify.py} uses SymPy to verify
the Laurent, specialization and descent identities, the permutation
groups of orders \(24,120\), detection over \(\F_{16}\), the word
\eqref{eq:witness}, the Smith forms and the binary tables.
It also checks the modular calculations, \eqref{eq:correctiontable},
Lee's product, lift and minors, and the powers isolating the three
specializations. For Sections~\ref{sec:frame} and~\ref{sec:orbit}
it enumerates the possible neighbours and computes the bracket
ranks and fifth-power relations over \(\F_5\). The exhaustiveness
of the bounds and the deductions about groups and closures are
proved in the text.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}